\documentclass[11pt]{amsart}
\ifdefined\pdfoutput\pdfoutput=1\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.25in,textheight=9in,centering,headheight=14pt,headsep=18pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs,tabularx,array,longtable,multirow}
\usepackage{xcolor,graphicx,tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,patterns,decorations.pathreplacing,matrix,backgrounds}
\usepackage{enumitem}
\usepackage{placeins}
\usepackage{caption}
\definecolor{Ink}{HTML}{22364B}
\definecolor{Blue}{HTML}{285D8F}
\definecolor{Teal}{HTML}{007D79}
\definecolor{Rust}{HTML}{A64836}
\definecolor{PaleBlue}{HTML}{EDF3F8}
\definecolor{PaleTeal}{HTML}{EAF5F2}
\definecolor{PaleRust}{HTML}{F9EEE9}
\definecolor{Ochre}{HTML}{A5752E}
\definecolor{PaleOchre}{HTML}{F7F0E4}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=Blue,citecolor=Blue,urlcolor=Blue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},pdfsubject={Mathematics; eren321@gmail.com}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{remark}
\numberwithin{equation}{section}
\setlist{itemsep=3pt,topsep=5pt}

\tikzset{>=Latex, every node/.style={font=\small}, map/.style={->,thick,Blue}, block/.style={draw=Blue,rounded corners=2pt,fill=PaleBlue,inner sep=5pt,align=center}, note/.style={align=left,font=\footnotesize}, edge/.style={thick,Blue}}
\allowdisplaybreaks[1]

\definecolor{deep}{HTML}{143D52}
\definecolor{sea}{HTML}{087976}
\theoremstyle{plain}
\newtheorem{thm}[theorem]{Theorem}

\newtheorem{lem}[theorem]{Lemma}
\newtheorem{cor}[theorem]{Corollary}

\newcommand{\End}{\operatorname{End}}

\title[Galois groups and spectra of cyclic chains]{Galois groups, sign spectra and optimal blocks for cyclic quantum chains at every root order}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{29 December 2026}
\newcommand{\Q}{\mathbf Q}
\newcommand{\F}{\mathbf F}
\newcommand{\C}{\mathbf C}
\newcommand{\Z}{\mathbf Z}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\Div}{\operatorname{div}}
\newcommand{\Pic}{\operatorname{Pic}}
\begin{document}
\begin{abstract}
We determine the generic joint and energy groups of a full central sector of a cyclic quantum chain of range $p$, period $M>2p$ and root order $N\ge2$. For qubits the missing parity classes of a lattice triangle and their singleton classes determine the translations in the joint group for $p\ge2$, $M\ge2p+3$. We classify the full and fixed-parity sign spectra, even allowing dependent modes and a common offset, and compute the least field degrees for arithmetic block decompositions. For $N\ge3$ the energy generates the joint field. Its group is $G(a,a,n)$ in genus greater than one and $G(a,1,n)$ in genus one, where $a$ is the order of the phase group and $an$ is the dimension of the sector. We determine the minimum number of root-of-unity blocks, the least degree for descent of the mode data and all intermediate fields in this case.
\end{abstract}
\maketitle\enlargethispage{7pt}
\tableofcontents
\begin{center}\small
\begin{tabularx}{\linewidth}{@{}lXr@{}}
\toprule
Setting&Conclusion&Location\\\midrule
Qubit spectrum&Full signs or fixed parity, in all ranges&\ref{classification}\\
Field of the modes&Least degrees, including repeated energies&\ref{alldegree}, \ref{normal-field}\\
Qubit charges&Joint group and energy quotient&\ref{unconditional-group}, \S\ref{sec7}\\
Qubit observables&Fields and simultaneous relations&\S\ref{qfields}\\
Higher orders&Group on charges and energies&\ref{higher}\\
Higher-order modes&Optimal blocks and descent&\S\ref{sec6}\\
Special couplings&Criterion using the commutant&\S\ref{special}\\\bottomrule
\end{tabularx}
\end{center}
For higher orders the generators obey $h_i^N=1$ and $h_i h_{i+s}=q^{-1}h_{i+s}h_i$ for $1\le s\le p$, with distant generators commuting and $q$ a primitive $N$th root. The joint charges are the transfer coefficients of \cite[\S\S1--3]{Spec}. Throughout we fix the full centre. The generic joint degree and the multiplicity statement there are inputs. For qubits the constant adjoint form, Pfaffian and the Jordan pairing at singular couplings are already given in \cite[\S6]{Spec}. Our question concerns how the joint points are permuted, which of them have the same energy and how the mode data descend. In particular the order-two sign obstruction and the higher-order minimum-block problem use different definitions of an allowed block.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[scale=.93]
\foreach \i/\lab in {0/-4,1/-3,2/-2,3/-1,4/0,5/1,6/2,7/3,8/4}{
 \node[circle,draw=Blue,fill=PaleBlue,minimum size=7mm] (t\i) at (1.28*\i,2.8) {$\lab$};}
\foreach \i [evaluate=\i as \j using int(\i+1)] in {0,...,7}\draw[Ink] (t\i)--(t\j);
\foreach \i [evaluate=\i as \j using int(\i+2)] in {0,...,6}\draw[Ink] (t\i) to[bend left=28] (t\j);
\draw[very thick,Teal] (t2) to[bend right=36] (t5);
\draw[very thick,Rust] (t3) to[bend right=36] (t6);
\foreach \i/\lab in {0/-4,1/-3,2/A,3/B,4/3,5/4}
 \node[circle,draw=Blue,fill=PaleBlue,minimum size=7mm] (s\i) at (2*\i+.12,0) {$\lab$};
\foreach \i [evaluate=\i as \j using int(\i+1)] in {0,...,4}\draw[Ink] (s\i)--(s\j);
\foreach \i [evaluate=\i as \j using int(\i+2)] in {0,...,3}\draw[Ink] (s\i) to[bend right=28] (s\j);
\node[Teal] at (2.2,1.14) {$A=\delta h_{-2}h_1$};
\node[Rust] at (8.1,1.14) {$B=\delta h_{-1}h_2$};
\end{tikzpicture}
\caption{The range-two reduction of Section~3. The black edges show local anticommutation. The coloured pairs commute internally. After compression their products anticommute with one another and fill the two missing positions. The rest of the cycle is unchanged.}
\end{figure}
\section{Two spectral questions}
On the vertices of the cycle $\Z/M$ take Hermitian involutions $h_i$ which anticommute at cyclic distances $1,\ldots,p$ and commute at greater distances. We assume $p\ge1$ and $M>2p$. This is the frustration graph $C_M^p$ of
\[
 H=\sum_{j=0}^{M-1} b_jh_j .
\]
A central sector is a simple module of the algebra with these relations. A realization by Pauli words can retain any of its central characters that occur. Generic means off a proper algebraic subset of the amplitude space. All exclusions of sign patterns are simultaneous for all sectors.

A \emph{sign spectrum} is the set of values of $a+\sum_{j=1}^q s_j e_j$, for $s_j=\pm1$, on the full cube or on one half $\prod s_j=\omega$. The modes may be zero, repeated, dependent or complex. A \emph{block} will instead use $a=0$ and $q=\alpha=\lfloor M/(p+1)\rfloor$, the independence number. Each allowed pattern must occur at least once, counting multiplicity. The block condition will be imposed inside a simple module.

\begin{maintheorem}\label{classification}
The following table lists all cycle powers with a generic sign spectrum in a central sector. In the listed cases each sector has such a spectrum at every real coupling with uniform multiplicity of the patterns. Outside the table even the set of distinct levels on any nonzero representation generically fails to be a sign spectrum.
\end{maintheorem}
\begin{center}
\begin{tabularx}{\linewidth}{@{}lllX@{}}\toprule
Range & Period & Pattern & Reason\\\midrule
$1$ & All $M>2$ & Full or parity & Majorana bilinears\\
All & $2p+1,2p+2$ & One mode & Clifford relations after fixing the centre\\
$2$ & $8,9,12$ & Full, parity, parity & Central even cycles\\
$3$ & $9,12$ & Parity & Signed transposition on eight-dimensional modules\\\bottomrule
\end{tabularx}
\end{center}

\begin{maintheorem}\label{blocks}
At range two a generic central sector has the Chapman--Elman--Mann form of \cite[\S2, Proposition 2.9]{S} precisely for $M=5,6,8,9,12$. In the positive cases one block with uniform multiplicity suffices. For $M=7,11,13$ and every $M\ge15$ no block occurs even as a submultiset in a generic simple module, without any field condition on its modes or commuting observables. At $10$ and $14$ the exclusion uses the arithmetic condition of \cite{S}.
\end{maintheorem}

For the arithmetic condition work over the rational function field in the couplings with $i=\sqrt{-1}$ adjoined, or at algebraically independent real couplings over the corresponding generated field. The commuting operators have entries in this field and belong to the term algebra. On a joint eigenspace the multiset of signed single-particle roots $\{\pm e_j\}$ is defined over the field of the labels. This permits different modes on different joint eigenspaces. Theorem~\ref{classification} concerns one description of the whole spectrum. For instance a symmetric list of four opposite pairs always has a four-mode parity description. This explains why the distinctions matter for independence number two.

To measure the obstruction in the two arithmetic cases, let $K=\Q(i)(b_0,\ldots,b_{M-1})$ with independent amplitudes. Write $d_M$ for the least degree of a finite extension of $K$ over which the sector admits the stated form, allowing coefficients of the commuting operators in that extension. Set $d_M=\infty$ if there is no such field. The commuting operators can have conjugate joint eigenspaces, so they need only define an unordered partition.

\begin{maintheorem}\label{degree}
In every central sector at range two,
\[
 d_M=\begin{cases}
 1&M=5,6,8,9,12,\\
 105&M=10,\\
 \displaystyle 2^7\,\frac{32!}{(4!)^8\,8!}&M=14,\\[3pt]
 \infty&\text{otherwise}.
 \end{cases}
\]
The degrees are unchanged over $\C(b_0,\ldots,b_{M-1})$.
\end{maintheorem}

Chapman, Elman and Mann \cite{CEM} give a sufficient simplicial-clique condition. Fendley \cite{F} treats the open range-two chain and the adjacent-product construction. Zheng, Pozsgay and Chen \cite{Z} solve the periodic spectral equations by reflected fusion. A functional equation for the interacting spectrum and a representation by independent mode signs are different assertions. Sivarajan \cite[Theorem 4.1]{S} excludes the arithmetic block form for range two at $7,10,11,13$ through $19$, and for several periods in ranges three and four. For $8,9$ see \cite[Theorem C]{A} and \cite[\S4.1]{S}. At $9$ the four full-sign blocks there pair opposite central characters. Fixing one character fixes the parity. We give finite certificates and a uniform proof. For the all-range classification see Theorems~\ref{mult} and \ref{uniformclass}. The tables of groups and degrees in Theorems~\ref{test} and \ref{alldegree} apply to all these periods by Theorem~\ref{unconditional-group}. Corollary~\ref{normal-field} gives the smallest normal field. Theorem~\ref{pencilall} proves both pencil tests in all the indicated cases apart from the separate computation at $(2,8)$. The earlier proof of Theorem~\ref{degree} is independent of the geometry of the scalar amplitude fibres used there. For the earlier range-two proof at odd $M>4$ prime to three see \cite{Odd}.

\section{Algebraic tests and finite calculations}
The words with increasing indices form a basis of the universal algebra: in the representation $h_j=X_j\prod_{a=1}^p Z_{j-a}$ their bit flips distinguish them. Write $B$ for the adjacency matrix over $\F_2$. Words with support in its radical span the centre. Symplectic elimination gives $2^c$ matrix summands of size $D=2^g$, where
\[
 c=\gcd(M,p)+\gcd(M,p+1)-1,\qquad 2g=M-c.
\]
Indeed, up to a unit the circulant symbol is $(1+x^p)(1+x^{p+1})/(1+x)$. Take its gcd with $x^M-1$. The nontrivial roots of the two numerator factors are disjoint, and the multiplicity at one is the larger of the two multiplicities, truncated at the multiplicity in $x^M-1$. This gives the formula also at even $M$. Each hyperbolic pair generates a two-by-two matrix algebra after rescaling its lifts. Arbitrary sign changes of the generators act transitively on central characters by extension of binary linear functionals. Every $h_i$ is traceless in each sector by conjugation by a neighbour.

\begin{lemma}\label{closed}
The assertion that the set of eigenvalues is a sign spectrum is Zariski closed in a fixed matrix size. So is containment of a block as a submultiset. A sign spectrum with $L$ distinct values has rational affine dimension at most $\log_2 L+1$.
\end{lemma}
\begin{proof}
On the finite ordered-root cover, prescribe which value occurs at each sign vector and impose coverage in the set question, or inject the patterns into the list in the submultiset question. The resulting conditions after eliminating the modes are rational linear equations. In the set question discard zero modes, dropping parity if one was discarded. Orient the remaining ones by a generic real functional on $\C$. A strictly monotone chain of single or double flips shows that $q\le2L$ suffices. Therefore the union is finite and closed, and descends by finiteness. For the last claim choose $k$ rationally independent modes spanning the others. Fixing the remaining signs gives at least $2^{k-1}$ distinct values. All differences lie in the span of the modes.
\end{proof}

Containment of an induced subgraph with the negative assertion of Theorem~\ref{classification} suffices. Set the other amplitudes to zero and use the lemma on the restricted representation. There are only finitely many unions to exclude.

\subsection{Rank certificates}\label{cert}
For the following specializations take one simple representation. In symplectic elimination take the first nonzero row $i$ and its first nonzero entry $j$. Append the current rows $j,i$ as the next bits of $x,z$ on all vertices, and subtract their alternating outer product from $B$. With the first bit least significant, generator $a$ acts on a bit word $v$ by
\[
 |v\rangle\longmapsto i^{(x_a\cdot z_a\bmod2)}
     (-1)^{z_a\cdot v}|v+x_a\rangle .
\]
Take $i$ to the least positive square root of $-1$ modulo the indicated prime $P$. Use integers
\[
 b_a=1+\big((a+2)^3+s(a+1)^2+5a+s^{a+1}\bmod (P-1)\big).
\]
In the table $f$ is an irreducible factor of largest degree of the reduced characteristic polynomial over $\F_P$. The column $w$ is the rank of the vectors $X^{P^j}\bmod f$, for $0\le j<\deg f$, on the power basis.
\begin{center}
\begin{tabular}{@{}rrrrrrr@{}}\toprule
$p$&$M$&$P$&$s$&$\deg f$&$w$&$M-g+1$\\\midrule
2&7&101&2&7&7&5\\
2&11&101&3&16&15&7\\
2&13&101&8&32&31&8\\
2&15&101&23&31&31&10\\
2&17&109&17&128&127&10\\\midrule
3&11&101&2&13&13&7\\
3&13&101&2&36&18&8\\
3&17&101&2&240&120&10\\
4&11&101&3&8&8&7\\
4&15&101&5&15&15&11\\
4&16&101&2&26&13&11\\
5&19&101&2&228&228&11\\
6&15&101&2&23&23&10\\\bottomrule
\end{tabular}
\end{center}
The arithmetic in this and the next tables is reproduced in \texttt{cycles.py}. For the first five rows the integer computation also gives a squarefree polynomial $h$ of degrees $8,16,32,32,128$, respectively, with characteristic polynomial $h^\mu$ where $\mu=1,2,2,2,2$. One can check over $\Z$ by replacing $i$ by its two-dimensional real matrix, taking the characteristic polynomial and comparing with $h^{2\mu}$. Obtain the monic $h$ recursively from the highest coefficients, then compare all coefficients. Squarefreeness follows already on reduction.

The characteristic-zero span of a sector list has dimension at least $w$. Indeed reduce all the algebraic integer eigenvalues at a prime of a splitting field above the chosen specialization of $i$. Their reductions include every conjugate of $X\bmod f$. A free abelian group of rank $b$ has reduction image of dimension at most $b$. Since the list has trace zero, its affine span contains zero. Changing signs of the couplings realizes the same test in any chosen sector. Any union has at most $2^cD=2^{M-g}$ distinct values. Thus each row excludes every such union generically by Lemma~\ref{closed}. In the first five rows the only rational relation on the distinct levels is their sum.

\section{Removing three sites}
\begin{lemma}\label{cluster}
At range two and $M\ge10$, any prescribed Hamiltonian of period $M-3$ occurs as the finite part of either of two spectral clusters, in the representation described below. The cluster centres have opposite signs and are independent of the smaller amplitudes.
\end{lemma}
\begin{proof}
At site zero put $b_0=L$ and at sites $-1,1$ put $b_j=L^{3/5}$. Set $b_{-2}=a L^{2/5}$ and $b_2=b L^{2/5}$. Keep the terms $T$ on $3,\ldots,M-3$ fixed. Write $V$ for the four neighbouring terms. It exchanges the two $h_0$-spaces, while $T$ preserves them. At the cluster of sign $\delta$ the effective matrix up to $o(1)$ in norm on this space is
\[
 \delta(L+L^{1/5})I+T+
       a\,\delta h_{-2}h_1+b\,\delta h_{-1}h_2 .
\]
Indeed conjugate by $\exp(h_0V/(2L))$ to cancel $V$. The diagonal correction is $h_0V^2/(2L)$, with errors $O(\|V\|^3/L^2+\|T\|\|V\|/L)$. Within $V^2$ only the indicated cross terms survive at order $L$ and the two inner squares give $2L^{6/5}$. Eigenvalue convergence with multiplicities follows by the Hermitian norm inequality.

In the cyclic order $3,\ldots,M-3,A,B$ of the figure, $A$ anticommutes on the old path with $-4,-3,3$, and $B$ with $-3,3,4$. Three of the four cross pairs between $A$ and $B$ anticommute. This proves the relations for the smaller graph. Both spaces have half the original dimension since a neighbour interchanges them.
\end{proof}

\begin{lemma}\label{face}
Suppose a family of sign spectra, after division by a common scale tending to infinity, tends to $b$ distinct values. If the largest real limiting level contains more than $2b$ distinct finite parts after a common translation and rescaling, the set of these parts is itself a sign spectrum. Here the levels and the finite parts are real.
\end{lemma}
\begin{proof}
Pass to a subsequence with fixed sign pattern and assignment to ordered levels, as in Lemma~\ref{closed}. Use real mode coefficients since the outputs are real. A linear section gives limiting coefficients at the leading scale. If every mode has nonzero leading coefficient, the monotone chain gives $q\le2b$. The maximum is attained either uniquely or by flipping one of at most $q$ tied least modes to meet parity. Otherwise the signs at nonzero leading coefficients are forced, and the free positions give a full or parity cube at the maximum. On these positions the allowed value lists form a linear subspace containing constants, hence are closed under the translation, rescaling and limit.
\end{proof}

The range-two cases now follow by induction from $7,11,15$, according to the residue modulo three. At each step apply the preceding lemma with $b=2$, choosing smaller amplitudes with at least seven levels in each nonzero representation. This count follows from the first table at the initial lengths and doubles at each step. The test uses a single specialization, since a generic pattern would hold everywhere by closedness.

\section{The complement of an odd cycle and the other ranges}
For $M=2p+3$ reorder the sites by steps of $p+1$. In this order $a_j$ commutes only with its two neighbours among the other terms. With amplitudes $\beta_j$, put $g_j=a_ja_{j+1}$ and $c_j=\beta_j\beta_{j+1}$. The adjacent-product identity of \cite[\S4.1]{F} takes the form
\[
 H^2=\sum\beta_j^2+2\sum c_jg_j.
\]
Counting cross edges gives the range-two graph on the $g_j$. Their ordered product telescopes to one. Conversely the binary supports $e_j+e_{j+1}$ span the entire even space with just this one dependency. Thus the algebra on the $g_j$ with product one is the even subalgebra. In an odd cycle the full $a$-word is central and odd, so specifying its scalar identifies this even algebra with the corresponding quotient of the original algebra. This also explains which representations occur in the squaring identity.

For $M=11,15$ the rank table applies. At $M=13$ and at odd $M\ge17$ choose the $c_j$ as in Lemma~\ref{cluster}, with all fixed coefficients positive. There is a unique positive $\beta$ since the exponent matrix has determinant two. Its entries at $0,1$ are $uL^{1/2},vL^{1/2}$, with $uv=1$. The next two have exponent $1/10$, and the remaining exponents alternate between $3/10$ and $-3/10$. This follows successively from the adjacent products. We may take $u\ne v$ by varying a fixed positive coefficient. Indeed $\beta_0^2$ is the alternating product $c_0c_2\cdots c_{M-1}/(c_1c_3\cdots c_{M-2})$. Hence $H/L^{1/2}$ tends to $ua_0+va_1$ with four levels. All four joint signs occur, since $a_{-1}$ and $a_2$ toggle the two signs separately.

The top cluster is the simultaneous positive space of $a_0,a_1$ in the limit. The effective generators in Lemma~\ref{cluster} commute with both on the $g_0=1$ space. To justify restriction, conjugate $H$ by the same near-identity unitary used there. On the $g_0=1$ cluster subtract
\[
 d_L=\sum\beta_j^2+2(L+L^{1/5})
\]
from the conjugated square and divide by two. The result converges to the smaller Hamiltonian there, in the following precise sense. Its full $g_0=1$ spectral projection tends to that coordinate projection, and the centred operator times the spectral projection tends to the indicated corner extended by zero. This follows by a resolvent integral on a fixed circle enclosing the bounded cluster, since the other cluster escapes and the error is $o(1)$. The positive top projection tends to the simultaneous positive projection by the first limit. Multiplying these commuting spectral projections gives the claimed restriction. For a top eigenvalue $E$, $(E^2-d_L)/2$ differs from $\sqrt{d_L}(E-\sqrt{d_L})$ by $o(1)$. The limiting levels form a range-two spectrum of period $M-3$. At $10$ and at lengths at least $14$ reached here there are at least fourteen levels generically, by the count after Lemma~\ref{face}. Choosing the smaller parameters in this open contradicts that lemma with $b=4$.

\subsection{Induced powers}
For $l>2k$, the vertices $\lfloor jM/l\rfloor$, $0\le j<l$, induce $C_l^k$ provided
\begin{equation}\label{spacing}
 \frac{l(p+1)}{k+1}\le M\le\frac{lp}{k}.
\end{equation}
Indeed successive $k$ gaps have sum at most $p$, and successive $k+1$ gaps have sum at least $p+1$.

Here are the details that make the reduction uniform. For $p\ge6$ and $2p+4\le M<7(p+1)/3$ write $t=M-2p$. Take $l=2k+3$ with
\[
 \max\{4,\lceil (p+1)/(t-2)\rceil-1\}\le k\le\lfloor3p/t\rfloor .
\]
The interval is nonempty since $t\ge4$, $(2t-6)p\ge t$ and $t<(p+7)/3$. It gives \eqref{spacing} with $k<p$. Above this range use successively
\[
 (k,l)=(2,7),(3,11),(3,13),(2,10),(2,11),(2,13),(2,14),\ldots .
\]
Consecutive intervals overlap for $p\ge8$ by \eqref{spacing}. At $p=6,7$ their integer intervals still meet or are adjacent. For the tail $k=2$, $l\ge13$, overlap follows from $(p-2)l\ge2(p+1)$ already for $p\ge3$. For $p=3,4,5$, applying \eqref{spacing} with smaller ranges already excluded leaves, above $2p+3$, respectively
\[
 \{11,12,13,17\},\quad\{15,16\},\quad\{19\}.
\]
All except $(p,M)=(3,12)$ occur in the rank table.

\section{The positive cases}
For $p=1$ take bilinears $i\gamma_j\gamma_{j+1}$ in $M$ Clifford generators with a sign on the last edge. Binary edge incidence has only the full cycle as kernel. Fixing that central product therefore gives the even Clifford algebra by dimension, and the two possible signs realize both products. Orthogonal reduction to skew planes gives full signs in odd dimension and one parity in each simple even-dimensional block. At $2p+1$ the terms are Clifford generators. At $2p+2$ opposite generators have central product and become proportional, leaving a Clifford family. Their linear combination has scalar square and trace zero.

For the remaining small sectors let $q_s(x)=\sum_{i<j}B_{ij}x_ix_j+s\sum x_j$ over $\F_2$. Reversal of words sending $h_j$ to $(-1)^sh_j$ has eigenvalue $(-1)^{q_s(x)}$ on a word. Its trace is the sum over $x$, computable by appending bits and recording the edges to earlier bits:
\[
\begin{array}{c|rrrrr}
 (p,M)&(2,8)&(2,9)&(2,12)&(3,9)&(3,12)\\\hline
 s=0&-32&-64&-256&0&-512\\
 s=1&-32&0&256&-64&0
\end{array}
\]
A nonzero sum forces $q_s$ to vanish on the radical by translation. Every sector is then preserved, with the same trace by the sign automorphisms. On a matrix algebra an involutive anti-automorphism is transpose relative to a symmetric or alternating form, of trace $D$ or $-D$ respectively, as seen on matrix units. Thus $s=1$ gives opposite pairs and a negative entry at $s=0$ doubles every Hermitian level by the nondegenerate alternating form on its eigenspace. Four centred values have a three-mode parity description by the four rows of the order-four Hadamard matrix with its constant column removed. Four opposite pairs have a four-mode parity description using the full Hadamard matrix and its negative. This proves the assertion at range three and gives the requisite multiplicities at range two.

\subsection{The mode polynomial in range two}
We verify the field requirement as well. Form $T(u)=\sum_Iu^{|I|}\prod_{j\in I} b_jh_j$ over independent sets. The coefficients commute. In a product of two such sums their symmetric difference consists of two-coloured paths and even cycles, by claw-freeness. If reversing the factors changes sign there is a path with an odd number of edges. Switch the colours along the first such component in a fixed order. The sizes are preserved and the sign changes. In $T(u)T(-u)$ switching any path changes sign, since vertices and edges have opposite parities. Doubled vertices commute with the rest. This proves the cancellation directly, as in the cycle expansion of \cite{CEM}.

An induced cycle of length at least four goes around in steps one or two with no consecutive ones. A change of direction would give a chord, and skipping a selected vertex would also give a chord. Thus a cycle goes around once. At $8,9,12$ every even cycle either has all steps two or alternates one and two: for length $2m$ the number of ones is $4m-M$ and $M/4\le m\le M/3$. Each omitted vertex has an even number of neighbours on such a cycle. Thus its word is central. At $5,6$ the same cancellation gives central words directly. Consequently on the sector
\[
 T(u)T(-u)=\prod_{j=1}^\alpha(1-u^2 e_j^2)
\]
is scalar over the coupling field. For generic parameters the factors are distinct and nonzero. Indeed specialize to a maximum independent set with distinct positive weights. Every eigenvalue polynomial of $T$ chooses one sign per pair of roots. When $3\mid M$, the top coefficient is central, being a sum of words on entire residue classes, and fixes parity. At the specialization all patterns of that parity occur equally: among subsets of the chosen class only the empty and full subsets are central, by testing a site between successive members. For $M=8$ take $\{0,3\}$, with no nonempty central subset, and at $5$ use a singleton. Traces of noncentral words vanish by conjugation. Fourier inversion on the commuting signs proves the multiplicity count. The counts persist near that point by separation of the joint eigenvalues of $T$, and hence generically by polynomial continuation. In the parity case the product of the chosen mode signs times $\prod e_j$ is the prescribed top coefficient. Reorientation or permutation of the roots preserves the resulting characteristic polynomial. Taking limits gives the multisets also at real collisions. This proves Theorem~\ref{classification} and the positive part of Theorem~\ref{blocks}.

\section{Obstruction inside one sector}
An individual sign block has no offset in this section. The specializations at $7,11,13,15,17$ in Section~\ref{cert} have $R$ distinct levels with their sum as only rational relation. A complete block has sum zero since $\alpha\ge2$. Thus it must use every level equally. This contradicts the affine dimension bound.

\subsection{Following several clusters}
Let $M=m+3t$, where $m\in\{13,15,17\}$, $t\ge1$. Put $q_0=\lfloor m/3\rfloor$ and $q=q_0+t\ge5$. Apply Lemma~\ref{cluster} successively with independent scales, taking the outer limit first. On a path of signs $\delta_1,\ldots,\delta_t$, after the common signed shifts are removed, the final multiset consists of the levels
\begin{equation}\label{orient}
      (\delta_1\cdots\delta_t)\lambda_i,\qquad 1\le i\le R,
\end{equation}
each repeated $2^{1+\lfloor t/2\rfloor}$ times. Here $\lambda_i$ are the levels of a single sector at the chosen odd period $m$, for amplitudes chosen once for all paths.

Indeed the ordered full product of the new generators is the old full product times $\delta$, up to a sign depending only on the order. Both bridge signs enter and the omitted $h_0$ acts as $\delta$. When $3\mid m$, the products on the three classes modulo three are central. The class through zero loses $h_0$ and the other classes each acquire one bridge sign, since $-2\equiv1$ and $-1\equiv2$ modulo three. Thus all three central values acquire the factor $\delta$. These classes remain well-defined in the shortened order. At the final odd period the full product, or the three class products, exhaust the centre generators by the radical dimension. Negating all final generators reverses all these central values, since the relevant supports have odd size. This proves \eqref{orient} after a fixed sign change of the small amplitudes for the path of all positive signs. At each step dimension halves. The ratio $D_M/(2^t D_m)=2^{\lfloor t/2\rfloor}$ gives the claimed count, since each chosen small level occurs twice.

Suppose a block could be chosen generically. By closedness it can be chosen throughout the degeneration. On the full $q$-cube or a parity half let $s_j$ be the mode signs. At each limit pass to a subsequence fixing the assignments of patterns to ordered levels and clusters. The leading sign $\delta_a$ is a homogeneous linear form in the $s_j$, since the space of such functions is closed and all earlier shifts were subtracted as linear forms. A linear form with values $\pm1$ on this domain is a single signed coordinate. Square it and compare the distinct characters $1,s_i s_j$, using $q\ge5$. Subtracting $\delta_a(L+L^{1/5})$ therefore preserves linearity. This proves the assertion inductively, also when several patterns follow the same levels. More formally, at each stage the remaining lists in the already chosen branches contain the required assignment satisfying linearity for every choice of the inner scales. There are finitely many assignments, so one can again pass to a subsequence at the next limit. Multiplicities are respected by indexing all lists with repetitions.

Write $\chi=\prod_a\delta_a$. The final function $\chi\lambda_{i(s)}$ is linear in the signs. If $\chi$ is not a signed coordinate, character orthogonality gives $\mathbf E\lambda_{i(s)}=0$. The only relation forces each label to occur with probability $1/R$. Send $\lambda_j$ by a rational linear functional on their span to $\mathbf1_{j=i}-1/R$ for a fixed $i$. The coefficients of a linear form are recovered by averaging against the signs, so
\[
 U=\chi(\mathbf1_{i(s)=i}-1/R)
\]
is a real homogeneous linear form. On either domain $\mathbf E U^4\le3(\mathbf E U^2)^2$ by expansion, since moments through order four agree with those of independent signs. But for $u=1/R$ the ratio is $1/[u(1-u)]-3>3$.

It remains that $\chi$ is a signed coordinate. Since $t\le q-4$, this requires odd $t$ and at most $(t+1)/2$ different coordinates among the $\delta_a$: only one can appear an odd number of times. Fix those coordinates. At least $q_0+(t-1)/2$ remain. The label values are now affine on a cube or parity half and lie in a rationally affinely independent set. At most two labels occur if at least five coordinates remain. Indeed the indicator of any label is an affine function by rational affine interpolation and averaging to recover coefficients. Squaring the associated $\pm1$ function shows it is constant or a signed coordinate. The nonconstant indicators each have mean one half. If four coordinates remain on a parity half, central symmetry gives the same conclusion, since two different opposite pairs would give a nontrivial affine relation. The full cube has the same symmetry.

There are at least $2^{q_0-1+(t-1)/2}$ sign patterns on the chosen path. Two labels can account for at most $2^{2+(t-1)/2}$, a contradiction since $q_0\ge4$. This proves the field-independent assertion.

\subsection{Two arithmetic cases}
For completeness we reproduce certificates for the two remaining exclusions of \cite[Theorem 4.1]{S}. At $M=10,14$ the centre is generated by the even and odd site words. Each has odd length and its induced graph is a cycle of that length. Signed reversal with $s=1$ fixes both. The characteristic polynomial is therefore even, of the form $F(E^2)$. In the prescription of Section~\ref{cert} use $s=2$ and reduce the amplitude expression modulo $100$ before adding one, independently of the testing prime. Here are the squarefree degree partitions for $F$.
\begin{center}
\begin{tabular}{@{}cclll@{}}\toprule
$M$&$\deg F$& Transitive & Point stabilizer & Transposition\\\midrule
10&8& $113:(8)$&$101:(1,7)$&$149:(1,2,5)$\\
14&32& $241:(32)$&$577:(1,31)$&$349:(1,1,2,3,25)$\\\bottomrule
\end{tabular}
\end{center}
Each prime splits in $\Q(i)$. The first two columns of permutations force double transitivity and the last gives a transposition by taking an odd power. Thus the group is symmetric also over the generic arithmetic field by specialization. In Sivarajan's argument a label field of degree $a$ has $a$ distinct conjugate blocks, so $a2^{\alpha-1}\le D$. Over it the splitting group of the modes is a subgroup of the signed permutation group on $\alpha$ letters. Closing all conjugate fields gives a subgroup of a wreath product with top group in $S_a$. The simple factor $A_{\deg F}$ cannot occur, since both $a$ and $\alpha$ are smaller than $\deg F$ and the signs form a solvable group. This proves Theorem~\ref{blocks}.

\section{The least extension for a block decomposition}
We keep the energies themselves, because the mode polynomial on a parity half can depend on the choice of one energy from each opposite pair.

\begin{proposition}\label{signed}
For $M=10,14$ write $n=D/2=8,32$, respectively. On the $2n$ distinct generic levels $\pm\lambda_1,\ldots,\pm\lambda_n$ the arithmetic and geometric Galois groups are the full groups $W(D_n)$ of permutations and even sign changes. In particular the $\lambda_i$ are rationally independent.
\end{proposition}
\begin{proof}
The reversal sending each generator to its negative has trace $64,256$ respectively by the bit sum of Section 5. Its restriction to each sector has positive trace. Hence it is adjunction for a symmetric form. The intertwining equations have a one-dimensional solution space defined over $\Q(i)$, so we can take a constant nonsingular symmetric matrix $J$ there. Both $JH$ and $Jh_0$ are alternating. Since $\det h_0=1$,
\[
             \det H=\left(\frac{\operatorname{Pf}(JH)}
                                        {\operatorname{Pf}(Jh_0)}\right)^2.
\]
This is the product of the squared levels, as $n$ is even. Thus only even sign changes occur.

The following additional factor degrees use the same prescription modulo $100$. The third column is for $F(E^2)$ with $s=2$. The last column is for $F$ itself at the new seed in the fourth column.
\begin{center}\small
\begin{tabular}{@{}rrlrl@{}}\toprule
$M$ & Prime & Energy polynomial & New seed & Squared levels, prime\\\midrule
10 &149 & $(1,1,4,10)$ &1 & $(1,2,2,3)$ at $113$\\
14 &349 & $(1,1,2,3,3,4,25,25)$ &4 & $(1,1,1,7,10,12)$ at $241$\\\bottomrule
\end{tabular}
\end{center}
All reductions are squarefree. Taking the tenth or the hundred and fiftieth power respectively leaves just two transpositions, the square of the four-cycle. On squared levels this power acts trivially by the previous table. Thus we have a change of precisely two signs. Conjugating by lifts of $S_n$ gives every even sign change.

For the geometric group, the discriminant of $F$ cannot be a constant times a square. At the prime in the last column the seed two gives an $n$-cycle, whereas the new seed gives an even permutation. The ratio of the two nonzero discriminants is therefore a nonsquare modulo the same split prime. A square over the algebraic closure of the constant field would be a constant times a square over $\Q(i)$ by unique factorization, contradicting this test. The geometric group is normal, so its projection contains an odd permutation and is all of $S_n$. Commuting a lift of a transposition in this subgroup with a change of two signs having one position in common gives a double sign change inside the subgroup. This proves both assertions about the group. Finally the distinct sign characters on the even sign group separate all $\lambda_i$ by averaging.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{degree}]
Only the two periods of the proposition remain. Simplicity forces each block to contain each allowed pattern once. A full cube is impossible since it would involve at least $2^{\alpha-1}>\alpha$ independent pairs. At ten sites a parity half has four levels summing to zero, necessarily two opposite pairs. At fourteen sites the parity half itself is centrally symmetric and comprises four opposite pairs. Every partition of the $n$ pairs into parts of the indicated size therefore gives blocks over a splitting field by the Hadamard construction.

For two pairs $\pm a,\pm b$ the modes can be taken to be $(a+b)/2,(a-b)/2,0$. The multiset of signed modes is unchanged by every signed permutation of the two pairs. For four pairs choose representatives $a_1,\ldots,a_4$. There are precisely two possible multisets of signed modes:
\[
 \left\{\frac14\sum_{i=1}^4 s_i a_i:\prod_i s_i=\epsilon\right\},
                  \qquad \epsilon=1,-1 .
\]
Indeed the eight patterns form four opposite rows of a Hadamard matrix and their negatives, after changing one mode sign if necessary. Invert this matrix on any ordering and choice of representatives of the four level pairs. Its columns and their negatives give the even patterns, and changing the sign of a representative interchanges the two lists. Independence makes the lists distinct.

Over a field of definition the joint eigenspaces form a Galois-stable partition. An automorphism preserving a part fixes its labels, so it must preserve its multiset of signed modes. Choosing one such multiset on each orbit representative and transporting gives an equivariant choice. Conversely, given such a partition and choices, label a part by the elementary symmetric functions of its squared levels, one per pair. These labels separate parts. The operators acting by them on the respective eigenspaces descend by equivariance, since the simple spectral projectors are polynomials in $H$ over the splitting field. They belong to the term algebra, and the stabilizer of a part is the stabilizer of its label tuple. The signed-mode polynomial is therefore defined over the label field.

Consequently the least degree is the smallest orbit size of partitions with these choices. This argument permits arbitrary finite extensions, since the image of their absolute Galois group in the splitting group has index at most the extension degree. The stabilizer field attains the bound. At ten sites the orbit has size $8!/(2^4\,4!)$. At fourteen sites the permutation group is transitive on the partitions. Within one partition an even sign change switches an even number of choices, and any even set of switches is possible. Permutations within parts preserve parity and part permutations preserve the product of the eight parities. There are thus $2^7$ choices in each orbit over a fixed partition, giving the asserted degree.
\end{proof}

\section{The sign changes in every range}\label{every}
We give a finite formula for the Galois group and for the least degree in the block problem at arbitrary range. It uses linear algebra on the points of a triangle and permutations of binary strings. We first evaluate the formula under two determinant tests. Section~\ref{unconditional} gives a second proof which removes those hypotheses. This avoids constructing the many-body characteristic polynomial. The distinction between two possible sign changes is important even for the existence of blocks over the ground field.

Put $k=p+1$ and let $I,B$ be the interior and boundary lattice points of
\[
               \Delta=\operatorname{conv}\{(0,0),(1,0),(k,M)\}.
\]
Thus $|I|=g$ by Pick's formula. A colour is a residue class modulo two in both coordinates. Write $a,b$ for the numbers of interior points of colours $01,11$ respectively, putting the count equal to zero when that colour meets the boundary. Let $U$ be the group generated by changing all signs in each nonempty colour missing from the boundary. It has rank at most two. Write
\[
        \mu=2^{[a>0]},\qquad n=2^g/|U|,\qquad q=\lfloor M/k\rfloor .
\]
Here brackets on assertions denote their indicators. In what follows take $p\ge2$ and $M\ge2k+1$. The shorter periods and range one were treated above. In Theorems~\ref{test} and \ref{alldegree} the pencil hypotheses are discharged below, by the computation for $M\le320$ and Theorem~\ref{pencilall} for larger periods.

\begin{maintheorem}\label{mult}
At generic amplitudes each simple sector has $2^g/\mu$ different energies, each of multiplicity $\mu$. There are opposite energies if and only if $b>0$, in which case the entire spectrum is symmetric. In particular at independence number two the arithmetic block condition is equivalent to $b>0$ in every range. At independence number three, if $a,b>0$, the arithmetic condition always holds.
\end{maintheorem}

\begin{maintheorem}\label{uniformclass}
For every $p\ge2$ and $M\ge2p+3$ the following table is unconditional. Degree one means arithmetic blocks over the ground field. A finite degree greater than one means there are blocks after a finite extension, but none giving a decomposition over the ground field. In the last case a single block is already impossible as a submultiset over the algebraic closure.
\end{maintheorem}
\begin{center}\small
\begin{tabularx}{\linewidth}{@{}lX@{}}\toprule
Least degree & Cases\\\midrule
$1$ & $(2,9),(3,12),(2,12)$, or $b>0$ and either $q=2$ or $q=3$ with $\mu=2$\\
Finite, greater than $1$ & $b>0$ and either $q=3$ with $\mu=1$, or $q=4$ outside $(2,12)$\\
Infinite & All remaining cases\\\bottomrule
\end{tabularx}
\end{center}

\begin{maintheorem}\label{test}
Suppose the tests of Section~\ref{pencils} hold. The geometric and arithmetic energy groups coincide. They are
\[
\begin{array}{c|ccc}
            & b=0 & b=1 & b\ge2\\\hline
\text{group}& S_n & W(B_n) & W(D_n).
\end{array}
\]
For $b=0$ the sum is the only rational relation between the different energies. For $b>0$ representatives of the $n$ pairs are rationally independent. The tests hold for \emph{every} stated range and period through $M=320$, except $(2,8)$, where the energy group is $W(B_2)$.
\end{maintheorem}

Write $P_s(n)=n!/((s!)^{n/s}(n/s)!)$. In the next table degree infinity excludes even a single block as a submultiset, over any field.
\begin{maintheorem}\label{alldegree}
Under the same tests, and also for $(2,8)$, the least extension degree is as follows. The ground fields are those of Theorem~\ref{degree}.
\end{maintheorem}
\begin{center}\small
\begin{tabularx}{\linewidth}{@{}llX@{}}\toprule
Case & Additional condition & Least degree\\\midrule
$b=0$ & $n-1>q$ & $\infty$\\
$b=0$ & $n-1\le q$ & $1$ for $(2,9),(3,12)$\\
$b>0$ & $q=2$ & $1$\\
$b>0$ & $q=3$ & $1$ if $\mu=2$, otherwise $P_2(n)$\\
$b>0$ & $q=4,\ \mu=1$ & $2^{n/4-[b\ge2]}P_4(n)$\\
$b>0$ & $q=4,\ \mu=2$ & $1$ for $(2,12)$, otherwise $P_2(n)$\\
$b>0$ & $q\ge5$ & $\infty$\\\bottomrule
\end{tabularx}
\end{center}
For example $(p,M)=(4,16)$ has $q=3$, two copies of each signed level and an arithmetic solution. At $(3,16)$ one has $q=4$ and the same multiplicity. The least degree is $P_2(16)=2027025$. The general formula in Section~\ref{germs} also applies without either determinant test. The distinction in Theorem~\ref{uniformclass} will follow from just four-term relations. Theorem~\ref{unconditional-group} proves both tables in every range and period independently of the determinant tests.

\subsection{A two-matching calculation}
We include a proof of the quadratic equations for this problem. It uses the torus of the honeycomb graph, as in the dimer systems of Goncharov and Kenyon \cite{GK}. The two-matchings argument below works directly at order two. It does not require a higher-order completeness assertion.

Use independent invertible pairs $A_j,B_j$ with $A_jB_j=-B_jA_j$ at the same site, all other pairs commuting. In column $j$ of a cyclic matrix take entries $1,-A_j,B_j$ in rows $j,j+1,j+k$. A matching $L$ is a permutation choosing one entry in each column. Its height $(v,r)$ has $r$ long jumps and total displacement $Mv$, counting a long jump as $k$. Cut conservation says that the unit jump indicator at $j$ is $v-\sum_{i=0}^{k-1}s_{j-i}$, where $s_j$ indicates a long jump. Thus the matching is determined by the height and $s$. The allowed heights are in $\Delta$.

Put $V=-\prod_j A_j$, $U_0=(\prod_{i=0}^{k-1} A_{-i}^{-1}) B_0$ and
\[
              Y_j=U_0^{-1}\Big(\prod_{i=0}^{k-1} A_{j+i}^{-1}\Big)B_j .
\]
Exponent pairing gives $U_0V=-VU_0$, both commuting with every $Y_j$. The $Y_j$ have the physical relations with independent central squares. Indeed eliminate the $B$ coordinates using the forward masks times $B_j$. The remaining two vectors on the $A$ coordinates are the all-ones vector and the difference of the forward and backward masks at zero. Their minor at zero and one is a unit. The signed determinant term of $L$ is $V^v U_0^r z_L$ where $z_L$ is a signed ordered product of the selected $Y_j$, by cut conservation. Put $x_h=\sum_{L:\,h(L)=h}z_L$. Then $x_{00}=x_{10}=1$ and $x_{11}=-\sum Y_j$ (here the subscripts denote points).

\begin{lemma}\label{match}
The coefficients $x_h$ commute. With $Y_j=b_j h_j$ they satisfy
\begin{equation}\label{four}
       f_i(x):=\sum_{h+h'=2i}(-1)^{h_1+h_2}x_h x_{h'}
          =(-1)^{i_1+i_2+i_1 i_2}
             \sum_{L:\,h(L)=i}\prod_{s_j=1} b_j^2 .
\end{equation}
\end{lemma}
\begin{proof}
The infinite honeycomb has black and white sites indexed by $\Z^2$, with edges of types $0,A,B$ from a black site to white sites at offsets $0,(1,0),(0,1)$. Quotient by the lattice generated by $(M,0),(-k,1)$. The homology of a matching relative to the zero matching is its height in this basis. For an alternating circuit $C$ in a superposition let $d$ be its homology and $t_C$ the number of black sites on it with types $A,B$. If the first matching has height $h$, then modulo two
\begin{equation}\label{turn}
                    t_C=h\wedge d+[\text{$C$ contractible}].
\end{equation}
Indeed push $C$ slightly to its left. The first matching uses circuit edges there, so intersection with the difference from the zero matching counts the unused edges of type zero on the left. These occur just at turns between $A$ and $B$. Adding $t_C$ changes the count to black turns with the unused edge on the right and white turns with it on the left. In the cyclic list of the six directed edge directions these cross one fixed adjacent pair, in either sense. To see it, the two turns across this pair traverse the same two directed types in reverse order, so their middle vertices have opposite colours and their turns are opposite. The other pair of directed types has both directions reversed. The parity is therefore the turning number modulo two. An embedded contractible polygon turns once up to sign, and an essential simple curve is isotopic to a straight one in the flat torus. This proves \eqref{turn}.

For a contractible component switch the two matchings there. It preserves both heights and reverses the onsite product by \eqref{turn}, the two determinant signs changing by the same factor. Such terms cancel in each ordered coefficient product. Otherwise the essential circuits have parallel primitive homologies, and their sum modulo two is $h+h'$ for the two heights. Exchanging the two onsite terms thus gives sign $(-1)^{h\wedge h'}$, precisely the sign of exchanging the auxiliary monomials. This proves commutation.

When $h+h'=2i$ switch a single component, chosen by a fixed order on the superposition. In onsite order the extra sign in the summand of \eqref{four} has exponent $h_1+h_2+h_2h'_1$, since the auxiliary monomials have to be reordered. Under the switch its change is $d_1+d_2+d_1d_2+h\wedge d$. The first three terms give one for a primitive homology and zero for a null one. Thus \eqref{turn} gives cancellation in either case. Only equal matchings remain, with the displayed diagonal sign since $(V^v U_0^r)^2=(-1)^{vr}V^{2v}U_0^{2r}$.
\end{proof}

\subsection{The coefficient field}
On a boundary edge the matching consists of only two edge types, so is a union of complete residue classes of long jumps modulo $(M,k)$ or $(M,k-1)$, apart from the two constant terms. Indeed on a two-type edge one chooses the same alternative around each cycle of the difference of the two shifts. The corresponding words are central by the circulant calculation. Their scalar values depend only on the sector and the separate products of amplitudes in these residue classes. These labels will always be retained.

We use one result about the \emph{scalar} system, Theorem A of \cite{Leaf}, with power two. Section~\ref{leafproof} includes the proof needed here. Its matrix has entries $z,-r,v c_{j-1}$ in rows $j,j-1,j-k$. Reflect the sites, translate the labels and put $c_j=-b_j^2$. The coefficient of the determinant divided by $z^M$ in the variables $(r/z)^M,vz^{k-1}/r^k$ is the right side of \eqref{four}. In fact relative to the zero matching the number of nontrivial cycles is $\gcd(i_1,i_2)$ by primitivity and parallelism, with zero for the empty case. The permutation sign together with the two negative jump weights is $(-1)^{\gcd(i_1,i_2)}$. The change of sign in the squares amounts to multiplying each amplitude by $\sqrt{-1}$.

For clarity the required input from \cite{Leaf} is dominance and geometric connectedness of the generic labelled amplitude fibre. In its proof the normalized sections on the smooth scalar curve identify the scalar fibre with the complement of theta translates. The orders of the theta differences and Kummer theory show the power cover is connected. Smoothness then gives geometric integrality. The singular-curve or compactified Jacobian analysis is unnecessary here. It follows that the amplitude field is regular over the field of the labels and interior targets. The edge targets determine the labels up to finitely many choices by elementary symmetric functions of the squared labels. The boundary $x$'s in turn determine those targets, and there are $(M,k)+(M,k-1)-1$ free boundary entries. They are therefore independent. The passage to labelled amplitudes consists of a finite extension in the boundary parameters followed by a regular extension.

More precisely the two lists of separate products form the coordinates of a torus with one product relation. Freeness of this torus of labels follows by the saturated lattice calculation of Section~\ref{leafproof}. The normalized boundary coefficients belong to its function field, and the two edge polynomials recover the squares of the labels up to order, including their common corner. Each edge root is nonzero. Thus the finite extension concerns the boundary alone. Dominance gives independent interior targets over the label field. By geometric integrality any finite separable field over the latter rational function field is linearly disjoint from the amplitude field. We shall apply this to the splitting field after adjoining the labels.

For fixed boundary entries the interior map \eqref{four} is finite free of degree $2^g$. Give each interior variable the weight equal to the squared circumradius minus its squared distance from the circumcentre. It is positive and zero at vertices. On nonvertex boundary points we can lower it to zero. Strict concavity gives leading powers $x_i^2$ and the monic relatively prime leading terms prove freeness. The cover with all boundary parameters free is irreducible. We show below that its full monodromy is obtained by moving only interior targets with a general fixed boundary. Hence the degree persists after adjoining the labels and amplitudes. The commuting coefficients in every sector satisfy the equations. Their algebra over the amplitude field is consequently a nonzero quotient of a field of degree $2^g$, hence that field itself. Since the sector has dimension $2^g$, all sheets occur once. This deduces the required joint spectrum directly from the coefficient map.

\section{Generators from the critical values}\label{germs}
Put $E=\F_2^I$, and write $e_i$ for its coordinate vectors. In this section a sign label is a vector in $E$. Divide \eqref{four} by the sign of the square term. For $w_h=h_1^2+h_2^2$ replace $x_h$ by $t^{w_h}X_h$ and the normalized targets by $t^{2w_i}y_i$. Write $F_i$ for the resulting left side. Explicitly
\[
         F_i=X_i^2+\sum_{\{i-v,i+v\}\subset\Delta,\ v\ne0}
               2(-1)^{v_1+v_2} t^{2w_v}X_{i-v}X_{i+v}
\]
where each unordered pair occurs once. Keep the boundary $X$'s independent. Take a line $y_j=d_j(z-c_j)$ with independent parameters. Write $J_t=\det(\partial F_i/\partial X_j)_{i,j\in I}$.

For each $i$ solve
\begin{equation}\label{lift}
 F_j=d_j(z-c_j)\quad(j\in I),\qquad J_t=0
\end{equation}
at $t=0$, starting with $z=c_i$, $X_i=0$, and the other $X_j$ equal to chosen square roots of $d_j(c_i-c_j)$. Lift by the invertible linearization, one coefficient at a time. Denote the series for $z$ by $z_i(t)$. Index the common square-root signs by $E/\langle e_i\rangle$. Let $V_i$ be the inverse image in $E$ of the sign subgroup fixing $z_i(t)$. In particular $e_i\in V_i$. These are binary linear spaces. One can find them by annihilating the square-root characters occurring with nonzero coefficient, using the following finite stopping rule.

\begin{theorem}\label{groupformula}
Set $D=2^g$, $L=gD/2$, $W=\max_{\Delta}w_h$. Terms through order $2LgDW$ suffice in \eqref{lift}. On the $D$ joint sheets the full splitting group, over either ground field, is generated by
\begin{equation}\label{gen}
        s\longmapsto
       \begin{cases}s+e_i&s\in v+V_i,\\s&\text{otherwise},\end{cases}
              \qquad i\in I,\quad v\in E/V_i .
\end{equation}
In particular it contains all translations. Its action on energies is the induced action after identifying equal energies. The spaces of equal and opposite energies are given in Theorem~\ref{mult}.
\end{theorem}
\begin{proof}
First let all boundary coordinates vary. Normalizing the two bottom vertices to one does not change the group: multiply the coordinates by $\lambda\nu^{h_1}$, using $\lambda,\nu$ determined rationally by the two vertices, and apply the squared rescalings on the targets. The unnormalized extension is the normalized one with two transcendental variables adjoined.

The branch divisor has no vertical component over boundary space. Indeed on every boundary fibre the map is finite dominant and generically separable. More explicitly its determinant contains the product of interior coordinates with nonzero coefficient independent of the boundary, by the same strict weight inequality. Each component of the critical divisor thus dominates the boundary, and so does its image. The fundamental group of the complement for a general fixed boundary maps onto the full monodromy group. To see this, restrict the projection to a dense open of boundary space on which the complements are locally topologically trivial, by stratifying the projective compactification including infinity. The image of the fibre group is normal by the homotopy sequence, and the restricted total complement surjects on the fundamental group of the original complement by general position. Meridians at general points of each branch component occur already in the fibres, and their conjugates generate since the ambient affine space is simply connected. In particular adjoining any algebraic boundary labels cannot decrease the group.

For fixed boundary a general affine line gives all monodromy by the hyperplane section theorem for complements \cite{Zi}. One can also project along that line: over the open of lines meeting the branch transversely in its full degree, the punctured lines form a locally trivial family. Their group again has normal image containing the meridians. For sufficiently small general $t\ne0$ our rescaled line is general. The determinant norm in the finite free algebra, as a polynomial in $z$, has degree at most $L$. Indeed before fixing boundary the map is homogeneous for source weight one and target weight two. The norm of the Jacobian has weight $gD$. Substitution of the scaled variables changes the norm by an overall power of $t$, since the row and column rescalings of the differential are diagonal. The resulting polynomial has $t$-degree at most $gDW$ (the overall power divides out the Jacobian scaling $t^{D\sum_{i\in I}w_i}$). Freeness over the polynomial ring in $t$ follows from the same source order. At zero the norm is a nonzero constant times $\prod_i(z-c_i)^{D/2}$.

At each initial point the equations off $i$ have unit diagonal derivatives, the $i$th fixes $z$ and the last fixes $X_i$. Thus we have $D/2$ ordinary folds near each $c_i$, counted separately upstairs, accounting for the full norm degree. The squarefree part over the parameter field in $t,z$ has discriminant in $z$ of $t$-degree at most $2LgDW$, and its leading coefficient is a unit at zero. Indeed the leading coefficient of the full norm is a unit there. Two distinct series cannot agree beyond the indicated order by the product formula for this nonzero discriminant. The independent square roots act transitively and freely on the initial choices. Equality classes of the critical values are therefore the cosets specified in \eqref{gen}.

Choose disjoint small discs about $c_i$ and paths to them from a common regular base point. Outside the discs label sheets by deformation from the signed square roots. Within disc $i$, the other coordinates stay in disjoint neighbourhoods of their respective root branches. In each such neighbourhood there are two sheets with one simple branch, by the implicit function theorem and conservation of degree. A small circuit of one critical value switches precisely these two sheets for each choice giving that same value. The path inside the disc cannot affect this product since the possible transpositions there are disjoint. Changing initial root signs along the outside path just translates the cosets. The meridians generate the line group, proving the geometric assertion. Multiplying over cosets gives translation by $e_i$.

There is no additional arithmetic action. At independent targets and boundary coordinates all sheets of the scaled system lift from independent square roots of the targets into power series over a purely transcendental extension of $\Q(i)$. The ambient Laurent series field has no new algebraic constants, by the valuation and reduction of a separable constant polynomial. The substitution into this field is injective on the rational function field of the unscaled parameters. Thus the generic splitting field has no larger constant field. After passing to labelled amplitudes the geometric group already persists by the preceding argument and regularity. This proves both equalities.
\end{proof}

\subsection{Reading a single coefficient}
A useful consequence of the degeneration is the following elementary operation. Whenever $i-v,i+v\in\Delta$ and $v$ is primitive, the group contains
\begin{equation}\label{gate}
          s\longmapsto s+(s_{i-v}+s_{i+v})e_i ,
\end{equation}
where boundary bits are zero. Indeed choose instead a positive integral quadratic form having $\pm v$ as its unique shortest vectors, by completing $v$ to a lattice basis. In \eqref{lift} the first correction to the critical value at $i$ is a nonzero multiple of $X_{i-v}(0)X_{i+v}(0)$: the squared critical coordinate contributes only at higher order. Thus these critical values separate according to the indicated bit. Multiply the switches belonging to value one. These operations for different forms act in the same labelling. To compare the base points, interpolate the two quadratic forms linearly for fixed sufficiently small positive $t$. All off-diagonal coefficients stay uniformly small on the path, so the root labels continue unchanged in the rescaled coordinates. The coordinate changes themselves identify the line loops with loops in the full parameter complement.

\begin{proof}[Proof of Theorem~\ref{mult}]
We prove the assertion first for $M>320$. Let $K\subset E$ be the translations preserving $X_{11}$ as a function on all sheets. Equality on one pair implies equality on every translate, by Theorem~\ref{groupformula}. The same holds for an opposite pair. For either kind of difference $\delta$ and any linear operation $T$ of \eqref{gate}, $(T-1)\delta\in K$. By the leading root, $e_{11}\notin K$. If $e_i\notin K$, every interior endpoint $j$ in \eqref{gate} also satisfies $e_j\notin K$, by applying the operation to $e_j$. In particular from a reached midpoint we reach the interior points along the whole segment, stepping out one primitive interval at a time.

Here are details that this reaches every interior point. Put $u=M/k$, $v=M/(k-1)$, so row $a$ consists of the integers in $[v(a-1),ua]$. All of row one is reached from $(1,1)$ along its column of second coordinates. Each even interior coordinate of row two is reached using $(0,0)$ as the other endpoint. Four consecutive points of row two suffice to reach its whole interior, as an even point lies strictly between the extremes. This applies for $u\ge4$: for $u\ge6$ the width is at least four if $k\ge5$, and for $k=3,4$ the bound on $M$ gives width greater than four. For $4\le u<6$ one has $k>53$. Below $u=9/2$ the row contains $5,6,7,8$, and from $9/2$ its width exceeds four.

For $2<u<4$ we have $v-u<4/79$. If $23/10\le u<5/2$, reach $(2,3)$ by reflection of $(4,9)$ about the reached $(3,6)$ on the line through $(1,2)$ from the origin. For $u\ge5/2$ and $v\le3$ the row contains $3,4,5$. For $v>3$ and $u<7/2$, reach $(2,5)$ by reflecting $(4,11)$ about $(3,8)$, itself the reflection of $(1,0)$ about $(2,4)$. Here $u>3-4/79$. For $7/2\le u<4$ the row contains $4,5,6,7$ if $v\le4$. If $v>4$, it contains $5,6,7$. These checks cover the interval down to $23/10$.

For $2<u<23/10$ use coordinates $(a,r-2a)$. The line of height zero is reached from $(1,2)$ in the original coordinates, stepping from the origin. On height $-1$ the points with first coordinate two and three are interior since $k>139$ and $v<2+1/3$. On height one there is a point with first coordinate $\lceil k/(M-2k)\rceil$. Indeed for $l=M-2k$ the interval is $[k/l,1+3(k-1)/(l+2)]$, containing that integer (for $l=1$ the right endpoint is $k$). Pair it with whichever of two and three has the same parity. Their midpoint on height zero reaches the point on height $-1$, hence all interior points on that line since both two and three have two neighbours on height $-1$, whose right endpoint is $1+1/(v-2)>4$. Thus row two is reached.

Finally every point in row $a\ge3$ can be paired with a point of the same colour in rows zero through two, which contain all four colours. The midpoint is interior and has strictly smaller row. This proves the induction.

Consequently all allowed differences have equal bits at both ends of every primitive double interval. For a longer interval of even lattice length the same holds by taking successive overlapping double intervals. Midpoints are interior whenever one extreme is interior. Hence the bits are constant in each colour and zero in colours meeting the boundary. Conversely those changes act on solutions of \eqref{four} and give precisely the indicated translations at the limiting roots. They fix or negate the energy according to the bit at $(1,1)$. The finite cases follow from the group computation below.

When $q=2$ a parity half must contain an opposite pair and a full cube is also centrally symmetric. If opposite pairs occur, use $H^2$ as conserved label, and on the label $\lambda^2$ take modes $\lambda,0$. For $q=3$ with $\mu=2$ use $\lambda,0,0$ on a parity half with the same label. The signed mode polynomials descend in both constructions.
\end{proof}

\subsection{A finite degree formula with no determinant hypotheses}\label{orbit}
Here is a way to use \eqref{gen} even if the critical determinant has several factors. It determines rational relations and the least extension degree using only the indicated finite group $G$ on $E$. Take
\[
            L=\operatorname{span}_{\Q}\{g\chi:g\in G\}
                \subset\Q^E,\qquad \chi(s)=(-1)^{s_{11}} .
\]
\begin{proposition}\label{relations}
The rational relations among the energies with their sheet multiplicities are precisely $L^\perp$. For $q\ge3$ form the following finite set $\mathcal P$. In $\Q^E/L^\perp$ use the coordinate vectors as levels, retaining the number of occurrences of each distinct vector. Distribute these multiplicities into unordered parts. Keep a part if the sign rows on the cube or a parity half can be assigned to its levels with each row used at least once, and solving the resulting linear equations for the modes gives a solution. Record the multiset of signed modes on the part, retaining all possible choices but forgetting the row assignment. Then
\[
                   d_{p,M}=\min_{P\in\mathcal P}|G\cdot P|
\]
with empty minimum infinity. Existence of one block over the algebraic closure is given by the same test on just one submultiset.
\end{proposition}
\begin{proof}
A relation kills the leading vector $\chi$ in the degeneration, hence its full orbit. Conversely apply the rational orthogonal projector to $L^\perp$ to the vector of energies. It commutes with $G$. Each entry is fixed by the stabilizer of its own sheet, so belongs to the function field of that sheet. It is integral over the polynomial ring of boundary and target coordinates. The normalization is the polynomial ring of all source coordinates, by finiteness and normality. Thus the entry is a polynomial there. Work with free bottom vertices. Simultaneous rescaling $x_h\mapsto\lambda v^{h_1}w^{h_2}x_h$ acts on all branches with the same character at the energy point. This holds locally near the identity by continuation of the distinct sheets, so the polynomial has degree one and lattice degree $(1,1)$. It must be a scalar times $x_{11}$. The leading vector of the projection is zero, forcing this scalar to vanish. Relations on the normalized family and on the labelled amplitudes are the same, since a bottom normalization rescales all energies by one common factor and the interior targets are independent.

For $q\ge3$ both sign matrices have full column rank, by orthogonality, so each mode is a rational linear combination of levels once an assignment is fixed. A decomposition defined over an extension therefore gives an invariant multiset of the indicated data under its Galois image. This gives the lower bound. Conversely take the fixed field of a stabilizer in the splitting field. Give its group an action on the parts by transport of their data, numbering indistinguishable copies consistently. For each energy distribute its eigenspace into subspaces of the indicated dimensions equivariantly. Indeed its stabilizer acts semilinearly, and the abstract direct sum with bases permuted according to the parts has the same dimension and is isomorphic to this space by Galois descent for vector spaces. Transport to the other energies. These subspaces define joint spaces. Give each part a label generating the fixed field of its stabilizer over the ground field now in use, and transport the labels, separating different orbits by constant shifts. The corresponding operators descend, commute with $H$ and belong to the sector algebra since it is a full matrix algebra over the original field. The signed mode polynomial descends to the label field. This proves attainability even in the presence of repeated levels.
\end{proof}

\section{Two tests on linear pencils}\label{pencils}
Here the boundary entries are free. Absorb the signs of the four squares by multiplying complete colours by constants in $\Q(i)$. Write
\[
 J(x)_{ij}=x_{2i-j},\qquad
 H_c(\lambda)_{ij}=\lambda_{(i+j)/2}\quad(i,j\in I\text{ of colour }c)
\]
with zero entries outside the polygon in the first matrix. The first is half the differential after rescaling. The second is the corresponding block of the half Hessian against the target covector $\lambda$. A singleton means the unique interior point of a missing colour of size one. Write $T$ for the set of singletons. Use the following tests.
\begin{enumerate}
\item The homogeneous polynomial $D_0=\det J/\prod_{s\in T}x_s$ has positive degree and is absolutely irreducible, distinct from the omitted linear factors.
\item At some point with every entry nonzero on $D_0=0$, $J$ has corank one and the covector spanning its left kernel gives nonsingular $H_c$ for represented boundary colours and corank one for missing nonempty colours. For each $s\in T$ there is also a point with just $x_s=0$ and $J$ of corank one satisfying the same conditions except that the singleton block at $s$ is nonsingular.
\end{enumerate}
We can ignore empty blocks. The factors divided out are present since column $s$ has only its diagonal entry.

\begin{proof}[Proof of Theorem~\ref{test}]
The ramification divisor is reduced by the first test. Over general boundary values each component is generically a fold, since the order of the determinant is the ramification index minus one in characteristic zero. At a general point of a branch divisor every critical preimage has the same normal line in the target. This follows by separability on the critical component, which maps finitely onto its image. For fixed normal the equations $J^t\lambda=0$ are linear in the source, with blocks $H_c$ and constant terms given by the boundary. The second test gives their generic ranks, since the vector of a missing colour lies in its own kernel. Those blocks are homogeneous. Thus on the first component every possible critical preimage is determined up to one scalar in each missing colour. Squaring the scalars determines the target by an affine linear map of their squares. Its columns are independent by finiteness, since otherwise a positive-dimensional family would have the same target. This leaves one $U$-orbit. On a singleton component the corresponding scalar is replaced by the forced zero, and the other scalars work as before. These components have distinct branch divisors, since the conormal distinguishes which singleton blocks are singular.

Off the branch, the $U$-orbits of sheets are free. Indeed a nonidentity fixed point has all entries of some missing colour zero, making the corresponding columns vanish. Each meridian from the first component interchanges two orbits equivariantly and fixes everything else. In local fold coordinates the two sheets at one critical point are in different orbits because the critical point has trivial stabilizer. A singleton meridian adds its generator on one orbit only. There are no other generators, by the meridian argument of Section~\ref{germs}.

For detail, identify each of the $n$ orbits with $U$. An interchange is a transposition carrying one translation on its two ends. These edges form a connected graph by transitivity. Translate the origins successively along a spanning tree to remove its edge labels. This gives all ordinary permutations. Remaining edges give equal translations in any two positions, and the singletons give individual translations. The labels together must span $U$, again by transitivity. Thus the joint group is
\begin{equation}\label{joint}
      \{(v_1,\ldots,v_n)\in U^n:\textstyle\sum_j v_j\in U_1\}
                         \rtimes S_n ,
\end{equation}
where $U_1$ is the span of the singleton changes.

No further energy identifications occur. If $b>0$ the energy changes sign under that generator and is nonzero. For $n\ge3$ one can switch signs on one of two specified orbits and a third, excluding any equality between the first two. The independent sign characters also give linear independence by averaging. For $b=0$ the energy is constant on each orbit, and the only invariant equivalences for $S_n$ are equality and the total relation. The latter contradicts trace zero and nonvanishing. The standard rational representation gives the relation assertion. The size conditions follow below. Projecting \eqref{joint} proves the table. The calculation also gives the finite cases of Theorem~\ref{mult}.

At $(2,8)$ the only ordinary variable is at $(1,2)$. Its square is fixed by one target up to a boundary constant. Each remaining variable has square equal to its own target minus a polynomial in the first variable. At the energy point the linear term in the first variable has nonzero coefficient from $(1,0)$. The two choices therefore give independent square classes over the field with the first root adjoined, by the two distinct linear factors in the energy target. This gives $W(B_2)$, with the other singleton doubling the levels.

\subsection*{Verification of the tests}
Here are the details of the finite calculation so that size and characteristic issues can be checked. Use the prime $65537$. The lowest term for weights $w_h$ in $\det J$ is $\prod_{i\in I}x_i$, since in every other permutation term the sum of the weights increases by $2\sum_i\|i-\pi(i)\|^2$. This also gives a squarefree monomial with coefficient one for $D_0$. In any geometric factorization over the residue field the lowest terms partition its variables, since a product giving a monomial has monomial factors. Frobenius fixes each factor after normalization, as the nonconstant factors have disjoint, nonempty leading supports. Thus irreducibility over the residue field suffices. Homogeneity and the unit coefficient ensure that geometric irreducibility there implies it in characteristic zero, by specializing a hypothetical factorization over a number field with primitive local coefficients.

Choose vectors $X,Y$ with $J(X)$ invertible. Factor the characteristic polynomial of $J(X)^{-1}J(Y)$, removing the roots $Y_s/X_s$ once each. Every factor degree of $D_0$ must be a subset sum of the remaining degrees with repetitions, since restriction to $Y-zX$ preserves degree. Intersect the sets for different $Y$. A simple root in the ground field avoiding all zero coordinates gives a smooth point. Check the ranks of the four blocks there. Lifting that root by Hensel's lemma preserves the required nonzero minors. On the singleton hyperplanes lift the other entries directly. At a singleton hyperplane the right kernel is the coordinate line $e_s$ when $J$ has corank one. The derivative of the determinant in $x_s$ is a nonzero multiple of $\lambda_s$, the one entry of the nonsingular singleton block. Thus the removed linear factors are simple and distinct from the residual factor.

\begin{center}\small
\begin{tabular}{@{}lrrr@{}}\toprule
Periods & Pairs tested & Both tests & Separate calculation\\\midrule
$7$ through $160$&6006&6005&$(2,8)$\\
$161$ through $320$&18800&18800& none\\\bottomrule
\end{tabular}
\end{center}
The ancillary program \texttt{cover.py} uses \texttt{triangle.py} to enumerate the lattice points. It records each intersection as a bit mask with the trivial degrees removed. The choice of lines only finds witnesses. No probability estimate enters the two deductions.
\end{proof}

\subsection{Sharp degrees with repeated levels}
\begin{proof}[Proof of Theorem~\ref{alldegree}]
The small size checks used here follow by counting the rows of $\Delta$. For $M\le320$ they are included in \texttt{degrees.py}. For larger $M$ the two gcds are coprime divisors of $M$ of size at most $M/2$. Their sum is at most $M/2+2$ by the product bound. Hence $g\ge M/4-1/2$ and $n\ge2^{g-2}$. In particular $n-1>q$. At smaller periods $n\ge4$ apart from $(2,8)$, and $n-1\le q$ with $b=0$ occurs just at $(2,9),(3,12)$. There the four centred values give a parity half with three modes. Inverting the four rows gives the signed modes as the six half sums over two-element subsets, a multiset defined over the ground field. In all other cases with $b=0$ select one occurrence of each pattern. Their sum is zero. The relation assertion forces all energies to occur, contradicting $n-1>q$.

Suppose $b>0$. Identify the representatives of the opposite pairs with independent coordinate vectors over $\Q$. For $q\ge5$ write the pattern vector as $\sum s_i v_i$ with rational vector coefficients by inversion on the sign rows. Its squared norm is identically one, so distinctness of the characters $1,s_i s_j$ forces pairwise orthogonality of the $v_i$. If all are nonzero the number of values is at least $2^{q-1}>2q$, impossible in a $q$-space spanned by signed coordinate vectors. If $t<q$ are nonzero there are $2^t$ distinct values in their $t$-space. Thus $2^t\le2t$, giving $t\le2$. Each value must occur at least $2^{q-1-t}>2$ times. This proves the field-independent assertion.

At $q=2$ or at $q=3$ with doubled levels use Theorem~\ref{mult}. For $q=3,4$ with simple levels use the proof of Theorem~\ref{degree}. Its partition argument uses only independence and the sign group. In the four-mode case unrestricted sign changes allow all $2^{n/4}$ choices, while even sign changes give half as many. This also explains the dependence on $b$.

It remains to prove sharpness when $q=4$ and the levels are doubled. At $(2,12)$ the preceding mode polynomial suffices. Otherwise $n\ge16$ by the size check. Pair the $n$ opposite pairs in any matching. On two pairs with representatives $x,y$ use
\[
                 ( (x+y)/2,\ (x-y)/2,\ 0,\ 0 )
\]
on a parity half. The four values each occur twice and the signed mode list is independent of the choices. The matching field therefore suffices.

For the converse keep only the supports of the parts in the $n$ pair labels. Each part uses at least two labels by multiplicity, and at most four by independence. It uses both signs of each label by central symmetry of the pattern set. Each label is therefore in at most two parts. There are at most $n/2$ parts. We bound the order of the permutation group of the labels preserving this multiset of supports. This is enough since \eqref{joint} projects onto $S_n$.

Group together labels with identical incidence in the parts, and let $a_3,a_4$ count the classes of sizes three and four. Write $r=n-3a_3-4a_4$. Permuting those classes and the labels in them costs at most $6^{a_3}24^{a_4}a_3!a_4!$. Once the large classes are fixed, at most two parts at each triple can be exchanged. The parts at a quadruple have no other labels. The remaining parts use at least four positions each among at most $2r$ available positive occurrences of the remaining pairs, counting one occurrence of each of the two signs together. Indeed take just the required sign rows and pair opposite rows. On a full cube there are even more positions. This leaves at most $\lfloor r/2\rfloor$ such parts. The kernel of their permutations and the exchanges at the triples can only permute classes of size at most two among the remaining labels. Its order is at most $2^{\lfloor r/2\rfloor}$. The total bound is consequently
\[
     6^{a_3}24^{a_4}a_3!a_4!
         \min\bigl(r!,2^{a_3+\lfloor r/2\rfloor}\lfloor r/2\rfloor!\bigr)
                \ \le\ 2^{n/2}(n/2)! .
\]
For the inequality check even $16\le n\le48$ directly. Above that range use just the second entry of the minimum. That entry with its prefactor already satisfies the inequality for $n=44,46,48$ by direct substitution. Remove one quadruple at cost $24a_4\le6n\le n(n-2)$, or two triples at cost $144a_3(a_3-1)\le16n^2\le n(n-2)(n-4)$. With one triple and no quadruple the inequality is immediate. This proves the bound by induction. Its index in $S_n$ is $P_2(n)$, as required.

For this lower bound a part is recorded with its multiplicities even if some rows are repeated more often than required. Its support is the set of opposite pairs that occur. All the signs of a parity half in four modes occur in opposite pairs of rows, so each support uses at least one copy of each sign of each of its labels. The unused multiplicities can only reduce the number of available positions. The image of the Galois group over an extension preserves the multiset of supports because it permutes the joint spaces. Its index in the original group is at least the index of its permutation image, and at most the degree of the extension by restriction to the splitting field. This proves the bound also for a nonnormal field of definition.
\end{proof}

\section{Free blocks at arbitrary range and period}\label{uniform}
The arithmetic classification does not require the large group in Theorem~\ref{test}. We prove this using four-term relations. The proof exploits the simultaneous changes of sign in \eqref{gate}, so it works even if several folds share a critical value.

\begin{lemma}\label{control}
Suppose $M>320$ and $q\ge3$. On $E/U$ there is a three-dimensional subspace $S$ such that the linear part of the group contains all maps
\[
           (x,y)\longmapsto (A x+B y,y),
          \qquad A\in\mathrm{GL}(S),\quad B\in\operatorname{Hom}(S',S)
\]
for a complement $S'$. The stabilizer of a point has all other orbits of size at least seven. Every relation supported on at most four sheets cancels separately on each $U$-orbit, with the signs of the energies included.
\end{lemma}
\begin{proof}
Use $u=M/k\ge3$ and $v=M/(k-1)$. For an interior index $i$ let $W_i$ be the space of forms $l$ for which $s\mapsto s+l(s)e_i$ is in the linear group, with $l(e_i)=0$ and $l|_U=0$. These form a vector space by composition. Say that $i$ has all forms if both vanishing conditions suffice. The elementary commutator gives
\begin{equation}\label{propagate}
 l\in W_i,\ l(e_j)=1,\quad h\in W_j,\ h(e_i)=0
                        \quad\Longrightarrow\quad h\in W_i .
\end{equation}
Indeed conjugating the first change by the second replaces $l$ by $l+h$.

Choose $t=(1,s)$ with $s=\lfloor v/2\rfloor+1$ except that for $k=3$ increase it by one if necessary to have $s\equiv M\bmod2$. We have $2\le s<u$ and $v<2s<2u$. For $k\ge4$ one has $v-u=u/(k-1)$ and $v/2+1<u$ for $u\ge3$ in our range (at $k=4$ use $u>80$). For $k=3$ use $u>106$. We show that $t$ has all forms.

Mark $t$, and then mark any interior endpoint of a primitive double interval centred at a marked point, provided neither endpoint is $t$. By \eqref{gate} and \eqref{propagate}, each such interval gives its endpoint form in $W_t$. First mark $(2,2s)$ using $(0,0)$. All interior points of row two are then marked by stepping in either direction within that row. For an interior point of row one other than $t$, pair it with a point of the same parity in row three. The midpoint in row two is interior, and the interval is primitive on either side. For $k\ge4$ both parities occur in row three since $3u-2v>2$ (use $u>320/k$ for $4\le k\le9$). For $k=3$ this marks all points having the parity of $M$. The two neighbours of $t$ are already marked from $t$ whenever interior. Each remaining point of the other parity is reached from its neighbour towards $t$, with the other endpoint still distinct from $t$.

To continue to higher rows, for an interior point of even first coordinate choose an endpoint of matching colour in row two. Both parities occur there. For an odd first coordinate use $(1,0)$ or $(1,1)$. These endpoints avoid $t$, and the midpoint is interior in a smaller row. Even if the segment has intermediate lattice points, stepping from the midpoint uses no endpoint $t$ since its first coordinate along the segment can be one only at the chosen end. Hence every point is marked.

It follows that $W_t$ contains the difference of any two signs of the same colour away from $t$, taking boundary signs as zero. Indeed subdivide their segment into double primitive intervals. For a segment passing through $t$ use a third point of this colour off the line. Such a point exists because the colour of $t$ occurs in row three and also at $(1,s-2)$, so its points off $t$ span the plane together with $t$. Where a segment lies on the boundary the desired relation between its boundary endpoints is zero. Thus all forms annihilating $U$ and $e_t$ occur.

If $j$ is the midpoint of a primitive double interval with endpoint $t$, then $j$ also has all forms. Use its endpoint form in $W_j$ taking value one on $e_t$. Apply \eqref{propagate} with $j,t$ in that order, and add back the endpoint form to obtain those with value one on $e_t$. In particular this works for
\[
         j_1=(1,s-1),\qquad j_2=(2,(s+r)/2)
\]
where $(3,r)$ has the colour of $t$. The three coordinates $t,j_1,j_2$ are independent modulo $U$. Indeed the two row-one points have different colours, and colour $11$ if missing has at least two points in row one (when $u=3$ it meets the boundary). Colour $01$ if missing has another point besides $j_2$: row two has width at least four for $u\ge6$ in the stated range, and for $3\le u<6$ row four has width $4u-3v>2$. This proves independence. Elementary row additions and changes from the complementary coordinates now give the stated maps on their span $S$. Translations give the assertion on stabilizers.

It remains to check the relation assertion before forgetting signs. In the orbit of the bit functional at $(1,1)$ under the linear group some form takes value one on $e_t$. Indeed a primitive double interval gives the endpoint form in the span of the orbit as soon as some orbit element is nonzero on the midpoint. Follow the reachability proof of Theorem~\ref{mult}. All orbit elements have the same restriction to $U$. Once nonzero on one of the three chosen vectors, every form with this restriction and nonzero on at least one of them occurs in the orbit. To see this, two such forms taking value one on the same vector differ by an allowed row addition there. For two different vectors use an intermediate form taking value one on both, possible by independence.

By the leading-root argument of Proposition~\ref{relations} a relation $(a_s)$ is orthogonal to every sign character in this orbit. Multiply by the fixed sign character $\chi$ and sum along $U$, giving the function
\[
                       \bar s\longmapsto\sum_{z\in s+U}\chi(z)a_z .
\]
Its Fourier support on $E/U$ is confined to the characters whose corresponding forms agree with the initial bit on the three chosen coordinates. This is one coset of the annihilator of $S$. Its absolute value is therefore constant on each $S$-coset, of size eight. Support of size at most four forces it to be zero, as claimed.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{uniformclass}]
For $M\le320$ use Theorem~\ref{alldegree}, and for $q=2$ use Theorem~\ref{mult}. Assume $M>320$ and $q\ge3$. If $b=0$ no four energies can sum to zero, allowing repetitions, by Lemma~\ref{control}. Yet such a sum occurs on any cube or parity half. For odd $q$ partition the indices into three nonempty odd sets. From one pattern take also the three patterns obtained by reversing two sets, so that each bit has mean zero. For even $q$ use opposite rows twice.

When $b>0$ replace each representative of an opposite pair by a different coordinate vector, extending by signs. Every four-term identity on the pattern values remains true vectorially by Lemma~\ref{control}. For $q\ge5$ this forces the resulting function on the patterns to be linear. Indeed its second difference under any two disjoint pair flips vanishes, by the parallelogram identity of the original linear function. In the character expansion on a parity half, a subset with at least two elements both in it and outside it is detected by two disjoint pairs crossing the subset, so its coefficient is zero. Complements represent the same character up to sign on a parity half. The four-pattern zero sum removes the constant. On the full cube use two disjoint single flips instead and remove the constant by opposite rows. The vector argument of Theorem~\ref{alldegree} now excludes such a block.

For $q=3,4$ a full cube likewise gives a linear function of signs with values in the signed coordinate vectors. Orthogonality again leaves at most two nonzero coefficients. This rules out a full cube for $q=3$ at multiplicity one and for $q=4$ at either multiplicity. On the parity half at $q=3$ with simple levels the zero sum forces two opposite pairs. At $q=4$ opposite rows force between two and four pairs. In either case the supports on pair labels would give a Galois-invariant family of subsets of sizes two through four, with each label in at most two subsets. The stabilizer of a label would preserve the union of its neighbours, a nonempty set of size at most six. This contradicts Lemma~\ref{control}. At $q=3$ with doubled levels the construction using $H^2$ works. Over a splitting field grouping pairs as in Theorem~\ref{alldegree} gives all the finite cases. This completes the classification.
\end{proof}

\section{The signed group in every range}\label{unconditional}

\begin{maintheorem}\label{unconditional-group}
Let $p\ge2$ and $M\ge 2p+3$. The group and rational relation conclusions of Theorem~\ref{test} and the least degrees of Theorem~\ref{alldegree} hold without the two pencil hypotheses, including the separate case $(2,8)$. More precisely the group of the joint sheets is \eqref{joint} at every period under consideration. Consequently once $M>320$ the energy group is $S_n$ if $b=0$, and $W(D_n)$ otherwise.
\end{maintheorem}

For example, at $(p,M)=(7,57)$ the four interior counts in order $00,01,10,11$ are $6,6,6,10$ and the last colour alone is missing on the boundary. Hence $U=C_2$, $U_1=0$, $\mu=1$ and both actions are $W(D_{2^{27}})$ on $2^{28}$ sheets. Here $q=7$, so there is no block even over the algebraic closure. This specialization determines neither the degree nor the rationality of the fixed coefficient branch.

The finite calculations in Section~\ref{pencils} give the energy and degree assertions through $320$. A second finite verification below also gives the joint group there. We prove the uniform step by following a critical point as a second target approaches zero. This distinguishes the critical values even when the first term of their expansion is the same. Throughout, an interval means three consecutive lattice points on a line, with the middle point interior to the triangle.

\subsection{A second small target}

Write $D_i=V_i^\perp$ in the binary dual space. Use $\xi_j$ for evaluation at $j$, interpreted as zero at boundary points. A primitive interval centred at $i$ with endpoints $a,b'$ gives
\[
                        \xi_a+\xi_{b'}\in D_i .
\]
The first correction in the proof of \eqref{gate} gives this assertion. We will need it for the same space $V_i$ in all directions.

Here are two details about the choice of coordinates. We may fix $y_j$ for $j\ne i$ and solve for the critical value of $y_i$. Indeed near the limiting fold the critical image is a graph over these coordinates and the boundary by the implicit function theorem. Equality of graphs gives equality on the general line used in \eqref{lift}. Conversely the slopes off $i$ can be put equal to zero with independent intercepts. To see this take $d_j(c_i-c_j)$ as intercept parameters and $z-c_i$ as line parameter. The recursion divides only by the nonzero initial roots, constants and $d_i$. Thus equality on the general line gives equality of graphs.

The equivalence of signs on these graphs is independent of the positive integral quadratic form used in scaling. To verify this write the coordinate factors as $\rho_h$ and scale targets by $\rho_h^2$. The coefficients of the nonsquare terms change by
\[
                      \rho_{j-v}\rho_{j+v}/\rho_j^2 .
\]
Fix a small polydisc of the normalized variables $X_{\partial\Delta},y_{j\ne i}$ about general nonzero values and choose their initial root branches. For all these ratios sufficiently small the critical graphs with the chosen labels are holomorphic by the same implicit equations. An identity of germs in the parameters for one scaling holds for each sufficiently small positive value of its parameter. At such a value it holds also for all nearby choices of the factors $\rho_h$. Indeed their ratios to the chosen factors give diagonal changes close to the identity on source and target, preserving the corresponding local branches. Now interpolate logarithms of the positive factors. The smallness conditions are linear inequalities on the logarithms. Analytic continuation along this path proves the assertion in both directions.

\begin{lemma}\label{secondroot}
Suppose some member of $D_i$ is nonzero on $e_j$, where $j\ne i$. Every primitive interval centred at $j$ with endpoints $a,b'$ different from $i$ gives $\xi_a+\xi_{b'}\in D_i$.
\end{lemma}
\begin{proof}
Make the primitive direction of the interval uniquely shortest up to sign, with squared length $m$. Put $\epsilon=t^m$. On the critical graph at $i$ take $y_j=\epsilon^2 Y$ and $X_j=\epsilon Z$. Keep the remaining targets other than $y_i$ fixed. Divide row $j$ by $\epsilon^2$ and the determinant equation by $\epsilon$. All terms are regular. At zero the limiting equations for the small variables are
\[
                      X_i Z=0,\qquad Z^2=Y-A,\qquad
        A=2(-1)^{v_1+v_2}X_a(0)X_{b'}(0).
\]
The omitted factor in the determinant is nonzero. In particular $A$ is nonzero, independent of the two small coordinates, and has just two possible signs for fixed remaining parameters. On compact paths avoiding both possible values, these solutions with $X_i=0$ and $Z\ne0$ lift uniquely for small $t$. A circuit of one value exchanges the two roots precisely in the corresponding sign classes.

To identify the labels on entering this region put $y_j=s^2$, $X_j=sZ'$ and divide as before by $s^2,s$. For small $s$ with $\epsilon/s$ small the coefficients are regular in $s,t,\epsilon/s$, temporarily treating the last ratio as independent after extracting $\epsilon^2$ from the off-diagonal terms. At the origin the relevant equations are $X_i Z'=0$, $(Z')^2=1$. Hence the branches continue from a fixed small $s$ to $s=\epsilon\sqrt{Y_0}$ with fixed sufficiently large positive $Y_0$, along the positive radius. This identifies the two signs up to the common choice of root. One may take the other parameters general throughout.

A circuit must preserve every identity of critical values. If a difference in $V_i$ changed the sign of $A$, continuing the two identical graphs around one of the two values would change their difference by $e_j$. This would give $e_j\in V_i$, contrary to the assumption. The continuation applies to identities on a neighbourhood of the starting parameters, with the same loops for a small open of them. Returning along the entrance path gives the identity for all small $t$, hence for the germs. This proves the lemma.
\end{proof}

For an interior point $o$, mark $o$ first. At a marked centre mark both interior endpoints of each primitive interval avoiding $o$ as an endpoint. Longer intervals avoiding $o$ throughout (apart from a possible centre) work by stepping out successively whenever $o$ is not an endpoint of an intermediate step. In using a segment with centre $o$ the first step is always available. We give the details for the segments used below. At every step its endpoint form belongs to $D_o$, by the first correction or Lemma~\ref{secondroot}. A marked endpoint has a form nonzero on it. If all centres become marked, any two points of the same colour joined by a segment avoiding $o$ have equal bits on $V_o$, where boundary bits are zero. Subdivide into successive double steps. The claim also holds on a boundary segment and when $o$ occurs only as the middle of a step.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
 \begin{scope}
 \draw[Ink,thick](-1.8,0)--(1.8,0);
 \draw[Teal,very thick] (0,0)--(.86,.92)--(1.72,1.84);
 \fill[Blue](-1.8,0) circle(2.2pt) node[below]{$a$};
 \fill[Blue](1.8,0) circle(2.2pt) node[below]{$b'$};
 \fill[Teal](0,0) circle(2.6pt) node[below]{$j$};
 \fill[Rust](.86,.92) circle(2.6pt) node[left]{$i$};
 \fill[Teal](1.72,1.84) circle(2.2pt);
 \node[Ink] at (-.62,1.48){$\xi_a+\xi_{b'}$};
 \draw[Blue,->](-.60,1.20) to[bend right=12](-.15,.16);
 \end{scope}
 \begin{scope}[shift={(5.15,.52)}]
 \draw[Ink,->](-2,0)--(2.4,0) node[right]{$Y$};
 \fill[Blue] (-1.32,0)circle(2.4pt) node[below]{$-A$};
 \fill[Rust] (.48,0)circle(2.4pt) node[below]{$A$};
 \draw[Rust,thick,->] (1.085,0) arc (0:325:.605);
 \draw[Rust,thick] (1.085,0)--(1.87,0);
 \fill[Ink] (1.87,0)circle(2pt) node[below]{$Y_0$};
 \node[Ink] at (.15,1.1){$Z^2=Y-A$};
 \end{scope}
\end{tikzpicture}
\caption{At a critical point over $i$, one sign at $j$ can be reversed by encircling $A$ while the sheets belonging to $-A$ return unchanged. This detects the sum of the two endpoint bits. We rotate the target line to draw $A$ on the real axis.}
\label{fig:second}
\end{figure}

\subsection{The two directions of propagation}

We prove two facts about the triangle, writing $M>320$. There is an interior point $o$ with
\begin{enumerate}
\item $V_o=U+\langle e_o\rangle$,
\item starting at $o$ and adjoining the centre of any interval having a point already obtained as an endpoint gives every interior point.
\end{enumerate}
In the first assertion we move from centres to endpoints, and in the second we move from endpoints to centres. The second assertion needs a separate argument.

Let $w$ be the least lattice width, the least range of a nonconstant integral linear coordinate on $\Delta$. We have
\[
             3\le w\le 2\sqrt{M/3},\qquad L=M/w>15 .
\]
For the lower bound the three values are $0,a,ka+Mb$ with $a,b$ integers. Take $a\ge0$ and use $k\ge3$, $M\ge2k+1$. For the upper bound use the lattice of increments of barycentric coordinates, recording just the first two increments. Its covolume is $1/M$. The unit hexagon $\max(|u|,|v|,|u+v|)\le1$ has area three. The smallest nonzero norm is $w/M$, since the determinant with a primitive lattice vector gives a primitive linear coordinate whose three pairwise differences at the vertices are, up to signs, $M$ times its barycentric increments. Minkowski's convex body theorem gives the bound.

Complete a minimizing coordinate to lattice coordinates. The vertex heights are $0,h,w$, with the orientation chosen so that height zero is a single vertex, denoted by $P$. The row lengths are linear from zero to $L$ at $h$, then linear to zero at $w$ if $h<w$. In particular an interior height $r$ has row length at least $L\min(r,w-r)/w$. Changing lattice coordinates merely permutes the colours. Two central rows with consecutive heights have more than four points each, so no missing colour is a singleton. For a flat side at the top use the same length formula with $h=w$.

First suppose $w\ge5$. Put $r=\lfloor(w-1)/2\rfloor$. Each row from $r-1$ through $r+2$ has length greater than four. For $5\le w\le8$ use $L\ge321/w$, and for $w\ge9$ use $(r-1)/w\ge3/10$. In rows $r-1$ and $r+1$ choose points of matching parity each with both horizontal neighbours in the triangle. Mark their midpoint $o$ in row $r$. This marks the two points and hence all interiors in their rows by horizontal steps. Each point of row $r$ other than $o$ pairs with a point in row $r+2$ of the same colour. The midpoint in row $r+1$ marks it. The same operation reaches all interiors of row $r+2$ using partners in row $r$ away from $o$. For all higher and lower rows pair with an interior point of matching colour in the central rows, avoiding $o$ and using a strictly intermediate row for the midpoint. For instance above $r+2$ use row $r+1$ or $r+2$, and below $r-1$ use $r-1$ or $r$. If a step is longer than primitive, start at the midpoint and step out along the segment. The chosen ends ensure that $o$ cannot intervene.

For $w=3,4$ use row one. Start from its intersection with an edge from $P$ to a vertex at height $w$, and take $o$ to be the second lattice point, counting a lattice endpoint if present. Its distance along the row from this end is in $[1,2)$. Thus $2o-P$ has both neighbours in row two, of length at least $L/2$. The interval at $o$ marks it and hence the whole interior of row two. For $w=4$ rows one and three now mark each other through row two and both parities occur away from $o$. For $w=3$ use a vertex in row three. This marks all other points of row one of its parity. The immediate neighbours of $o$ are marked directly if interior. An unmarked interior point of the other parity at distance greater than one can use the neighbour towards $o$ as centre except at distance two. There use the neighbour away from $o$, which is available since $o$ is second and the row has length at least $L/3>20$.

To compare signs on a segment where $o$ obstructs the subdivision it is enough to connect its endpoints through a point of that colour off the line. An obstruction requires the colour of $o$. For $w\ge4$ this colour occurs on a second long row and at several points of the row of $o$. For $w=3$ there is no earlier point of that colour on row one, and a segment between rows one and three cannot have $o$ in its interior. This proves the first assertion, since the colour changes and $e_o$ already preserve the critical value.

For the second assertion it suffices to show that any nonempty set $F$ of interiors closed under taking interior endpoints from a centre in $F$ contains $o$. Indeed the complement of the points obtained in the second assertion is such a set if nonempty. The closure applies to longer symmetric intervals by stepping out. In particular if a point of $F$ has both horizontal neighbours in the triangle the entire interior of its row belongs to $F$.

We claim $F$ contains a point with all barycentric coordinates at least $w/M$. Choose $x$ maximizing the smallest coordinate $\delta$ in $F$. Suppose $\delta<w/M<13/200$. Write its coordinates as $\delta,A,B$ relative to vertices $P_0,P_1,P_2$. Neither $A$ nor $B$ can exceed $(1+\delta)/2$, by reflecting the corresponding vertex across $x$. Thus both are at least $(1-3\delta)/2$. There can be no lattice point $y$ with
\[
             y_0<\delta,\qquad y_1,y_2<1-4\delta
\]
in the triangle, since the reflected point would have all coordinates greater than $\delta$. The side $P_1P_2$ is therefore primitive, by taking a point in its middle third.

Write $\delta=R/M$. Along the lattice line $y_0=s/M$ the second coordinate of lattice points has one residue $s\theta$ modulo one. This follows by completing the primitive side to a lattice basis. For $1\le s<R$ these residues have distance at most $4\delta$ from zero. Otherwise the representative between $4\delta$ and $1-4\delta$ gives a forbidden $y$. If $R\ge2$, the signed representatives in $[-4\delta,4\delta]$ are successive multiples of the first one without wraparound, since $12\delta<1$. Thus
\[
          \|A\|_{\mathbf R/\mathbf Z}\le4\delta R/(R-1).
\]
For $R\ge3$ this is at most $6\delta<(1-3\delta)/2$, and for $R=2$ use $\delta=2/M$. Both contradict the bounds on $A,B$.

For $R=1$ the nonzero lattice vector $2x-P_1-P_2$ has barycentric increments, in units of $1/M$, of the form $(2,c,-2-c)$ with $-3\le c\le1$. Since $w\ge3$, up to exchanging the last two coordinates these must be $(2,1,-3)$. Reflect $P_1$ across $x$ to obtain $(2,1,M-3)/M$, then reflect $P_2$ across the new centre to obtain $(4,2,M-6)/M$. Both points are interior and in $F$, contradicting maximality. This proves the claim.

At this point both horizontal neighbours belong to the triangle, by the barycentric description of $w/M$. Thus one whole interior row of length at least two is in $F$. If its length is less than four, reflect the vertex at the thin end of that side of the length graph across centres of the row. The row twice as far from that end still precedes the maximum when approached from that end, since $L>15$. It has twice the length. In it choose a point of matching parity to the vertex with both horizontal neighbours. Its midpoint with the vertex is interior and in $F$, so this next row has all of its interior in $F$ as well.

The interior heights with length at least four form an interval. Starting with any such full row in $F$, pass to the next one in either direction. Use as other endpoint a lattice point in the preceding row on the opposite side. That row contains a vertex or has length at least two by concavity. In the desired row choose a point of matching parity with both neighbours. The midpoint lies in the known row and is interior. This proves that every such row has its entire interior in $F$. In particular $o\in F$, proving the second assertion.

\subsection{Recovering the translations on the individual orbits}

\begin{proof}[Proof of Theorem~\ref{unconditional-group}]
Suppose $M>320$. By the first assertion a switch at $o$ is one equivariant transposition of two $U$-orbits. Consider the graph of all its conjugates on $E/U$. Translations preserve the graph, so the component of zero is a linear subspace, invariant under the linear operations \eqref{gate}. It contains the image of $e_o$. Applying an operation whose endpoint is already present and subtracting the starting vector adds the centre. By the second assertion this component is everything.

Translate the origins on the individual orbits along a spanning tree, as in the proof of Theorem~\ref{test}. The group now contains an ordinary $S_n$. Every switch at every index exchanges orbits in pairs with equal translations at their two ends, since $e_i\notin U$ and the switches commute with $U$. Moreover every such switch fixes at least one orbit pointwise. Otherwise $V_i=E$. But every interior centre admits an interval with an interior endpoint, since otherwise its singleton would be a closed set $F$ in the preceding proof, which contains whole long rows. The first correction rules out $V_i=E$.

Remove the ordinary permutation of each switch. The resulting vectors in $U^n$ have sum zero and have at least one zero entry each. Their entries together span $U$ by transitivity on the joint sheets. Given a nonzero entry, add to its vector the conjugate exchanging its position with a zero position. This gives the same entry on just two positions. Conjugation by $S_n$ therefore gives the whole sum-zero group. This proves \eqref{joint}, as there are no singletons. The energy and rational relation arguments of Theorem~\ref{test} and the support and descent arguments of Theorem~\ref{alldegree} apply verbatim.
\end{proof}

In particular the extension degrees in the rows with $q=4$ are sharp in arbitrary range. This argument does not require irreducibility of the critical determinant. It only needs one critical value with the prescribed stabilizer.

\subsection{A second finite verification}
The interval argument also gives an independent check in the small triangles. This verifies the joint group even at $(2,8)$. Here are the finite tests, implemented using only integers in \texttt{intervals.js}.

Identify the boundary points with one another in an equivalence relation whose other classes start as singletons. For a proposed $o$ apply the marking rule, joining the two endpoints of each interval used. The number of final classes minus one bounds $\dim V_o$ above, since bits agree in each class and vanish on the boundary. We always have the lower bound $\dim(U+\langle e_o\rangle)$. For each of the $24806$ pairs through $M=320$ the following conditions hold.
\begin{enumerate}
\item For every singleton $s$ the upper bound at $s$ equals $\dim U$. Thus $V_s=U$ and the corresponding translation is available on any one orbit. There are $23$ singletons in $22$ triangles.
\item There is a nonsingleton $o$ with upper bound $\dim U+1$ from which every nonsingleton is obtained by the second direction of propagation.
\item Except at $(2,8)$ each nonsingleton is the centre of an interval with an interior endpoint.
\end{enumerate}
For the enumeration start with the two bottom vertices. For each second coordinate $r=1,\ldots,M$ take $a=\lceil kr/M\rceil$, keeping the point if $(a-1)M\le pr$ and recording equality on either side as boundary. For each interior centre reflect all interior points and retain lattice pairs in the triangle at primitive distance from the centre. An interval with two boundary ends contributes no constraint. These lists suffice for the two finite closures.

The nonsingletons span $E/U$. Accordingly the connected graph argument gives all permutations. Modulo translations by singletons the zero-entry argument again gives the whole sum-zero group. At $(2,8)$ the singleton directions already span $U$. This proves the joint formula throughout independently of the pencils.

\subsection{The smallest normal field}

\begin{corollary}\label{normal-field}
Suppose $1<d_{p,M}<\infty$ and let $K$ be either ground field. Let $L$ be the splitting field of the energies and $L_2$ the splitting field of their squares. There is a smallest Galois extension of $K$ admitting the decomposition. It is
\[
\begin{array}{c|cc}
 &\text{field}&\text{degree}\\\hline
 q=3,\ \text{or }q=4,\ \mu=2& L_2& n!\\
 q=4,\ \mu=1& L^{\langle-1\rangle}& 2^{n-1-[b\ge2]}n!.
\end{array}
\]
Here $-1$ reverses all energies simultaneously. The normal closure of any finite field of definition contains the indicated field. In particular no tower of radicals suffices.
\end{corollary}

\begin{proof}
In these cases $n\ge8$ by the row count (through $320$ one can loop over the same triangles, and above $320$ use $n\ge2^{g-2}$). Suppose a decomposition exists over a Galois extension. The remaining subgroup on the energies is normal. Its image on the pair labels, if nontrivial, contains $A_n$. The supports in the proof of Theorem~\ref{alldegree} have size between two and four, with each label occurring in at most two supports. Hence a label has at least one and at most six neighbours. The point stabilizer in $A_n$ is transitive on the other $n-1$ labels, which is impossible. Thus the extension contains $L_2$.

For $q=3$ or doubled levels the matching construction is defined over $L_2$. In the remaining case the subgroup of sign changes, being normal, is invariant under all coordinate permutations. If it has a nonconstant element then adding its conjugate by a transposition gives a change on two prescribed coordinates after permuting. Choose these in different parts of the partition into fours. It changes the signed mode list on both parts by the Hadamard calculation, which contradicts descent. Thus only the common reversal can remain. That reversal belongs to the group since $n$ is even, and it preserves the signed lists on every part. The descent of Proposition~\ref{relations} proves sufficiency. Normal closure gives the general assertion, since both displayed fields have an $S_n$ quotient and radical towers in characteristic zero have solvable normal closure.
\end{proof}

\section{Irreducibility and the ranks of the four pencils}\label{both}
We answer the two questions implicit in the finite tests of Section~\ref{pencils}. This gives a second proof of the group and of the sharp degrees, without analytic continuation of the second root.
\begin{maintheorem}\label{pencilall}
Both tests of Section~\ref{pencils} hold in every range $p\ge2$ and period $M\ge2p+3$, except for $(2,8)$, treated separately there. In particular for $M>320$ the ramification hypersurface with free boundary is geometrically integral and the general branch value has one orbit of critical points.
\end{maintheorem}

\subsection{A determinant for a lattice polygon}
The following factorization works on any finite convex lattice polygon. Form the directed graph on the interior points with an arrow $i\to j$ for $j\ne i$ whenever $2i-j$ belongs to the polygon. We use all lattice points of the polygon for the variables.
\begin{proposition}\label{factor}
In characteristic zero the absolute irreducible factors of $\det(x_{2i-j})$ are precisely the principal determinants of the strongly connected components, each with multiplicity one.
\end{proposition}
\begin{proof}
Triangular ordering gives the product. Work in one component. The term of least weight for $w_i=\|i\|^2$ is the product of the diagonal variables, with coefficient one. A nontrivial factorization would partition these variables into two nonempty sets, since the factors are homogeneous. Substitute $t^{w_i}x_i$ throughout and divide each factor by its initial term. In the formal logarithm of the first normalized factor only variables of the first set can occur in denominators, and similarly for the second.

Scale rows and columns so that an entry becomes $t^{2\|j-i\|^2}x_{2i-j}$, then divide each row by $x_i$. The logarithm of the resulting determinant is the series of traces of powers of the off-diagonal matrix with coefficients $(-1)^{l+1}/l$ for length $l$. Choose a closed walk meeting both sets of least cost, where the cost of an arrow is $\|j-i\|^2$. Such a walk is a simple cycle, since splitting at a repetition leaves a mixed walk in at least one part. Its steps are primitive. Indeed subdividing a longer step into primitive steps keeps all reflections in the polygon and all intermediate points interior. They belong to the same component since the walk closes, and this decreases the cost.

In the Laurent monomial of this cycle the last vertex of each run of one part of the partition survives in the denominator. If that vertex $k$ were $2i-j$ on an arrow $i\to j$, we could follow $i\to k$ and then the original cycle from $k$ back to $i$. This is shorter, has the same cost on the replaced arrow, and still meets both sets since the successor of $k$ belongs to the opposite set. Thus both sorts of denominator occur.

Finally all contributions to that Laurent monomial at this cost have the same sign. Each must be a least mixed cycle. The monomial determines
\[
 \sum_{i\to j}\bigl((2i-j)(2i-j)^t-ii^t\bigr)
                       =2\sum_{i\to j}(i-j)(i-j)^t .
\]
On primitive steps the quadratic form $a^2+ab+b^2$ is odd, so this matrix determines the parity of the length. The coefficient is nonzero, contrary to the two logarithms.

For clarity, the denominator argument uses the cyclic order of the walk. The reflected vertex $k=2i-j$ differs from $i,j$. The path from $k$ to $i$ in the old cycle includes the edge leaving $k$, even when that edge ends at $i$. Replacing the complementary path by $i\to k$ deletes at least one further positive cost. The new arrow is allowed because its reflection is $j$. Hence the contradiction works also for a run of length one.
\end{proof}

For $M>320$ the two directions of propagation in Section~\ref{unconditional} give strong connectivity. The forward marking reaches all vertices, and in the other direction every vertex reaches the chosen centre. In particular there is no singleton. We now work on this irreducible determinant. Its general point has corank one by the derivative criterion. We must obtain the Hessian ranks as well.

\subsection{Two interior heights}
Suppose $w=3$ in the lattice coordinates of Section~\ref{unconditional}. Write $\lambda$ for a nonzero normal spanning the left kernel, allowing arbitrary scaling. The two interior heights are one and two. All indices of a single colour lie in just one of these two rows. The matrix $H$ with blocks $H_c$ is therefore the direct sum of two matrices depending on separate rows of $\lambda$.

We record a dimension argument. On a smooth dense stratum of the closure of the normals, let $K_c=\ker H_c$, $k_c=\dim K_c$ and $k_0=\sum_c k_c$. Differentiating the kernel equations along this stratum shows that its conormal contains all products of two vectors of $K_c$, interpreted as polynomials with the exponents of the product divided by two. The span of these products has dimension at least $k_0$. Indeed the quadratic map given by the sum of squares on $\bigoplus K_c$ is finite, by the leading powers argument with zero boundary. The dimension of its image is $k_0$. The same proof applies separately on each row.

Conversely for fixed $\lambda$ the solutions of $J^t\lambda=0$ have dimension at most $|B|+k_0$, by first fixing the boundary. The incidence from the general critical point, with its scalar of normals, has dimension $g+|B|$. Thus the normal locus has codimension precisely $k_0$, and the equations for fixed $\lambda$ are soluble for arbitrary boundary values. In particular each $v\in K_c$ satisfies
\begin{equation}\label{boundarynormal}
       \sum_{j\in I_c}v_j\lambda_{(j+b')/2}=0\qquad(b'\in B_c).
\end{equation}
Here the subscripts denote colour. Moreover the normal locus is the product of the closures of its two row projections. Indeed their codimensions are at least the two row nullities, which already sum to the full codimension.

Each row projection spans its full coordinate space. To see this, set all boundary variables to zero. Then $J$ is a direct sum over the two rows. In the chosen row number the consecutive interior points from zero, and let the even and odd lists have sizes $n,m$, with $n=m$ or $n=m+1$. Both sizes exceed two by the width bound. The row map on a kernel candidate is polynomial multiplication
\[
                       X_0 U_0+zX_1U_1 ,
\]
where the lists of coefficients of $X_i,U_i$ have the indicated sizes. Choose $X_0,X_1$ of full degree and nonzero constant term, with greatest common divisor $z-1$. The kernel is the line generated by $(zX_1,-X_0)/(z-1)$, by the degree bounds. The left kernel is evaluation at one. Choose the other row invertible by the diagonal term. This point of corank one gives a normal in the closure, since on the corank-one open the kernel line is regular. Replacing one by any nonzero root gives all evaluations, proving the spanning assertion.

There is a vertex on height zero and one on height three. Thus in each interior row at least one parity has a boundary point of its colour on a different height. Its kernel is zero. Otherwise hold that row normal fixed and vary the other row normal independently in \eqref{boundarynormal}. The midpoints are distinct positions of the other row, contradicting the spanning assertion. For the remaining parity, if the nullity is $a>0$, the span of its products has dimension at least $2a-1$ by using the first and last elements of a basis in echelon order and counting leading exponents. The row codimension is $a$, so $a=1$. A boundary point of that parity in the same row would impose one further condition. Indeed for any fixed nonzero kernel vector of length $m'$ the $m'$ equations against its own interior positions and the equation against that boundary point are independent on the row normal, by injectivity of multiplication by a nonzero polynomial. Varying the vector projectively leaves codimension at least two. This proves the required ranks, since a missing colour has its own nonzero vector in the kernel at the general point.

\subsection{A real form of the four Hessians}
Now let $w\ge4$. We choose a point $o$ and a basis $e,v$ of the lattice so that $o\pm e,o\pm2e$ are interior, $o-v$ belongs to the triangle, $o+v$ is interior and $o+2v$ belongs to the triangle. Take $e$ horizontal. If $w=4$, use the vertex at height zero as origin, measure horizontal distances inwards from the side joining it to height four, and take $o=v$ at height one at distance between three and four. At heights one through three the lengths are at least $L/4>20$, as required. For $w\ge5$ use rows $r-1$ through $r+2$ with $r=\lfloor(w-1)/2\rfloor$. Their lengths exceed five. For $5\le w\le14$ use $321(r-1)/w^2>5$ and for $w\ge15$ use $L>15$ and $(r-1)/w\ge1/3$. Take $o$ at height $r$ nearest the point at distance $5/2$ inside the same long side, rounding inwards in a tie. Take $v$ of height one with horizontal displacement nearest the slope of that side per unit height. The rounding errors give the asserted inclusions.

Let $Q(ae+bv)=a^2+ab+b^2$, and let $t>0$ tend to zero. Substitute $x_i=(\sqrt{-t})^{Q(i)}X_i$ and scale the rows and columns of $J$ by $(-t)^{-Q(i)}$ and $(\sqrt{-t})^{Q(j)}$, respectively. The resulting matrix has entries
\[
                       N_{ij}=(-t)^{Q(j-i)}X_{2i-j}.
\]
Put all $X_j=1$ except $X_o$. Impose $\det N=0$ on the simple branch starting at $X_o=0$. By eliminating the other diagonal entries,
\[
             X_o=m t^2+O(t^3),\qquad
 m=\#\{d:Q(d)=1,\ o+d\in I,\ o-d,o+2d\in\Delta\}\ge3.
\]
Indeed these are the returning paths of length two at order two, including the directions $e,-e,v$. The complementary principal minor is a unit. Normalize the left kernel of $N$ by $\lambda_o=1$.

\begin{lemma}\label{positive}
Every $\lambda_j$ has positive leading coefficient. Write $D_j$ for its order. It is the least cost of a path from $o$ to $j$ using primitive arrows, with cost
\[
                   Q(d)+2[\,i-d=o\,]\quad\text{on } i\to i+d .
\]
\end{lemma}
\begin{proof}
Solve the equations off $o$ by the geometric series for the complementary inverse. The terms are paths from $o$ avoiding a return to $o$, with edge factors $-(-t)^{Q(d)}X_{i-d}$. There are only finitely many below any order. Primitive factors are positive, and primitive paths reach every point by Proposition~\ref{factor} and subdivision.

Consider a step $i\to i+nd$ with $d$ primitive and $n\ge2$. Its order is at least $n^2 Q(d)$. Subdivision costs at most $nQ(d)+2$, since at most one reflection uses $o$. If the new path visits $o$ again, discard the part up to the last visit. Equality in a shortest path is possible only for $n=2$, $Q(d)=1$, with $i=o+d$ or $i=o$. Indeed a penalty at the first primitive step requires $i-d=o$, and at the second requires $i=o$, in which case the first step from $o$ has reflection $o-d$ and the second reflects $o$.

When $i=o$ the long arrow from $o$ to $o+2d$ has cost four, whereas the two short arrows cost four as well. When $i=o+d$ the entry to $o+d$ must be direct at cost one since $o-d$ is present. It follows that ties occur only in the initial straight portion from $o$, up to $o+3d$. At $o+2d$ the short route contributes $m$ and the long route, if allowed, contributes $-1$. At $o+3d$ the all-short route contributes $m$ and at most two shortcuts contribute $-1$ each. More explicitly, replace each long arrow of a shortest path by its primitive subdivision. The result is simple by positivity of costs. All long arrows giving the same subdivision must replace the first two steps or steps two and three in this initial straight portion, and the two replacements overlap. Thus the grouped leading coefficient is positive since $m\ge3$. This gives both assertions.
\end{proof}

The left normal of the original $J$ has entries $(-t)^{-Q(i)}\lambda_i$. Apply the corresponding congruence by $(\sqrt{-t})^{Q(j)} X_j$ to each original Hessian block. The off-diagonal entry at $i-d,i+d$ becomes $(-t)^{Q(d)}\lambda_i X_{i-d}X_{i+d}$. The left kernel equations give the diagonal entries. Consequently the quadratic form on a real vector $u$ extended by zero on the boundary is the sum
\begin{equation}\label{realform}
 \sum_{\{i-d,i+d\}} -(-t)^{Q(d)}\lambda_i X_{i-d}X_{i+d}
                       (u_{i-d}-u_{i+d})^2 .
\end{equation}
Only pairs with at least one interior endpoint matter. The primitive terms have positive weights. We show that together they dominate every negative term, with a positive fraction left over.

For the pair $i\pm nd$ with $d$ primitive and $n\ge2$ use the path in steps $2d$ between its endpoints. The centres of the steps are $i+kd$ for $k=-n+1,-n+3,\ldots,n-1$. An edge on the path has weight of order at most
\[
                       D_i+(|k|+1)Q(d)+2 .
\]
Indeed follow primitive arrows from $i$ to its centre, and charge two if a reflected point or an edge endpoint is $o$. These two charges cannot occur together. For $k>0$ the reflected offsets from $i$ are $-1,\ldots,k-2$ and the endpoints are $k-1,k+1$, and the other direction is identical. A repeated visit to $o$ only improves the bound. Compare with $D_i+n^2 Q(d)$ for the long edge. The inequality of orders is strict except possibly for $n=2,Q(d)=1$. When strict, the square of the long difference is bounded by $n$ times the sum of the short squares, so its contribution costs a vanishing fraction of the short weights.

For $n=2,Q(d)=1$ equality of orders requires $i=o$ or $i=o\pm d$. In the first case the negative weight has magnitude asymptotic to $t^4$ and both short weights are asymptotic to $m t^4$. The sum of their squares of differences controls half the long square. In the second case take $i=o+d$. The long weight has magnitude asymptotic to $t^5$ since $\lambda_{o+d}\sim t$. The short weight at $o$ is asymptotic to $t$ and that at $o+2d$ is at least $(m-1+o(1))t^5$ by the initial paths in Lemma~\ref{positive}, or larger in order of magnitude. Two consecutive positive weights $A,B$ control the long square with coefficient $AB/(A+B)$ by completing the square. This leaves a positive fraction also in the second case. Along a fixed direction the first case uses centres $o\pm d$. The other two cases use $o$ and $o\pm2d$, so one can divide the weight at $o$ equally between them. Different directions use distinct edges. This proves the assertion simultaneously for all pairs since the polygon is finite.

The kernel of \eqref{realform} therefore consists precisely of vectors constant along all primitive double steps with zero boundary values. Every interior point can be joined to every point of its colour by such steps along their segment. Thus each missing colour contributes a line and every other block is nonsingular. The congruences are invertible for sufficiently small $t>0$, and every variable is nonzero. This finishes the proof of Theorem~\ref{pencilall}.

\section{The smooth labelled fibre}\label{leafproof}
Here is the scalar input from \cite{Leaf} with its proof. In this section only put $d=(M,k)$, $e=(M,k-1)$, $h=M/(de)$ and let $N=2$. Write $b_j$ for scalar amplitudes, $c_j=b_j^N$ and
\[
 K_{ij}=z\delta_{ij}-r\delta_{i,j-1}+v c_{j-1}\delta_{i,j-k},
 \qquad u=vz^{k-1}/r^k,\qquad w=(r/z)^M .
\]
The $b$-labels are the products on each residue class modulo $d$ and modulo $e$, subject to equality of total products. Use the analogous labels in $c$. We prove dominance and geometric integrality over a generic labelled target. The two residue lattices together span a saturated lattice of rank $d+e-1$. Indeed every pair of residues occurs, and an integral array of the form $A_i+B_j$ splits integrally by fixing one row. Thus the $N$th power map on the tori with fixed compatible labels has kernel $(\Z/N)^{2g}$.

Let $C$ be the smooth toric curve of the specified coefficients of $z^{-M}\det K$. We first allow independent interior coefficients and ordered general nonzero edge labels. All the arguments can be made over the algebraic closure of their function field.
We give the inverse in the smooth case. It refines the birational spectral maps of Fock \cite{Fo} and George, Goncharov and Kenyon \cite{GGK} on this triangle. No extension over a family of singular quotient curves is required.
 Write $Q_j,P_j$ for the boundary points on $r=0,z=0$ indexed by the products of the $c_i$ for $i\equiv j-1$ modulo $d,e$ respectively, and $O$ for the point on $v=0$. Write $Q_*=\sum_{j\bmod d}Q_j$, $P_*=\sum_{j\bmod e}P_j$, counting labels with multiplicities. Then
\[
 \Div w=(M/d)Q_*-(M/e)P_*,\qquad
 \Div u=O+(p/e)P_*-(k/d)Q_* .
\]
For $D_0=Q_0$, $D_j-D_{j-1}=Q_j-P_j$, put
\[
 J=\Pic^{g-1}(C),\qquad \Theta_j=\{L\in J:h^0(L(D_j-O))>0\}.
\]
The scalar fibre with fixed individual labels is $U=J\setminus\bigcup_{j\bmod M}\Theta_j$. The map to the labelled coefficient space is smooth there. On the subtorus with fixed compatible labels, or its translate, this gives $g$ independent coefficient differentials. The power map on the leaf gives a torsor over $U$ with group $(\Z/N)^{2g}$.
The scalar theorem uses the cyclic plane curve $\widetilde C=(\det K=0)$ with quotient map $\pi:\widetilde C\to C$ and action
$(r,v,z)\mapsto(\zeta r,\zeta^kv,z)$ for $\zeta^M=1$. On this curve
\[
 \pi^*Q_*=d(r=0),\qquad \pi^*P_*=e(z=0)
\]
as Cartier divisors. Indeed away from the vertices the quotient surface has transverse coordinate a unit times $r^d$ or $z^e$ in the respective charts. Restriction to the curve counts the full intersection even when several labels coincide. The plane curve can be singular.

\subsection{The inverse on the smooth open}
The quotient by the displayed action is the triangle surface: on the torus the two exponent vectors of $w,u$ generate the invariant lattice, and the three rays agree. The quotient commutes with the invariant plane equation on each axis chart. All corner coefficients are nonzero. The curve downstairs is integral since every factorization on the torus gives a Minkowski decomposition of the triangle, and a triangle with one unit edge has none. Its genus is $g$ by adjunction. Write $i$ for the inclusion of the plane curve and take the equivariant presentation
\[
 0\longrightarrow\mathcal O(-2)^M\xrightarrow{K}\mathcal O(-1)^M
 \longrightarrow i_*E\longrightarrow0 ,
\]
giving both sets of generators weight $j$ at index $j$. The determinant is reduced by the torus torsor and absence of axis components. Thus $E$ is pure of dimension one and generically rank one on every component. No local freeness on this plane curve is needed. Each character summand of $\pi_* E(a)$ is torsion free on the smooth quotient, and generically a line by descent along the torsor. Denote the summands of twists $0,1,2$ by $F_j,G_j,H_j$. The presentation gives $h^1=0$ throughout and $h^0=0,1,2$ respectively: at twist two each weight has three linear generators and one relation.

The coordinate maps, with their cokernels in parentheses, are
\[
 G_j\xrightarrow{z}H_j\ (P_j),\qquad
 G_{j-1}\xrightarrow{r}H_j\ (Q_j),\qquad
 G_{j-k}\xrightarrow{v}H_j\ (O).
\]
Each is injective with a length-one quotient. On $r=0$ the matrix separates by indices modulo $d$. Each block has simple roots forming one orbit. Its stabilizer acts on the cokernel by the block index, giving one copy of each congruent weight and product label $j-1$. At $z=0$ reindex columns by $i+1$. The blocks now use row classes modulo $e$, and trivializing the target by $r$ gives weight $i+1$. At $v=0$ one free orbit occurs. The block argument is a direct sum calculation even when roots from different blocks coincide. The same last map one twist lower gives $F_{j-k}=G_j(-O)$.

Thus $L=G_0(-D_0)$ belongs to $U$ and $G_j=L(D_j)$, using $r/z$ to compare the successive frames. The normalized column generators satisfy
\begin{equation}\label{eq:ba}
 \psi_j-\psi_{j-1}+u c_{j-1}\psi_{j-k}=0,\qquad \psi_{j+M}=w^{-1}\psi_j.
\end{equation}
Indeed the comparison divides the $j$th generator by $(r/z)^j$, and at $O$ the cyclic difference matrix identifies all their nonzero values.

Conversely
\[
 D_{j+M}=D_j+\Div w,\qquad D_{j-k}-\Div u=D_j+P_j-O
\]
by summation. For $L\in U$ use the section of $L(D_j)$ normalized at $O$. The three lines of sections in $H^0(L(D_j+P_j))$ vanishing at $P_j,Q_j,O$ are distinct. Riemann--Roch gives dimension two, and pairwise intersections vanish by the definition of $U$, using also $D_{j-k+1}-Q_{j-k+1}=D_j-O+\Div u$. Hence the relation \eqref{eq:ba} defines nonzero $c_i$ regularly.

To prove both identities of morphisms, work first over the universal labelled smooth open. Its base is open in a torus of dimension $d+e-1$ times affine $g$-space. It is nonempty: general edge polynomials have simple roots, and general full coefficients give a smooth curve on the torus by Bertini. The boundary roots may be ordered with their product signs fixed by the corner. The relative Picard open is smooth and irreducible of dimension $M$. The open of scalar couplings with smooth curve is nonempty as well: applying \eqref{eq:ba} to any point of the Picard open makes the reconstructed determinant vanish along the specified curve, by the recurrence on the torus. Equal polygons and the constant coefficient give equality of equations, even before identifying the labels.

The forward morphism to the relative Picard open is regular. The two-term presentation has injective fibre maps, giving relative flatness. Finite pushforward and character projection preserve flatness over the parameters and the line fibres give line bundles. The inverse formula is regular by base change for the section spaces. Their composite starting on the open coupling torus is the identity by the column relations. The forward image therefore has dimension $M$ and is dense. On it the reconstructed ordered labels coincide with the prescribed ones. Separatedness extends these identities and the reverse composite throughout the smooth relative Picard open. This proves the isomorphism over the smooth labelled open. In particular it proves smoothness, surjectivity and the dimension assertion used above.
\subsection{Separation of the translates}
\begin{lemma}\label{distinct}
The $M$ translates are distinct. The class $eQ_*-dP_*$ has order precisely $h$.
\end{lemma}
\begin{proof}
Since the theta polarization is principal it suffices to separate the classes $D_j$. Their period is $M$ by the divisor of $w$. If two coincide, a shorter circular interval $I$ of length $1\le n\le M/2$ gives a principal divisor $\sum_{i\in I}(Q_i-P_i)$, say of $f$. Set $a=e\lceil n/e\rceil<M$. Then $z^a\pi^* f$ is a section of $\mathcal O_{\widetilde C}(a)$, since the interval uses each $P$ label at most $a/e$ times. It has a unique homogeneous representative $H$ of degree $a$, by the plane restriction sequence, and this polynomial has weight zero modulo $M$. Its restriction to $v=0$ is a nonzero multiple of $z^a$. If $n\ge d$, the section is divisible by $r^d$ on the curve by the displayed Cartier identity. Lifting the quotient to the plane would force $r^d\mid H$, a contradiction.

Exchanging $r,z$ and inverting $f$ interchanges $d,e$ and replaces the weight $k$ by $1-k$ after renormalizing the action. Thus $n<\min(d,e)$. Since $d,e$ are coprime, take $e<d$ by this exchange. Now $a=e$. On $r=0$ the only possible powers of $v$ have exponents divisible by $M/d=eh$. As $H$ vanishes at a selected $Q$ it follows that $h=1$ and the coefficient of $v^e$ is nonzero. On $z=0$ a monomial $r^i v^{e-i}$ of weight zero must have $d\mid i$. Thus only $v^e$ occurs. Yet the divisor of the section contains the pullback of the $e-n$ unused $P$ labels. This is impossible.

If $\ell(eQ_*-dP_*)$ is the divisor of a function, its pullback differs from $(r/z)^{\ell de}$ by a unit on the entire plane curve, hence by a constant by the plane sequence. Invariance forces $M\mid\ell de$. The divisor of $w$ gives the reverse bound.
\end{proof}
\section{Divisors and connectedness}
The normalized sections $\psi_j$ of $L(D_j)$ have value one at $O$ in a common rigidification. They satisfy
\[
 \psi_j-\psi_{j-1}+u c_{j-1}\psi_{j-k}=0
\]
as sections of $L(D_j+P_j)$. Evaluating at $P_j$ gives the ratio of the last two sections with the factor $c_{j-1}$ removed. Therefore
\begin{equation}\label{units}
 \Div c_{j-1}=\Theta_{j+k-1}+\Theta_{j-k}-\Theta_{j-1}-\Theta_j .
\end{equation}
Indeed for a varying line bundle of degree $g$ the ratio of evaluations at two markings has divisor the difference of their theta translates. Away from the special locus this follows from the determinant of the evaluation sequence and the reduced theta divisor. The special locus has codimension at least two by duality and the dimension of $C^{(g-2)}$, and is empty for $g=1$. Apply this to $L(D_{j-1})$ and $L(D_{j-k})$ with normalization at $O$. The identifications use
$D_{j-1}-P_j=D_j-Q_j\sim D_{j+k-1}-O$ and
$D_{j-k}-P_j\sim D_j-O$. The local frames from $u$ contribute only fixed scalars.

\begin{proposition}
In the divisor lattice on the $\Theta_j$, the lattice generated by the $\Div c_i$ has rank $2g$ and index $h$ in its saturation, with cyclic quotient. It is saturated inside the principal divisors.
\end{proposition}
\begin{proof}
Identify the lattice with $R=\Z[x]/(x^M-1)$, with $\Theta_j$ represented by $x^j$. Equation \eqref{units} generates $(x^k-1)(x^p-1)R$. For $a=k,p$, $(x^a-1)R=(x^{(M,a)}-1)R$ by the Euclidean algorithm. Put
\[
 F=\frac{(x^d-1)(x^e-1)}{x-1},\qquad G=\frac{x^M-1}F.
\]
The image is $(x-1)FR$. Its saturation is $FR$, since the quotient by $F$ is torsion-free, and $FR$ identifies with $\Z[x]/(G)$ by multiplication. Thus the quotient of lattices is cyclic of order $G(1)=h$. The generator $F$ has divisor class, up to sign and principal polarization, $eQ_*-dP_*$. Indeed write $F=(x-1)(1+\cdots+x^{d-1})(1+\cdots+x^{e-1})$ and take the consecutive differences of $D_j$. Lemma~\ref{distinct} gives order $h$, proving the assertion.
\end{proof}

The kernel on the exponents is the residue lattice, by its saturation and the ranks. If a product of the $c_i$ is an $N$th power in $\C(J)$, the divisor of the root belongs to the saturation and is principal. The proposition writes it as an integral combination of the same divisors. Thus the exponents are multiples of $N$ modulo the residue lattice. Kummer theory proves connectedness on each labelled leaf. The two negative entries in \eqref{units} are distinct and neither cancels, so each theta divisor has inertia $N$. The characters trivial on all inertia form the kernel modulo $N$ of the lattice inclusion after dividing out the residue kernel. The Smith factors above give the cyclic group of order $\gcd(N,h)$. By purity the corresponding intermediate cover extends unramified over $J$.

\section{Qubit fields and simultaneous relations}\label{qfields}
Here $p\ge2$, $M\ge2p+3$, $N=2$. Use $U$ for the independent changes on the nonempty colours missing from the boundary. This agrees with the monomial definition since any same-colour pair with one interior end has interior midpoint. Let $U_1$ be generated by the singleton changes, $n=2^g/|U|$. By Theorem~\ref{unconditional-group} the joint group on $[n]\times U$ is
\[
       \{(u_j)\in U^n:\sum_j u_j\in U_1\}\rtimes S_n .
\]
Here $n\ge4$ except at $(2,8)$, where $n=2$ and $U_1=U$.

\begin{cor}
All fields properly containing the ground field inside a joint sheet field $L$ are $L^H$, $H\le U$. In particular two independent missing colours give exactly three intermediate fields between the smallest such field and the full field. Every nonconstant observable has degree $n[U:H]$ for its phase stabilizer $H$. If $n\ge5$, the least maximum degree of an auxiliary polynomial equation needed for any one such observable, allowing arbitrary radicals, is $n$.
\end{cor}
\begin{proof}
The point stabilizer fixes each member of its copy of $U$ and acts transitively outside, using a spare position to correct the sum or the full base at $(2,8)$. A block meeting the outside is therefore everything, by size and the translation action (also for two copies). Within a copy all subgroups work. Every nonconstant field has normal closure surjecting on $S_n$. In a normal closure of an auxiliary tower a degree-$d$ step has relative group contained in a product of copies of $S_d$. Filtering by projections gives factors of order at most $d!$. For $d<n$ none can contain the composition factor $A_n$, and radical steps are solvable after adjoining roots of unity. Conversely split a primitive equation of $L^U$ and use quadratic steps for the remaining elementary abelian extension. This extends \cite[Sections 6--8]{Odd}.
\end{proof}

For completeness take any finite list $f_l$ in $L$, nonzero in the multiplicative case, and write the values additively in the splitting field or in its multiplicative group tensored with $\Q$. In the latter case zero means torsion. Use rational relation coefficients $a_{jul}$ and put
\[
 b_{j\chi l}=|U|^{-1}\sum_u\chi(u)a_{jul},\qquad
 z_{j\chi l}=\sum_u\chi(u) f_l(j,u).
\]
Here $f_l(j,u)$ denotes its image on the indicated sheet. Write $\bar b_l$ for the average of $b_{j1l}$ over $j$. A relation holds exactly under the following tests:
\[
 \begin{aligned}
 &\sum_l\bar b_l\sum_j z_{j1l}=0,\\
 &\sum_l(b_{j1l}-\bar b_l)(z_{11l}-z_{21l})=0&&\text{for all }j,\\
 &\sum_l b_{j\chi l} z_{1\chi l}=0&&\text{for all }j,\ \chi\ne1 .
 \end{aligned}
\]
Indeed the permutation module splits as constants, the standard permutation summand on the $n$ copies and one signed summand per nontrivial character. The coordinate characters on the translation kernel are distinct by the spare position argument, or by the full base at $n=2$. Their lines are transitive for a fixed character. This proves absolute irreducibility and inequivalence. In multiple copies the kernel on each type is the irreducible module tensored with a relation space in the multiplicity coordinates. Testing one difference or one signed line computes that space. For literal multiplicative equality one also checks the remaining root of unity.

\begin{cor}
For $n\ge8$ the conjugates of any nonconstant observable cannot be a full or fixed-parity multiplicative sign spectrum, even with dependent modes and a common factor. A nonconstant interior coordinate has multiplicative rank $n$ modulo torsion on its conjugates.
\end{cor}
\begin{proof}
A nonconstant observable has rank at least $n-1$. Otherwise all conjugate ratios are torsion by the splitting just proved. The geometric group fixes roots of unity, so its commutator fixes each conjugate. On the copy labels the alternating group is transitive, and commutators with permutations give all translations of sum zero (use three positions). These act transitively together, a contradiction. For a coordinate the within-copy ratios are signs. The standard summand survives and so does the constant by scaling $x_{a,r}$ by $t^r$ for $r>0$. This gives the stated rank.
If $D'$ values come from a multiplicative sign list with modes spanning rank $k$, varying $k$ independent signs gives at least $2^{k-1}$ values even with one parity condition. Including the common factor the rank is at most $\log_2 D'+2$. For $D'\le4n$ this is too small except possibly $n=8,D'=32$ (the sizes are powers of two). In that case some signed summand must survive. Otherwise every phase ratio is torsion, hence constant by geometric regularity of constants, and the phases act on the observable by a single character. Its orbit in one copy has size at most two. A surviving signed summand has dimension eight, as required.
\end{proof}

\clearpage
\section{The group at higher root orders}\label{sec1}
\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,scale=.88]
\foreach \j in {0,1,2}{
\draw[deep] (0,1.2*\j)--(4.8,1.2*\j);
\foreach \i in {0,...,5} \fill[deep] (.96*\i,1.2*\j) circle (.045);
}
\foreach \i in {1,2} \draw[sea,thick] (.96*\i,1.2) circle (.16);
\draw[->,very thick,sea] (.96,1.39)--(.96,2.32);
\draw[->,very thick,sea] (1.92,1.01)--(1.92,.08);
\node[above] at (.96,2.52) {$A_1(\alpha)$};
\node[below] at (1.92,-.12) {$A_{-1}(q\alpha)$};
\draw[deep] (6,-.1)--(6,2.6);
\foreach \i in {0,1,2}{
\fill[deep] (7.4,1.1*\i) circle (.07);
\fill[deep] (10.5,1.1*\i) circle (.07);
\draw[<->,very thick,sea] (7.55,1.1*\i)--(10.35,1.1*\i);}
\node at (8.95,2.95) {One orbit of folds};
\node at (8.95,-.55) {A single swap downstairs};
\end{tikzpicture}
\caption{Two adjacent diagonal entries vanish in the middle row of the norm. The first nonzero correction replaces both entries at once. On the right the three swaps illustrate a phase group of order three. The comparison in Section~\ref{sec4} rules out a second orbit over the same general branch.}
\end{figure}

Let $p\ge1$, $M>2p$, $N\ge3$, and put
\[
 d=(M,p+1),\quad e=(M,p),\quad 2g=M-d-e+1,\quad
 a=(N,M/(de)),\quad n=N^g/a.
\]
Use generic independent amplitudes and fix the full centre, with a primitive $N$th root $q$ and the scalar phases in the characteristic-zero constant field. For $b\mid a$ use the action
\[
 G(a,b,n)=\{(c_i)\in(\Z/a)^n:\ \sum c_i=0\bmod b\}\rtimes S_n
            \quad\text{on }[n]\times\Z/a .
\]

\begin{thm}\label{higher}
The splitting group of the Hamiltonian in a full central sector equals the joint group in the same permutation representation. Its value is
\[
\begin{array}{ccl}
\toprule
 &\text{Group}&\text{Action}\\ \midrule
g>1&G(a,a,n)&\text{sum of shifts zero}\\
g=1&G(a,1,n)&\text{arbitrary shifts}\\ \bottomrule
\end{array}
\]
Thus when $a=1$ the group is $S_{N^g}$. For $g>1$ and $a=2$ it is the even signed permutation group. The statement is geometric and remains true arithmetically over the indicated constants.
\end{thm}

The spectral input is the sector and cyclic norm theorem of \cite[Sections 1--3]{Spec}. We use the energy and intermediate-field theorems of Sections~\ref{sec8}--\ref{sec11} below. We recall the input here. Sections~\ref{sec8}--\ref{sec11} include the proofs of the field assertions and the amplitude passage. Let
\[
                 \Delta=\operatorname{conv}\{(0,0),(1,0),(p+1,M)\}.
\]
Write $S$ for cyclic shift and $T$ for the diagonal matrix with entries $q^j$, $j\in\Z/N$. The map retains the boundary coefficients and takes as its remaining outputs the coefficients at $(Nl,Nr)$ for interior $(l,r)$ in
\[
                \det\sum_{(l,r)\in\Delta} x_{lr}u^l v^r S^l T^r .
\]
All lattice points are used. Division by fixed nonzero phases is harmless. The map is finite free of degree $N^g$, by strict convex weights and the leading pure powers. The generic cover is connected. Its deck group is cyclic of order $a$, acting by the phases $x_{lr}\mapsto q^{rc}x_{lr}$ trivial on the boundary. The monodromy action on deck orbits is primitive if $n>1$. Every block properly smaller than the whole sheet set and containing a chosen sheet lies in its deck orbit. These are the intermediate-field assertions proved below. The same arguments prove that one energy generates a joint field of degree $N^g$, and that passing from the norm parameters to the labelled physical amplitudes preserves monodromy, using the generic amplitude result of \cite{Leaf}, whose needed case is proved in Section~\ref{sec8}. These conclusions are the only field inputs needed below.

For order two the geometry is different. In the range $p\ge2$, $M\ge2p+3$ the joint sign group in Theorem~\ref{unconditional-group} uses several independent missing colours and the sum of the shifts belongs to the subgroup of singleton colours. The periodic equations of Zheng, Pozsgay and Chen \cite{Z}, the Galois obstruction of Sivarajan \cite{S} and the cyclic separation of variables in \cite{GN} concern distinct prior parts of the problem. In particular a sector may have a large splitting group even when the field of one joint value has very few automorphisms.

\section{One simple branch suffices}\label{sec2}

Call a point of ramification simple if its local map is a fold, with one coordinate squared in local analytic coordinates and all others unchanged.

\begin{lem}
Suppose a branch value has just one free deck orbit of simple ramification points and no other ramification. Then the group in the theorem follows for $g>1$.
\end{lem}
\begin{proof}
The local inertia is the product of $a$ disjoint swaps. They interchange two distinct deck orbits: a fold has two nearby sheets, and a deck transformation taking one to the other would fix their common limit. The group centralizes the deck transformations. The projection to $S_n$ is primitive and contains a transposition, hence equals $S_n$ by the graph of its conjugates.

Label the orbits along a spanning tree of these interchanges to obtain the unshifted $S_n$ in the group. Write $K$ for the subgroup of shift vectors. Let $L\subset\Z/a$ be generated by coordinate differences of its members. Subtracting a transposed vector shows that all opposite shifts with entries in $L$ belong to $K$. If $L$ were proper, equality of the label modulo $L$ across the orbits would be an invariant equivalence, with a proper block meeting more than one orbit. This contradicts the cited field theorem. Thus all vectors of sum zero occur.

To see that the sum vanishes, the deck action on affine source space is free away from codimension two. Indeed if a nonidentity phase of order $k$ fixes a divisor, every lattice height except that of $(1,1)$ is divisible by $k$, since height one is moved. Pick's formula in the sublattice of those heights gives $M-M/k=2$, impossible for $M>4$. At the general point of any branch divisor the target therefore sees free orbits above it by finiteness. Near each such orbit take disjoint translates of a neighbourhood of one point. A meridian permutes the sheets inside these neighbourhoods and has zero total shift, by choosing the labels there. The total shift is independent of labelling. Meridians normally generate over the affine target, giving the upper bound.
\end{proof}

\section{The rows of the triangle}\label{sec3}

Choose a primitive integral height of smallest width $w$ and complete it to lattice coordinates. Write the vertex heights as $0,h,w$. If there is a horizontal edge put it at the top. The distinguished row will be $h$ for $0<h<w$, and $w-1$ otherwise. Rows are lists of consecutive lattice points. The length of a real section is measured in units of the horizontal lattice. A unimodular change of coordinates changes the Weyl basis up to scalars, and possibly replaces $q$ by its inverse. This follows by diagonalizing one primitive monomial, whose powers below $N$ have trace zero, and cycling the eigenspaces by the other. Translations of the polygon also change just monomial factors and scalar phases.

\begin{lem}
On either side of the distinguished row leading to a single vertex, the section at distance $l$ from that vertex has length at least $l$. In particular rows having fewer than three points occur on such a side only at distances one and two and at the vertex. Except for the cases specified below, the distinguished row has at least three points.
\end{lem}
\begin{proof}
Suppose the endpoints of the extreme heights are $(0,0),(z,w)$ and the third vertex is $(b,h)$, $0<h<w$. Orient horizontally so $b=zh/w+M/w$ and shear so $0\le z<w$. The two integral coordinates $x$ and $x-y$ both have width at least $w$. The first gives $b\ge w$ and the second $b-h\ge z$ (if $z=0$, also $b-h\ge0$). Therefore
\[
              M/w\ge\max(w-zh/w,h+z(1-h/w))
                         \ge w-h(w-h)/w .
\]
This is at least $\max(h,w-h)$. Section lengths vary linearly on each side. At a flat top the horizontal interval between the extreme vertices there has length $M/w$. If this length were $<w$, shear to put its left endpoint in $[0,w-1]$. If its right endpoint is at least $w$, subtract the height coordinate. The resulting width is less than $w$, a contradiction. This proves the length bound.

The width is at least two because the polygon has an interior point. For $0<h<w$, the distinguished interval is anchored at a vertex and has length at least $3w/4$. Hence only $w=2,M=3$ can fail. For a flat top and $w\ge4$ the penultimate row has length at least three. For $w=3$ the only possible failure is $M=9$ since $3\mid M$. At $M=9$ the cases $p=2,3$ admit nonflat height coordinates $x,2x-y$ respectively. The cases $p=1,4$ have width two. For a flat top of width two the edge has lattice length $M/2$. In the original triangle this forces $p+1=M/2$, apart from $M=4$ where one may use the original $x$. The middle length $M/4$ suffices for $M\ge12$ and for $M=10$ the three points have original heights $1,3,5$. For $M=6,8$ and $p+1=M/2$ use the original $x$ with distinguished row $x=1$ as detailed below.
\end{proof}

Renumber so the distinguished row has height zero. Use variables $z$ on the horizontal axis and write the matrix, with a separate vertical Laurent parameter understood, as
\[
                      \sum_j t^{j^2} S^j A_j(Tz).
\]
Here $A_j$ is the Laurent polynomial of row $j$. In row $j$ divide the output by $t^{Nj^2}$ and ignore its common nonzero determinant phase. Also scale each retained boundary coordinate by its own weight. These changes are invertible at $t\ne0$. Write $\epsilon=t^2$. A term contributing to row $j$ has vertical displacements $b_1,\ldots,b_N$ of sum zero and order $\sum b_i^2/2$ in $\epsilon$. In particular the leading map on each row is
\[
                   P_j(z)=\prod_{l\bmod N}A_j(q^l z).
\]
This formula includes the extreme coefficients, which are determined by the retained coordinates when on the boundary. A flat boundary row is retained in full. The scaled family is finite free also at zero. In fact using interior weights $R-\|i\|^2$ for $R$ large, boundary weight zero, the initial monomials remain the relatively prime pure powers, with constant leading coefficients.

Choose a general target at zero for which $P_0$ has one double nonzero root in the variable $z^N$, the other roots being simple. Take all other rows general. One may choose the coefficients of the lifted rows first, with two specified roots of $A_0$ in a common $q$-orbit. In using the target as a variable we include the retained boundary coefficients. On each row the roots lift by taking $N$th roots, and one extreme scalar is determined up to an $N$th root of unity, subject to any prescribed endpoint values. The extreme powers determine the other extreme. For one-term rows the same statement uses just the scalar.

If the two roots upstairs coincide the row map is unramified: taking powers is locally invertible there on the symmetric square of a disc away from zero. Distinct lifts give simple ramification by the elementary symmetric functions on two discs. Prescribing boundary coefficients does not change this statement. The normal to the double-root divisor is evaluation at a lift $\alpha$ of the double root, nonzero on each free interior monomial of that row. All other rows are unramified. Thus the ramification germs persist as folds for small $\epsilon$, with branch values graphs over all but one of the free target coordinates.

\section{Separating the graphs}\label{sec4}

The first correction to row $j$, after removal of its central shift, is
\[
 -\sum_{l\bmod N}
   A_{j+1}(q^l z)A_{j-1}(q^{l+1} z)
         \prod_{k\ne l,l+1}A_j(q^k z).
\tag{1}
\]
Indeed the only permutation involved interchanges neighbouring positions of the cyclic matrix. In particular the displacement of a central fold with roots $\alpha,q\alpha$ is, up to the common factor converting evaluation to transverse target coordinate,
\[
                -A_1(\alpha)A_{-1}(q\alpha)
                           \prod_{k=2}^{N-1}A_0(q^k\alpha).
\tag{2}
\]
It is nonzero generally. Other separations of the two lifted roots give zero unless they too are adjacent. In an adjacent pair the first member is uniquely specified by the forward orientation, also at $N=3$.

Compare a second graph identical to this one as a germ, allowing the other target parameters to vary. Its adjacent pair must start at $q^u\alpha$. Rotate its horizontal arguments by $q^u$ to match the pair. Write all row polynomials as a Laurent monomial times a scalar times products of linear factors, taking the remaining roots and scalars as independent variables. This is legitimate on a finite cover of the initial discriminant, with the boundary among the parameters. Each other lift differs by a constant phase on each root and on the scalar. In (2) the missing pair in the product of the $N$ possible arguments pins down every other central root: a nonzero translation cannot preserve the omitted set $\{0,1\}$ in $\Z/N$ for $N\ge3$. A single evaluation pins down every root in rows $1,-1$. Explicitly, compare the zeros as functions of that individual root with all others fixed. Thus the three rows now differ only by scalar phases $c_j\in\mu_N$. Equality of (2) gives $c_1c_{-1}=c_0^2$. Multiplication by a common scalar and a geometric progression in $j$ therefore makes the three rows identical. So far we have used affine phases on the entire polygon. They preserve the norm outputs. The transformed boundary values may have changed and will be recovered by the comparison below.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small]
\foreach \k in {0,1,2,3} {
\draw[deep] (0,\k)--(5,\k);
\node at (-.55,\k) {$A_{\k}$};}
\draw[very thick,sea] (1,0)--(2,0);
\draw[very thick,sea] (2,1)--(3,1);
\draw[very thick,sea] (2.8,2)--(3.8,2);
\draw[->,thick] (4,3)--(3.45,2.1);
\draw[->,thick] (3.2,1.9)--(2.65,1.1);
\draw[->,thick] (2.35,.9)--(1.65,.1);
\node[align=left] at (8,1.5) {Evaluation at the fold\\passes through each\\simple pole in turn.};
\end{tikzpicture}
\caption{The marked pairs refer to roots of the row polynomials. Only the first row is singular in the initial comparison. The later pairs are used to take residues of a rational identity.}
\end{figure}

\subsection*{Transmission through a row}

Suppose the rows at distances less than $j$, $j\ge2$, have been matched. Consider first the positive side. Let $D_j$ denote the difference of the two initial row polynomials at $j$. To transport a difference $D_{l+1}$ through a regular intervening row $l$, apply the following linear map. Take the negative of (1) with $D_{l+1}$ in place of $A_{l+1}$, and invert the differential of $A_l\mapsto P_l$ on the free coordinates. Call the resulting Laurent polynomial $D_l$, with zero coefficients at the fixed ends. The input to this differential has the required support because every used average is a lattice point of the polygon. Boundary outputs have zero difference: an average on an edge can use only entries of that edge, and the already matched row phases there fix the boundary term. We make the last detail precise below.

The coefficient of $\epsilon^j$ in the difference of the two branch graphs is a common nonzero multiple of
\[
        A_{-1}(q\alpha)D_1(\alpha)
                      + A_1(\alpha)D_{-1}(q\alpha).
\tag{3}
\]
Here a missing side contributes zero. To verify the order, hold all other targets fixed and solve the regular equations and the central fold equations, including the transverse target variable and the criticality condition. Alternatively, first eliminate the regular rows with the central source held fixed and then take the critical value. Crossing a distance $k$ in one term costs at least $(k^2+k)/2$ by the displacement formula. Thus the only path of total cost $j$ is the consecutive one, with (1) at every step. Shifting the central critical point has no first-order effect on its critical value at this order: project the first differing coefficient of the central row to its left null vector, evaluation at $\alpha$. This gives (3). The same argument follows by formal substitution in the regular implicit equations. No difference at larger distance can enter.

The two contributions in (3) vanish separately. Rescale the initial polynomials independently by $\rho_l$. After division by the common scaling of $P_0$ the first contribution has weight
$\prod_{l=0}^{j-1}\rho_{l-1}\rho_{l+1}/\rho_l^2
=\rho_{-1}\rho_j/(\rho_0\rho_{j-1})$.
The opposite side has the reversed weight. These are different. We work with independent boundary as well as target variables.

For the boundary detail, the affine phase used to match the central rows is already one at every boundary lattice point there. If a contributing average in row $l$ is at a fixed endpoint, then the three consecutive rows $l-1,l,l+1$ must have boundary lattice points on that same edge, equally spaced. The phase is one at the first two, hence also at the third. The input to inversion has zero at this endpoint even for $l=j-1$. At lower rows the same assertion follows because the transported differences vanish at fixed endpoints. These observations apply also on reversing the vertical direction.

If $A_l$ has at least three terms in its allowed interval, specialize two of its roots to $\beta,q\beta$ with all others general. The inverse differential has a simple pole there by the fold description. The residue has rank one, with input evaluation at $\beta$. Its output is proportional to
\[
                    \frac{z A_l(z)}{(z-\beta)(z-q\beta)}.
\tag{4}
\]
Indeed infinitesimal opposite relative displacements of the two roots keep their $N$th powers fixed as an unordered pair to first order, as well as the outer coefficients. Formula (4) is nonzero at a general argument different from all these roots. By (1) the residue is therefore a nonzero multiple of (4) times
$A_{l-1}(q\beta)D_{l+1}(\beta)$.
The factor $D_{l+1}$ is regular at this specialization since it uses $A_l$ only in a numerator. All assertions are identities in the lifted root variables, so one may specialize two roots even though the corresponding target leaves the original open.

Starting at $D_1(\alpha)=0$, take these residues successively. At each step the new $\beta$ is independent of the earlier pairs. All remaining factors are nonzero for general roots. In particular if all intervening rows have at least three terms, the last identity forces $D_j(\beta)=0$ with $\beta$ independent of row $j$, hence $D_j=0$ identically. On the negative side one evaluates at the other member of each adjacent pair, which is equally general.

\subsection*{The last two rows}

It remains to justify the same comparison through short rows. On the side ending at a vertex put that vertex at horizontal coordinate zero by an integral shear or translation. Until the distinguished row, the intervals at distances $l$ from this vertex are $l$ times the interval at distance one. A row of one term at distance one has its point strictly interior to the polygon since the interval length is at least one. At distance two a row with just two terms can occur only if the first interval contains a single integer $b$, with $2b$ then strictly interior at distance two. In particular no shorter row can intervene earlier.

For a one-term intervening polynomial $X z^b$ the input from a changed vertex scalar in (1) uses the coefficient at $2b$ in the previous row. That coefficient is generically nonzero, even on the preceding double-root specialization. Indeed the two fixed roots have sum $(1+q)\beta\ne0$ and the other roots are free. Inversion gives a nonzero multiple of $z^b$. This reasoning also applies before passing through a two-term row at distance two: the difference just obtained is a nonzero scalar times a monomial and the scalar can be taken outside the next linear map.

For a two-term intervening polynomial $Xz^l+Yz^{l+1}$ and input $z^b$ from the next row, choose an interior index $k\in\{l,l+1\}$ such that $2k-b$ belongs to the preceding interval. At distance one take $b=0$ and an interior index. Such an index exists: two fixed endpoints with just two terms would mean an interval of length one with both endpoints integral. The length bound is strict at this distance in the nonflat case. At a flat top the two slant edges cannot both have integral first steps, since at least one is primitive. At distance two take $k=2b$ as above. If necessary reverse horizontal orientation to make $k=l$, translating indices accordingly. In the coefficient at $Nl$ of (1) the term using only $X$ from the other $N-2$ positions has nonzero multiplier $N$ times a phase times the coefficient at $2l-b$ in the preceding row. This coefficient again survives an adjacent pair. The derivative of the row norm at the lower endpoint is a nonzero constant times $X^{N-1}$. Thus, after inversion, this endpoint gives a nonzero polynomial in $Y/X$ times $1/X$ with nonzero constant term. The other endpoint, if free, gives a polynomial in $X/Y$ times $1/Y$. In evaluation at the preceding argument the two sets of powers are disjoint, so cancellation is impossible. If the row being compared is itself a two-term row and only a one-term row would intervene, the interval bounds exclude this ordering. Thus the induction recovers all rows. If a side ends immediately at a flat edge its whole polynomial was already compared in (2).

For $(M,p)=(6,2),(8,3)$ use the original $x$ coordinate as height. Row one has exponents $0,1,2$ and row zero is the vertex. At $(6,2)$ row two has the boundary exponents $3,4$, so equality in (2) forces the affine phase to be trivial by the two consecutive exponents there and the matched boundary values on rows zero and one. At $(8,3)$ row two has exponents $3,4$ with $4$ fixed, and the remaining exponents at heights three and four are $6,8$. The phase is already one there since the phases at $(0,0),(1,0),(1,2)$ are one. These comparisons are made for the original, unrotated pair, so the conclusion is equality up to a deck phase.

It follows that a general graph issuing from an adjacent pair has precisely one orbit of ramification points. No additional points enter from infinity by finite freeness. The phases act freely there because an adjacent pair is not stable under a nontrivial rotation for $N>2$, and all row coefficients are generally nonzero. This proves the theorem for $g>1$ and gives the required interchange on the orbit set also for the one-point triangles covered by the argument.

\section{The one-point triangles}\label{sec5}

If $g=1$ then $M=d+e+1$ with $de\mid M$ and $(d,e)=1$. The possibilities $(M,p)$ are $(3,1),(4,1),(6,2)$. Write the monic polynomial in the interior variable as $G(z^a)$, keeping general boundary coefficients. Once the group on its $n$ orbits is symmetric and we have the lifted swap from the lemma, all opposite shifts occur by that proof. The sum of shifts is surjective since the product of the chosen $a$th roots has $a$th power, up to sign, $G(0)-y$, where $y$ is the independent target. Its valuation at $y=G(0)$ is one. This also proves the answer directly if $n=1$.

It remains to exhibit the interchange for $(3,1)$. The trimer calculation of Section~\ref{sec11} gives, after scaling, the polynomial
\[
                P(z)=z^\delta L(z^3),\qquad N=3m+\delta,\quad 0\le\delta<3,
\]
where $L$ is monic with simple positive roots. Scaling the boundary product does not affect the geometric calculation. Here is a reminder of the model. The three displacements from the interior point can be taken to be $(1,0),(1,1),(-2,-1)$. In the cyclic basis use upward weights $1-q^l$ and downward weights proportional to $q^{-l}$ for a step of size two. In the balanced determinant only consecutive triples occur: two successive up steps followed by a down step close a triple, while a different cycle has negative displacement or is the full upward cycle of weight zero. Here the balanced coefficient is obtained before setting the Laurent parameters to one. In a nonconstant balanced term the number of upward steps is twice the number of downward steps. Every cyclic word of steps of zero total displacement has a consecutive up, up, down after a cyclic rotation, and this triple closes by itself. More generally a nontrivial permutation cycle with any consecutive up, up, down must be that triple, and one without such a run has strictly negative displacement unless it is all upward. Thus no other cycles can balance in the absence of the full upward cycle. One upward edge is missing. For $q=\exp(2\pi\mathrm i/N)$ choose the downward phase so that each consecutive triple starting at $l$ has positive weight $4\sin(l\pi/N)\sin((l+1)\pi/N)$ in the matrix, hence negative in the characteristic polynomial. The resulting interval matrix $A$ has entries
\[
          A_{l+1,l}=2\sin(l\pi/N),\qquad A_{l-2,l}=1
\]
when the indices are between one and $N$. The recurrence for its initial characteristic polynomials, after taking out the leading power, is $D_k=D_{k-1}-b_{k-2}xD_{k-3}$ with these successive positive weights $b$ and $D_0=D_1=D_2=1$. Interlacing with each of the previous three polynomials gives the stated simple positive roots, as in Section~\ref{sec11}. Cyclotomic conjugation preserves the group.

For $\delta=2$ the simple critical point zero is alone over zero. For $\delta=0$ the polynomial on the orbits is $L$, and for $\delta=1$ it is $P$. We prove that there is an isolated simple critical value. For $m\ge2$ it suffices to show that the largest lobe in absolute value on the positive axis between consecutive zeros is the last one, including the interval starting at zero for $\delta=1$. Indeed the derivative roots for $L$ interlace its roots. For $\delta=1$ the $m$ positive critical points and their two rotations exhaust the derivative, with rotated nonzero values distinct. For $\delta=0$ we also separate the critical value from $L(0)$.

\subsection*{The finite calculation}

For $3\le N<300$, $\delta=0,1$, the ancillary calculation verifies the stronger assertion that the nonzero critical points under consideration have distinct critical values, even after cubing for $\delta=1$ and identifying rotations. Use
\[
 (F,G,Y)=
 \begin{cases}
 (L',L,L-L(0))&\delta=0,\\
 (L+3xL',xL^3,xL^3)&\delta=1 .
 \end{cases}
\]
The second line uses $x=z^3$. Over a prime field of order $p_0\equiv1\bmod N$ take $q$ of order $N$ and form $L=x^m D_N(1/x)$ by the recurrence, using
$-b_l=(1-q^l)(1-q^{l+1})q^{-l-2}$. This changes the weights by a common scalar, which only dilates the variable and the critical values. Check that $F$ has its full degree $f$, that it is squarefree with nonzero constant term, and take the determinant of the coefficient vectors
\[
                 Y,\ YG,\ \ldots,\ YG^{f-1}\pmod F.
\]
At degree zero take the empty determinant. Evaluation on the roots gives a diagonal times a Vandermonde matrix. Thus a nonzero answer certifies the required separation in characteristic zero by reduction of the cyclotomic coefficients. For $\delta=0$ zero cannot be a critical value of $L$ since its roots are simple. The file \texttt{checks.json} gives all 198 quadruples $(N,p_0,q,\det)$ and \texttt{checks.js} recomputes them.

\subsection*{The last interval for $m\ge100$}

Write $s=N/3$, $\theta=\pi/N$. Divide the roots of $L$ by $27$ and call them $t_1>\cdots>t_m>0$. We will compare
\[
                      B(x)=x^{\delta/3}\prod_i|x-t_i|
\]
at $y=1-2.6/s$ and on $[0,t_2]$. The issue is to control all the zeros close to the top of the spectrum. We need a lower bound on the largest root and upper bounds on the others.

Put $d_i=s(1-t_i)$. We first show $0\le d_1<1.84$. The spectral radius of $A$ is $3t_1^{1/3}$, at most three by row sums. Put
\[
 r_l=2\sin((\pi-l\theta)/3),\quad b=\theta/\sqrt3,\quad
 k=(1-b)^{-1/3},\qquad u_{l+1}/u_l=k r_l\quad(1\le l<N)
\]
with $u_1=1$. By the triple angle formula, including the two ends,
\[
           (Au)_l/u_l=(3-r_{l-1}^2)/k+k^2r_lr_{l+1}.
\]
For $r=2\sin((\pi-x)/3)$ we have $|r'|\le2/3$, $(r^2)''\ge-8/9$ and
\[
       \tfrac32(r^2)'=-2r\sqrt{1-r^2/4}\ \ge\ -(r^2+2)/\sqrt3 ,
\]
the last by squaring. Expand the average of $r_l^2,r_{l+1}^2$ at $(l-1)\theta$ and subtract half the squared difference of $r_l,r_{l+1}$. This gives
\[
              r_lr_{l+1}\ge(1-b)r_{l-1}^2-2b-4\theta^2/3 .
\]
The choice of $k$ cancels $r_{l-1}^2$. The positive vector bound now gives
\[
 t_1\ge\frac{(1-5b/3-4b^2/3)^3}{(1-b)^2}
       \ge 1-3.03 b>1-1.84/s .
\]
The middle inequality follows by expanding for $0\le b\le.00605$.

For $2j<s$ we have
\[
             s^{-1}\sum_i t_i^j\le
       u_j^*=\frac{(3j)!}{27^j(j!)^3}\le\frac{.276}{j},
       \qquad s^{-1}\sum_i t_i=\tfrac29\cos\theta .
\tag{5}
\]
Indeed compute $\tr A^{3j}$ on the cyclic matrix with up weight $1-q^l$ and down weight a fixed unit times $q^{-l}$, with the triple products positive as above. A closed walk has displacement zero since $6j<N$. It cannot pass down through the cut and return across the missing upward edge. Its weight is unchanged from the interval matrix, by deleting triples from the cyclic word successively (a run of two up steps before a down step must occur). In the expansion into the three unitary Weyl monomials, trace requires both exponents zero modulo $N$, hence zero as integers. This leaves just $j$ occurrences of each. Each word contributes at most $N$ in modulus and $\tr A^{3j}=3\cdot27^j\sum t_i^j$. The last bound follows since $j u_j^*$ increases to $\sqrt3/(2\pi)$ by the ratio and Stirling's formula. Summing the consecutive triple weights gives the first moment.

Set $F_0(D)=\#\{i:d_i\le D\}$. We claim
\[
 \begin{split}
 F_0(D)&\le .86D\quad(3.6\le D\le .4s),\\
 d_2&>3.6,\qquad d_3>5.4,\qquad d_4>6.9 .
 \end{split}
\tag{6}
\]
For $x=D/s$ choose $j\ge2$ with $1/(j+1.5)\le x\le1/(j+.5)$. Then $2j<s$, and $F_0(D)/D\le u_j^*/(x(1-x)^j)$. The maximum of the latter bound occurs at an endpoint. Substitution for $2\le j\le15$ gives less than $.858$, and for $j\ge16$ use
$.276(1+1.5/j)\exp(j/(j-.5))<.86$.
For the three individual bounds let $j$ be nearest to $.40s,.30s,.22s$ respectively. Put $z=j/s$, $c(D)=D+D^2/(2(100-D))$. If $d_i\le D$ for the indicated pair $(i,D)$, (5) and the series for $\log(1-D/s)$ imply
\[
                 z(e^{-c(1.84)z}+(i-1)e^{-c(D)z})\le .276 .
\]
Each left side is concave within $.005$ of its given centre and exceeds $.28$ at both endpoints, a contradiction.

For $0\le x\le .6$, by the quadratic mean and (5),
\[
         B(x)^{1/m}\le(x^2-.442x+.125)^{1/2}<.48 .
\]
At $y$ use $-\log(1-t/y)\le t/y+1.35(t/y)^2$ up to $t=.8$ by the power series and $y\ge.974$. Truncate each $t_i$ at $.8$. For $i\ge2$ the additional cost in the negative logarithm is at most the integral of $F_0(D)/(D-2.6)$ from $3.6$ to $.2s$, summed over these roots once. The first root costs at most $\log(s/.76)$ since it is above $y$. Hence
\[
\begin{split}
 -m^{-1}\log B(y)\le{}&
 -(1+\delta/(3m))\log y+
 \frac{s}{m}\left(\frac{2}{9y}+\frac{1.35\cdot10}{81y^2}\right)\\
 &+\frac{.86(.2s+2.6\log(.2s))+\log(s/.76)}{m}<.73 .
\end{split}
\]
For the numerical inequality replace $m$ by $s-2/3$ and evaluate the decreasing bound at $s=100$. Thus $B(y)^{1/m}>.48$.

Finally for $.6\le x\le t_2$ put $h=s(y-x)$, $v_i=d_i-2.6$, $w=h/(s-2.6)$. Here $h>1$, $w\le.4$. Each $v_i>h$ contributes a ratio $1-h/v_i\le1-w$. Consequently
\[
\begin{split}
 \log(B(x)/B(y))\le{}&
 \log(1+h/.76)+\sum_{i\ge2}\log\max(1,h/v_i-1)\\
 &+(m-F_0(h+2.6))\log(1-w).
\end{split}
\tag{7}
\]
The last line is at most $-.80h$ by (6), since
$(1-.31/97.4-.86w)(1+w/2+w^2/3)>.80$.
For $h\le2$ it is at most $-.96h$, while the first line is at most $.84h$.

For $h\ge48$ integrate the bound $.86v+1.236$ for the number of $i\ge2$ with $v_i\le v$ against $h/(v(h-v))$ from $1$ to $h/2$. The sum in (7) is at most
\[
       .86h\log(2(h-1)/h)+1.236\log(h-1).
\]
Even replacing $2(h-1)/h$ by $2$, the first line is less than $.79h$, by division by $h$ and monotonicity from $48$ onwards.

For $2\le h\le48$ use $v_2,v_3,v_4\ge1,2.8,4.3$ respectively, and $v_i\ge i/.86-2.6$ for $i\ge5$ contributing a positive logarithm, by (6). Write $b_i$ for these lower bounds. Terms beyond $i=23$ are zero. The remaining elementary inequalities are given here in rational form so the constants can be checked without root approximations. For $200\le k<4800$ set $H=(k+1)/100$. Direct multiplication gives
\[
     (1+H/.76)\prod_{i=2}^{23}\max(1,H/b_i-1)
          <\sum_{j=0}^{70}\frac{(.78 k/100)^j}{j!}.
\]
The ancillary file verifies these integer comparisons after clearing denominators. Taking $k/100\le h\le H$ gives the required strict inequality. Thus $B(y)>B(x)$ throughout $[0,t_2]$, which proves the separation and completes the proof of the theorem.

\section{The least number of blocks and the field of the modes}\label{sec6}

We give a consequence for the root-of-unity version of the arithmetic question of \cite{S}. Work in the simple generic sector of the theorem, over a split field of definition $K$ containing the indicated constants. A block lists the sums
\[
                      \sum_{i=1}^s u_i z_i,\qquad u_i\in\mu_N ,
\]
using all the rows, or all rows with prescribed product. There is no additive offset. Use each row once, since the spectrum is simple. Allow singleton blocks by taking one mode and one prescribed row. For arithmetic descent an unordered decomposition must be invariant, and the unordered multiset of $\mu_N z_i$ (the lists of all root multiples, including multiplicities) must descend with its block. These are the mode data proved below. Fixing the product to be one costs nothing as one can absorb a root into a mode.

\begin{cor}
Allowing both kinds of rows, the least number of blocks over an algebraic closure and the least degree over $K$ realizing that number with arithmetic descent are as follows. Put $D=N^g=an$.
\[
\begin{array}{@{}lll@{}}
\toprule
\text{Condition}&\text{Blocks}&\text{Degree}\\\midrule
 N=3,\ a=1,\ g=1 & 1 & 1\\
 N=3,\ a=3,\ n=3k & k & 3^{k-1}n!/(6^k k!)\\
 N=4,\ a=2,\ n=2k & k & n!/(2^k k!)\\
 a=N\ \text{otherwise} & n & 1\\
 \text{remaining cases}& D & 1\\\bottomrule
\end{array}
\]
For full rows alone, allowing singletons separately, the answer is $n$ if $a=N$ and $D$ otherwise, always in degree one. On the original field with both kinds allowed one can attain $n$ blocks when $a=N$, or $D$ otherwise, with just the improvements to one block in the first row and in the next two rows when $k=1$.
\end{cor}
\begin{proof}
Choose one energy $x_j$ in each phase orbit. For $a>1$ these are linearly independent over the algebraically closed constant field since they have distinct characters of the shift subgroup. That subgroup is full in genus one or there is a spare position for opposite shifts ($g>1$ gives $n\ge3$). For $a=1$ the transpositions show that the only possible relation is the sum. In this case the trace of the Hamiltonian is zero: each generator is conjugate to a nontrivial root multiple of itself. Thus for $a=1$ the only relation is precisely the sum, and we handle this case first.

In that case every block with more than one row sums to zero by character orthogonality, hence would be the entire list. Its constant-field span has dimension $D-1$. The modes span at most $s$ dimensions and a block has $N^s$ or $N^{s-1}$ entries. For $D=N^g$ the inequality $D-1\le g+1$ is impossible except for $g=1,N=3$. In this exceptional case the three entries sum to zero, and the two-mode fixed-product list realizes every such triple by Fourier inversion. Its modes are unique up to phase multiplication and exchange, since permutations of the three rows are affine permutations of $\Z/3$. It therefore descends.

Suppose now $a>1$. Write each output as $\sum_j f_j(u)x_j$. Except for a singleton the row characters $\chi_i(u)=u_i$ are distinct, and orthogonality shows that the $f_j$ are linear combinations of the $\chi_i$ with constant coefficients. At each row just one coordinate is nonzero, and it is in $\mu_a$. For distinct $j,l$ we therefore have $f_j\overline{f_l}=0$ identically on the finite row group. When the ratios $\chi_i/\chi_b$ for ordered pairs $i\ne b$ are all distinct, the coefficients of those characters imply that different nonzero $f_j$ would have to be supported on one and the same single character. That contradicts disjointness. With a single coordinate the equation $|f_j|^2=1$ forces just one character. Thus the block must be one full $N$-gon, with $a=N$.

The ratios for full rows are distinct. On a product kernel an equality means the difference of two vectors $e_i-e_b$ is constant modulo $N$. For at least five modes there is an unused position. For four modes using every position the entries are two of each sign and cannot be constant. For three modes the only exception is $N=3$ from $(1,1,-2)$, and for two the only exception is $N=4$ from $(2,-2)$.

For two fourth-root modes the rows are $x,y,-x,-y$, with inverse modes $(x\mp\mathrm i y)/2$. Every two opposite pairs work and their mode lists are unchanged by exchanging the pairs or reversing either. At $a=2$ this requires a matching of the $n$ orbits, all equivalent under $S_n$, giving the second degree. At $a=4$ the individual orbits already attain the same block size.

For three cubic modes the row vectors are
$\rho(1,\tau,\tau^{-1})$, $\rho,\tau\in\mu_3$.
Thus each block uses three whole orbits, and any three work by inversion of the three-point Fourier transform. For an ordering of these orbits choose a representative in each. Changing their phases by a function of the index in $\F_3$ preserves the unordered mode lists exactly when the function is affine. Indeed a Fourier column multiplied entrywise by these phases is another column up to scalar precisely in this case, and the energies are independent. Every permutation of the indices is affine. The three choices of mode data are therefore indexed by the sum of the three changes of phase. Relative to the unshifted subgroup $S_n$ these indices are merely permuted with the blocks. The group of shifts has total sum zero here since $g>1$. It realizes all changes in the $k$ indices with sum zero. Thus over each unordered triple partition every orbit of mode data has size $3^{k-1}$. This proves the first degree, since the permutation action is transitive on the partitions.

Finally the orbit size gives the field degree by taking the fixed field of the stabilizer. The corresponding sums of simple spectral projectors descend with the labels. Conversely an extension must cut the group by at least that index. On the base every proper block of an invariant partition lies within a single phase orbit by the intermediate-field theorem, which proves the last assertion.
\end{proof}

\section{The remaining qubit actions}\label{sec7}

For $N=2$, $p\ge2$, $M\ge2p+3$, use the joint group of Theorem~\ref{unconditional-group}. In the four parity classes of lattice points, let $U$ be generated by the independent sign changes of the nonempty interior classes absent on the boundary. Let $U_1$ be generated by those containing a single point. On $s=2^g/|U|$ copies of $U$ the group is
\[
             \{(u_i)\in U^s:\sum u_i\in U_1\}\rtimes S_s .
\]
The separate energy group and multiplicities are in Theorems~\ref{mult}, \ref{test} and \ref{unconditional-group}. For completeness we give the joint and energy groups outside that range. Write $B_j$ for the signed permutations of $j$ letters and $D_j$ for even sign changes with permutations. Use $B_0=1$. In the table the actions are on sign lists, with a fixed product in the $D$ case.
\[
\begin{array}{@{}lll@{}}
\toprule
\text{Parameters}&\text{Joint group}&\text{Energy group}\\\midrule
 p=1,\ M\text{ odd}& B_g&B_g\\
 p=1,\ M\ge6\text{ even}&D_{g+1}&D_{g+1}\\
 p=1,\ M=4&C_2&C_2\\
 p\ge2,\ M=2p+1&B_g&C_2\\
 p\ge2,\ M=2p+2,\ p\text{ even}&B_g&C_2\\
 p\ge2,\ M=2p+2,\ p\text{ odd}&C_2\times B_{g-1}&C_2\\\bottomrule
\end{array}
\]
The two energy values in the last three lines each have multiplicity $2^{g-1}$.

\begin{proof}
In each case all the interior points lie in one row of a width-two triangle. For $p=1$ take row $x=1$, with horizontal coordinate the original height $r$. For the other cases take $r-2x=-1$ with horizontal coordinate $x$. In the quadratic determinant the middle targets are the coefficients of $A(z)A(-z)$ up to fixed phases and boundary terms. Indeed the only other possibility uses one point on each outside row. Remove the initial Laurent monomial. The remaining coefficients in $z^2$ are independent generic targets except for the squares of fixed endpoints. The boundary and amplitude extensions preserve this calculation as in Section~\ref{sec8}.

For $p=1$ the row has indices $0,\ldots,\lfloor M/2\rfloor$, the first fixed and the last fixed just when $M$ is even. With one fixed end one takes arbitrary square roots of the roots of a general polynomial in $z^2$. With two fixed ends their product is prescribed. These descriptions have splitting actions $B_g$ and $D_{g+1}$ on lists of signs: take independent root variables, reserving the last for the product constraint if present. The invariant field is generated by the symmetric functions of the squares and the required product, by first taking sign invariants and then permutations. The coefficient at $r=1$ distinguishes the lists since the sum of the inverse roots has distinct signed versions, also after solving for the last root by the product. The action on the fixed-product lists is faithful from three letters on. At two letters its image is $C_2$.

For $M=2p+1$ the row consists of $x=1,\ldots,p+1$ with last point fixed. For $M=2p+2$ it consists of $1\le x\le1+p/2$, with the last point fixed precisely for even $p$. In the case of no fixed endpoint the row polynomial has degree $g-1$, with an extra independent square root for the constant coefficient. This gives the direct product in the table, using the constant and the inverse roots as parameters. In all three cases the energy is the first coefficient, so only its sign is seen. Its square is an independent target up to boundary terms. All counts follow.
\end{proof}

\section{Initial labels and physical amplitudes}\label{sec8}

We give the field argument for the higher-order case used in the proof, retaining the composite-order cases. Use $I,B$ for the interior and boundary lattice points, and $E=(\Z/N)^I$ for the label group. The letters $a,b$ will also denote lattice directions locally. For $h=(a,r)$ put $L_h=S^a T^r$, where $S$ is cyclic shift and $T$ is diagonal with entries $q^j$ in the cyclic basis. Take the norm
\[
           \det\left(\sum_{h\in\Delta} x_h v^a u^r L_h\right).
\]
The sums are over lattice points. Conjugation leaves only powers with exponents divisible by $N$. Write $F_i$ for the coefficient at $Ni$, divided by $\det L_i$. Thus $F_i$ contains $x_i^N$, and its other monomials have $N$ indices with mean $i$. The boundary variables are fixed and the targets $y_i=F_i$, $i\in I$, are independent.

Substitute $x_h=t^{\|h\|^2}X_h$, $y_i=t^{N\|i\|^2}Y_i$ and divide each equation by its target power of $t$. The strict convexity leaves $X_i^N=Y_i$ at zero. Over the Laurent series field the solutions lift uniquely with initial values $q^{s_i}Y_i^{1/N}$, $s\in E$, since all initial derivatives are units. Independent rotations of the target roots act by all translations of $E$. This is a subgroup of the generic group since the parameter change is invertible after adjoining a transcendental. Thus blocks through zero are subgroups of $E$ by translation invariance.
The geometric and arithmetic groups agree over a constant field containing the phases. Indeed the splitting field embeds by the series into Laurent series over a rational extension of the constant field, which is relatively algebraically closed there. The geometric group already occurs for general fixed boundary. The branch has no vertical divisor since for each boundary the map is finite separable. Over a dense boundary open the complements are topologically locally trivial by stratifying a projective compactification. The fibre image is therefore normal and contains generic meridians of every component, which normally generate in affine space. Removing the other parameters does not lose monodromy by general position. This proves the claim over $\C$, hence geometrically in characteristic zero. Normalizing the two bottom coefficients removes only two independent parameters by scaling the whole expression and $v$. The individual edge labels are algebraic over the boundary coefficients, by taking the two edge polynomials and their ordered roots. Conversely the labels determine the boundary, with the common corner counted once, by the central products in \cite{Spec}. The independent amplitudes give a regular extension over the labelled scalar targets by the smooth generic fibre theorem of \cite{Leaf} for $N$th powers. Thus none of these passages changes the group. 

Here are details of the smooth generic fibre assertion used in this last step. Write $k=p+1$, $h=M/(de)$. The scalar coefficients $c_i=b_i^N$ and the two systems of separate products fix a torus leaf of character lattice $\Lambda$, the quotient of $\Z^M$ by the two lattices of vectors periodic modulo $d,e$. Their sum is saturated by the row and column description on the $d$ by $e$ grid. The scalar curve is smooth generically by the full polygon family and Bertini, and the scalar fibre is the open of its Jacobian of \cite[Theorem B, Section 4]{Spec}. In that notation the marked points $Q_j,P_j$ have periods $d,e$ and $O$ is on the primitive side. Use $Q_*,P_*$ for the two sums over one period. Take $D_0=Q_0$, $D_j-D_{j-1}=Q_j-P_j$ and write $\Theta_j$ for the theta translate imposing a section of $L(D_j-O)$ on the degree $g-1$ Jacobian. The translates are distinct, as proved just below. The normalized section relation
\[
    \psi_j-\psi_{j-1}+u c_{j-1}\psi_{j-k}=0,\qquad \psi_j(O)=1
\]
gives $\mathrm{div}(c_{j-1})=\Theta_{j+p}+\Theta_{j-k}-\Theta_{j-1}-\Theta_j$ by evaluation at $P_j$. Indeed the two evaluation kernels in the last two terms are the translates $j+p,j$ by the divisor of $u$. Normalization divides by the evaluation determinants at $O$.

In the cyclic ring $\Z[X]/(X^M-1)$ the image of this divisor map is $(X-1)F$ times the ring with $F=(X^d-1)(X^e-1)/(X-1)$, by replacing the step polynomials $X^k-1,X^p-1$ by their gcds with $X^M-1$. Its saturation is the ideal of $F$ by monic division and the map is injective by ranks. The quotient is cyclic of order $h$, by evaluating $(X^M-1)/F$ at one. The class of the combination $F$ of theta translates corresponds under the principal polarization to $\pm(eQ_*-dP_*)$ by summing the differences over the $d$ by $e$ rectangle. This has order $h$. Indeed in the plane model of \cite[Section 4]{Spec}, with coordinates $z,r,v$ of weights $0,1,k$ modulo $M$, the side divisors pull back to $d(r=0),e(z=0)$. The power $(r/z)^M$ descends. If $l(eQ_*-dP_*)$ is principal its defining function pulls back to a constant times $(r/z)^{lde}$, forcing $M\mid lde$ by invariance. Global units on the projective plane curve are constant by its restriction sequence.

For the promised separation of translates, equality would give a principal difference of an interval of $l$ marks on either side with $1\le l\le M/2$, taking the complement if needed. Multiply the pullback of a defining function by $z^a$, $a=e\lceil l/e\rceil<M$, with poles at the $P$ marks. The result lifts uniquely to an invariant degree $a$ plane polynomial, restricting to a nonzero multiple of $z^a$ on $v=0$ by the same sequence. For $l\ge d$ it would be divisible by $r^d$ on the curve and hence on the plane, impossible. Interchanging $r,z$ and inverting the function gives $l<e$ as well. Arrange $e<d$ by this interchange. Now $a=e$. On $r=0$ the exponent of $v$ is divisible by $M/d=eh$, so vanishing at a used mark requires $h=1$ and a nonzero $v^e$ term. On $z=0$ the exponent of $r$ is divisible by $d$, leaving only that term. This contradicts vanishing at an unused mark.

It follows that any monomial admitting an $N$th root on the open has exponent divisible by $N$ in $\Lambda$: divide its divisor, then use the order calculation on the saturation quotient. Thus no nontrivial character of the $N$th-power cover is trivial on monodromy by Kummer theory. The pullback is geometrically connected and smooth, hence geometrically integral as required.

\section{When the only blocks are phase orbits}\label{sec9}
Extend phase vectors by zero on the boundary. Set
\[
 U=\{\delta\in E:\langle \delta,\beta\rangle=0\bmod N
             \text{ for every monomial }x^\beta\text{ occurring in an interior } F_i\}.
\]
Only nonzero coefficients after collecting terms are used. This is a Smith calculation. Each phase in $U$ acts as a deck transformation. Draw $i\to j$ when $j\ne i$ is interior and $2i-j\in\Delta$.

\begin{thm}
For every polygon, a block subgroup meeting each coordinate axis trivially lies in $U$. Suppose the graph is strongly connected. For prime $N$, or for any $N$ if at one interior point $i$ the polygon contains
\[
                 i\pm a,\qquad i\pm b,\qquad i-a-b
                 \quad\text{for a lattice basis }a,b,
\]
every proper block subgroup lies in $U$. Thus in these cases every intermediate field other than the ground field is precisely a fixed field of a subgroup of $U$. For any nonconstant list of observables on a sheet its field is the fixed field of its common phase stabilizer.
\end{thm}

\begin{proof}
We give details of the local argument since a phase at leading order alone need not preserve a branch. Fix a coordinate $i$, other targets near general nonzero values and small $t$. For $|X_i|$ bounded solve the other rows with their chosen initial phases by the implicit function theorem. In each such chart the remaining target is a holomorphic function of $X_i$ close to $X_i^N$. Over a fixed small closed target disc it gives a proper degree-$N$ map with all ramification inside, by comparison on a larger circle. It is connected by the boundary $N$-cycle. These charts account for all sheets there. The labels on the boundary coincide with the original labels by continuation at small $t$.

Let $\delta\in H$ where $H$ meets no axis nontrivially. Take the charts of any two related labels differing by $\delta$. Over the punctured disc deleting all branch values, translation by $\delta_i$ identifies their sheets. Indeed any loop preserves the block relation and leaves all labels off $i$ unchanged in their respective charts. The difference at $i$ is uniquely forced since $H\cap\langle e_i\rangle=0$. Hence the two covers are isomorphic there, with the specified matching. Their isomorphism extends over all punctures by boundedness and the same argument for its inverse. On a uniform small circle in $X_i$ the matched root depends holomorphically on $t$ including zero. Cauchy's formula therefore makes every Taylor coefficient in $t$ holomorphic across $X_i=0$.

If some norm term violates the phase, take the least positive scaling order $l$ of any violating term in any row and use that row as $i$. Undo the phase on the second chart. Up to order $l-1$ the two solution expansions for fixed targets agree on the circle by uniqueness. In order $l$ the difference at $i$ is, up to sign, the sum of violating terms of that order multiplied by their phase differences, evaluated at the initial coordinates and divided by $N X_i^{N-1}$. The numerator is a nonzero polynomial in $X_i$ of degree at most $N-2$, since a term with just one index different from $i$ cannot have mean $i$. Its other variables are independent. This contradicts holomorphy. Thus $\delta\in U$.

We next propagate the intersections with axes. For every primitive interval with centre $i$ and endpoints $i\pm a$ the group contains the linear reflection
\[
          s_i\ \longmapsto\ s_{i-a}+s_{i+a}-s_i
\]
fixing the other coordinates. Choose a positive integral quadratic weight making $\pm a$ uniquely shortest of squared length one. The labellings agree for different weights by interpolating positive forms at sufficiently small positive $t$, since all strict inequalities persist. In the preceding disc put $X_i=t z$, $Y_i=t^N y$. The limiting row is the normalized central coefficient of the determinant with terms at $i,i\pm a$. After removing $L_i$ these are a scalar and a primitive Weyl matrix and its inverse with coefficients $A,B$ proportional to the two endpoint values. The matrix has distinct eigenvalues in a scaled cyclic orbit, since its powers below $N$ have zero trace. Removing the two pure endpoint terms gives the Dickson polynomial characterized by
\[
              z=\xi+AB/\xi,\qquad y=\xi^N+(AB)^N/\xi^N
\]
after absorbing fixed phases into $A,B$. A circuit interchanging the two values of $\xi^N$ at a finite branch point acts on the $N$ roots by reflection. With endpoint product multiplied by $q^h$ the same circuit acts by the previous reflection plus $h$, by the formula at a large $y$ with the large root of $\xi^N$ fixed. Thus the operation on the simultaneous charts is as displayed up to a fixed translation, which can be removed. The limiting loops avoid the branch set and so lift for small $t$. The labels at large fixed $y$ agree with those entering the disc: for $|X_i|\gg t$ divide by $X_i^N$ and use that a term with $l$ other indices has order at least $l$. This gives uniform separation on the entering annulus. The argument includes $N=2$, where one of the limiting circuits acts trivially on some sheets.

Subtracting a vector from its reflection now gives
\[
   c e_j\in H,\quad i\to j \quad\Longrightarrow\quad c e_i\in H
\]
for primitive steps. A longer step is subdivided into primitive steps on its segment, with all reflected points in the polygon. Thus the subgroups on axes are equal in the strongly connected case. At prime order the proof is complete.

For the composite case use the quadratic form $r^2-rs+s^2$ in the basis $a,b$. Its shortest directions are $\pm a,\pm b,\pm(a+b)$. The same disc now has limiting polynomial obtained from the central coefficient on this hexagon. We show that its projection on one chart contains an adjacent transposition. Write the two primitive matrices in diagonal and shift form $T,S$, changing phases and replacing $q$ by $q^{-1}$ if necessary. Set the coefficient in direction $a+b$ to zero for this calculation, and take
\[
          zI+T+T^{-1}+\eta\big(S+cS^{-1}+dT^{-1}S^{-1}\big).
\]
Here $T,S$ still carry the two Laurent parameters when taking the constant term. These special choices are allowed for the limiting polynomial, since separated loops persist at nearby nonzero general coefficients. The limiting determinant at zero perturbation is the Dickson polynomial with critical points $2\cos(\pi j/N)$, $1\le j<N$, all simple, at the two critical levels. Equivalently replace $z$ by $-z$ and use $zI-T-T^{-1}$, adjusting the common sign of the target.

To compute the second-order critical shifts, specialize the Laurent factor of $T$ so that at a chosen critical point exactly two diagonal entries vanish. Their eigenvalues of $T$ are $\xi,\xi^{-1}$ where $\xi=\exp(\pi\mathrm i j/N)$. The coefficient of $\eta^2$ with one upward and one downward shift has only Laurent exponent zero. Indeed the two shifts cancel vertically, and the remaining horizontal exponent has absolute value at most $N-1$ and is divisible by $N$ by conjugation. Two shifts of the same direction cannot close for $N>2$. Thus the specialization computes the required coefficient. The only possible nonzero term interchanges the two zero positions and uses all other diagonal entries. This occurs precisely when $\xi^2=q^{\pm1}$. Take the complex embedding with $q=\exp(2\pi\mathrm i/N)$ for the calculation, which is legitimate by cyclotomic conjugacy. Consequently only the two end critical points move at order two. Each displacement is a nonzero constant times $c+d\zeta$, with $\zeta$ the inverse eigenvalue at the receiving end of the downward step. The two $\zeta$ are opposite, as the adjacent eigenvalue pairs at the two ends are negatives of each other with the same orientation. For general $c,d$ both displacements are nonzero and they are different. The shift of the critical point itself does not affect this coefficient because the first-order polynomial is zero. Hence the first critical point has a separate branch value.

For clarity the transposed labels are adjacent in the cyclic ordering at infinity. At zero perturbation take $y=\xi^N+\xi^{-N}$ and continue from a large value to $-2$ with $\xi^N$ approaching $-1$ through the upper half-plane. The two branches tending to $2\cos(\pi/N)$ have indices $0,-1$ in the formula for $z$. Take a small disc about this target. The colliding pairs lie in disjoint source discs, so after separation one can circle just the chosen collision without altering the identification of its pair. Return to general nonzero coefficients and lift to small $t$ as above. In the single chart the projected group therefore contains an adjacent transposition and a full cyclic rotation. It is the symmetric group. Intersecting the block relation with this chart gives a symmetric-group invariant equivalence, hence equality or the total relation. This proves the assertion for composite order.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.78,font=\small]
\draw[deep] (2,0)--(1,1.73)--(-1,1.73)--(-2,0)--(-1,-1.73)--(1,-1.73)--cycle;
\foreach \x/\y in {2/0,-2/0,-1/1.73,1/-1.73,-1/-1.73} {\fill[sea] (\x,\y) circle (.1);}
\draw (1,1.73) circle (.1);
\fill (0,0) circle (.08);
\node at (2.4,0) {$a$};
\node at (-1.3,2.1) {$b$};
\draw[->,thick] (3,0)--(4.3,0);
\foreach \i in {0,...,7}{\fill[deep] ({7+1.6*cos(45*\i)},{1.6*sin(45*\i)}) circle (.08);}
\draw[sea,very thick] (8.6,0) arc (0:-45:1.6);
\node at (7,2.15) {$N=8$};
\end{tikzpicture}
\caption{Five neighbours suffice. The transverse terms separate a collision between consecutive labels in a single chart.}
\end{figure}

\section{The Hamiltonian generates every charge at order at least three}\label{sec10}

\begin{thm}
For $N\ge3$, every $p\ge1$ and every $M>2p$ the generic Hamiltonian in a full central sector has $N^g$ distinct eigenvalues. Its minimal polynomial is irreducible of degree $N^g$. The field of one energy is the entire joint sheet field. In particular its splitting group is the joint group in the same permutation action. Every joint charge is a polynomial in the Hamiltonian of degree less than $N^g$ over the amplitude field. The group of automorphisms of the sheet field over the base acts on normalized coefficients by
\[
 x_{a,r}\longmapsto q^{r c}x_{a,r},\qquad
 c\in\Z/N,\qquad (M/d)c=(M/e)c=0,
 \quad d=(M,p+1),\ e=(M,p).
\]
It is cyclic of order $\gcd(N,M/(de))$.
\end{thm}

\begin{proof}
First we isolate a local inference in the preceding proof. If $H\cap\langle e_i\rangle=0$ at just one position $i$, the matched root in that chart is still holomorphic across zero for every $\delta\in H$. Choose an integral positive quadratic weight with shortest squared length one. The order of a term of row $i$ is the sum of the squared distances of its indices from $i$. In every row the first change is at least order two. Thus in orders two and three the discrepancy calculation for $i$ works without any phase assumption on the other rows. Corrections to other coordinates first enter the nonleading terms at order four. The order-two discrepancy vanishes by holomorphy before testing order three. We obtain both rules
\[
 \begin{array}{ll}
 2\delta_i=\delta_{i+a}+\delta_{i-a}
   & (a\text{ primitive}),\\
 3\delta_i=\delta_{i+a}+\delta_{i+b}+\delta_{i-a-b}
   & (|\det(a,b)|=1),
 \end{array}
\]
whenever the indicated points belong to the polygon. For the second choose the hexagonal weight of the preceding proof. To verify the coefficients, multiply the norm matrix by the inverse of the centre matrix. Up to nonzero phases the off-centre matrices are the Weyl monomials of the displacements. Each has trace zero. In the pair term the trace of the product is a nonzero scalar times $N$. In the triple term the determinant expansion by traces gives the two cyclic orders, each three times with a divisor three. The two traces are nonzero and their ratio is $q$ or $q^{-1}$ by unimodularity. Their sum is nonzero precisely in the orders under consideration. All calculations use the same initial labels by interpolation of weights. This is where the distinction from qubits arises.

Let $H$ be equality of $x_{1,1}$, the Hamiltonian up to fixed scalar. It is a block subgroup. Its elements vanish at $(1,1)$ by the initial roots. We show by induction on height $r$ that they vanish at every interior point. The bottom vertices and all boundary points have value zero. At height one there is just the indicated point. Once a coordinate vanishes on $H$, the corresponding axis meets $H$ trivially and both rules can be used there.

Take an interior point $j$ of height $r>1$. The triangle from $j$ to the two bottom vertices has normalized area $r$. It therefore contains another lattice point besides its vertices by Pick's formula. If one side from $j$ is nonprimitive, use its first two primitive steps. The first step has an interior endpoint of smaller height and the second also has smaller height. The midpoint rule gives $\delta_j=0$. Otherwise the additional point is interior. Among triangles with vertex $j$, two other vertices of strictly smaller height in the original triangle and a lattice point in their interior, take one of least area. A nonprimitive side from $j$ works as before. A nonprimitive opposite side can be subdivided: either an interior point lies on the new segment from $j$, or a smaller triangle still contains an interior point. In the former case use the midpoint rule again. Thus we can assume primitive sides.

There is just one interior point. Indeed if there are two, subdivide at the one with smaller barycentric coordinate of $j$ in the minimal triangle, breaking ties arbitrarily. The other then lies in a smaller triangle containing $j$, or on a segment from $j$. Both possibilities have already been excluded. The minimal triangle has normalized area three. Joining its interior point $i$ to the vertices gives three unit triangles, so $i$ is their centroid and the two offsets of the lower vertices are a lattice basis. The triple rule at $i$ proves $\delta_j=0$. The induction proves simplicity.

The field and polynomial assertions follow by separability and the sector dimension. For the automorphism assertion, the centralizer of the transitive translation group consists of translations. A deck translation by $\delta$ commutes with every local loop in every chart. The matched-root proof therefore applies to this translation at every coordinate without a block assumption. It belongs to $U$. Conversely the phases in $U$ commute with monodromy. We show that all such phases are $r c$, where $c=\delta_{1,1}$. Subtract the linear function $r c$ on all points, including the boundary. The difference satisfies the same rules. Induct in height as before, now including the first lattice point of each slant edge above its bottom endpoint. The side from this point down that edge is primitive. The segment to the other bottom vertex is interior away from its ends unless the point is the apex. At the apex it suffices to argue when both edges are primitive, since otherwise a lower point on a nonprimitive edge already forces the required vanishing at the apex. Thus every midpoint used above is interior: any nonprimitive segment from the chosen point inside the bottom triangle has interior first step. The centroids are interior as well. At the first point of either edge the difference consequently vanishes, forcing $r c=0$ there, hence at every multiple along that edge. This completes the induction. Conversely the weighted degrees give all these phase changes, and $(d,e)=1$ gives the order.
\end{proof}

\section{All intermediate fields at higher orders}\label{sec11}

The midpoint graph can be disconnected even for a thin triangle. The determinant on three primitive directions gives the missing connections.

\begin{thm}
Let $N\ge3$. On every cycle triangle with $M>2p$ every intermediate field other than the base is the fixed field of a subgroup of the cyclic group of order $\gcd(N,M/(de))$ above. In particular, for a nonconstant coordinate $x_{a,r}$ the degree over the base is
\[
                           N^g/\gcd(r,N,M/(de)).
\]
For a nonconstant list use its common phase stabilizer.
\end{thm}

Here and below a coordinate means an interior coordinate. We first treat arbitrary polygons. Join $i$ to an interior $j$ if $j$ occurs among the endpoints of a primitive midpoint at $i$ or among the vertices of a triangle of normalized area three with centroid $i$. We keep the direction from $i$ to $j$.

\begin{lem}
This directed graph is strongly connected. If a block subgroup $H$ has nontrivial intersection with a coordinate axis, it has nontrivial intersection with all of them.
\end{lem}
\begin{proof}
Let a nonempty proper set $S$ of interior points have no outgoing edge. Take a triangle of smallest area with lattice vertices, one vertex $v$ interior to the polygon and outside $S$, and containing a member of $S$ strictly inside. Such a triangle exists by drawing the fan from a point outside $S$ to the boundary, since a point of $S$ on any open radius would give a path to its origin by consecutive midpoints. The same argument applies to every segment from an interior point outside $S$ to a lattice point.

Subdivide any nonprimitive side. On a side through $v$ the added point is interior and outside $S$, so both pieces still have an eligible vertex. On the opposite side both pieces retain $v$. The new segment cannot contain a member of $S$ in its interior. This contradicts minimality. A further interior point outside $S$ likewise permits subdivision into three smaller triangles. If there are two interior points of $S$, subdivide at one with smaller barycentric coordinate of $v$, allowing equality. The other is in a smaller triangle with vertex $v$, or on the new segment from $v$. Thus there is a unique interior point and the centroid rule gives an outgoing edge by Pick's theorem. This proves connectivity. For the last assertion use the two local rules proved above at any axis meeting $H$ trivially. They force the same property at every out-neighbour.
\end{proof}

Write $h_i=|H\cap\langle e_i\rangle|$. We record how to use these integers in a local polynomial. In a chart at $i$ with $X_i=t z$, $Y_i=t^N y$ and shortest squared length one, the limiting monic polynomial $P(z)$ retains just the terms with displacements zero or shortest. All other targets can be held fixed. The induced block relation on its roots at infinity is congruence modulo $N/h_i$. Indeed loops on compact paths avoiding critical values lift for small $t$ and the entering labels agree by the annulus argument above. One may specialize some of the shortest coefficients to zero afterwards. Take a large target circle and any finite set of paths avoiding the limiting critical values, and deform them back to general coefficients. The same argument works simultaneously on two charts.

A block of size $h$ gives a polynomial decomposition $P=G\circ R$, $\deg R=h$. Indeed the intermediate curve is rational by L\"uroth and there is just one point over infinity at each stage. Take both polynomials monic and $G$ centred, meaning its next coefficient is zero. Then
\[
                            R=(P^{h/N})_+
\]
is the polynomial part of the root at infinity with leading coefficient one. For two charts related by an element of $H$ with zero $i$th entry, the outer polynomials in this normalization coincide. The matching of block covers extends to an isomorphism of the compact quotient lines, since a punctured covering determines its completion. It fixes infinity, has slope one by the common label at infinity and zero translation by centring. In particular these comparisons persist in polynomial limits.

\subsection*{Three directions}
Use the hexagonal weight on a primitive triple centred at $i$ and keep only those three directions. Their contribution has a useful real form. After fixed changes of the three coefficients, put $u$ equal to their product. The polynomial is
\[
                  P(z;u)=z^N+\sum_{l=1}^{\lfloor N/3\rfloor} c_l u^l z^{N-3l}.
\]
We claim that at $u=1$ after a common scaling of $u$ the nonzero roots are simple and lie on the three rays $z^3>0$.

Choose unimodular coordinates making the three displacements $(1,0),(1,1),(-2,-1)$, reversing the primitive root if necessary. A change of Weyl basis only changes constant phases, by diagonalizing one primitive matrix and cycling its eigenspaces with the other. To compute the central coefficient use the matrix with upward step from $j$ to $j+1$ of weight $1-q^j$ and downward step from $j$ to $j-2$ of weight proportional to $q^{-j}$, in addition to the diagonal $z$. These are precisely the three monomials. Select terms with total ordinary vertical displacement zero, here counting an upward step as one. Their other displacement has absolute value less than $N$, since there are twice as many upward as downward steps. Conjugation therefore selects the central coefficient automatically. This computation determines all the $c_l$ because balance in both coordinates forces equal multiplicities of the three directions.

For $N>3$ a cycle containing two consecutive upward steps and then a downward step is that three-cycle. Every other nonconstant cycle has strictly negative total displacement unless it is the full upward cycle, which has zero weight. Indeed otherwise there is at most one upward step per downward step. Thus the balanced terms are disjoint triples of consecutive positions. The zero upward edge breaks the circle into a line. For $q=\exp(2\pi\mathrm i/N)$ each triple starting at $j$, $1\le j\le N-2$, has weight
\[
                 -b_j,\qquad b_j=4\sin(\pi j/N)\sin(\pi(j+1)/N)>0
\]
after one common phase adjustment of the downward step. This follows by multiplying the three entries. For $N=3$ the nonzero triple coefficient was computed directly above. Cyclotomic conjugacy allows use of the indicated embedding for a polynomial decomposition test, since $R$ and $G$ are determined by the coefficients.

The generating polynomials for the initial $m$ positions satisfy
\[
      D_m(x)=D_{m-1}(x)-b_{m-2}xD_{m-3}(x),\qquad D_0=D_1=D_2=1.
\]
Their roots are simple and positive. In increasing order the roots of $D_m$ strictly interlace those of each of the preceding three polynomials, starting with a root of $D_m$. Indeed at the $k$th root of any of those three polynomials the two terms on the right have sign $(-1)^k$ whenever nonzero, by induction, and at least one is nonzero. Use $D_m(0)=1$ and the leading sign $(-1)^{\lfloor m/3\rfloor}$ to finish the count. Since $P(z;1)=z^ND_N(z^{-3})$, this proves the claim.

Suppose $1<h_i=h<N$. In the above normalization the exponents of $R$ are all congruent to $h$ modulo three. If $3\nmid h$, the three rays are mapped into three distinct real lines. The outer polynomial has a nonzero root, since a pure power would have multiple nonzero roots in the composite. Its $h$ preimages under $R$ must lie on one ray, impossible since their sum is zero. If $3\mid h$, all the roots of $G$ are real. Suppose now that one vertex $j$ of this triple is interior and $h_j\ge h$. Changing just its label by $N/h_j$ multiplies $u$ by a primitive $h_j$th root and preserves $G$. The coefficient of index $k$ in $G$ (degree $N/h-k$) is a constant times $u^{kh/3}$ by scaling. Its nonzero indices are multiples of
\[
                     3h_j/\gcd(3h_j,h)\ge3.
\]
The resulting rotational symmetry of the nonzero roots contradicts reality. The argument does not require $h$ to divide $h_j$.

Consequently if even one primitive triple has an interior vertex, every proper block is a phase block. Otherwise take $1<h=\min h_i<N$. A minimal axis cannot have an outgoing triple edge by the preceding argument. Every outgoing midpoint edge ends at another minimal axis by the reflection formula. Connectivity would make every axis minimal and exclude all triple edges. The cases $h=1,N$ have already been settled.

\subsection*{The short list of triangles}
If $p=1$ and $M=2k+1$ with $k\ge2$, use the triple $(0,0),(2,M),(1,k-1)$ at $(1,k)$. The case $M=2p+1$ is equivalent to $p=1$ by the unimodular change
\[
                    (x,y)\longmapsto(2x-y,(p+1)(2x-y)-x).
\]
Suppose $p\ge2$, $k=\lfloor M/(p+1)\rfloor\ge2$. For $k\ge3$ use $(0,0),(2,2k-1),(1,k-2)$ at $(1,k-1)$ if $M\le p(2k-1)$. This inequality follows from $M\le kp+k+p$ when $p(k-2)\ge k$. The remaining failure is $(M,p)=(11,2)$, where $(0,0),(2,7),(1,2)$ work at $(1,3)$. If $k=2$ and $2M\ge5(p+1)$, use $(0,0),(2,5),(1,1)$ at $(1,2)$. Otherwise if $M<3p$, use $(0,0),(2,3),(1,0)$ at $(1,1)$. In the remaining cases $3p\le M<5(p+1)/2$, we have $(6,2),(7,2),(9,3),(12,4)$. The last two admit $(1,1),(1,2),(4,9)$ at $(2,4)$.

For $(6,2)$ there is one interior point. The triple with vertices $(0,0),(1,0),(2,3)$ at $(1,1)$ also has the opposite of the direction to $(1,0)$. In the five-neighbour proof above one may set $c=0$, since the two displacements are then nonzero and opposite. This gives the symmetric group. For $(3,1)$ the polynomial is precisely $P$ above. The ray argument leaves only right degrees $h=3k$. Write $N=3n$ and $P(z;1)=L(z^3)$. We now show that $L$ is indecomposable. This gives just the phase field, since the normalized right factor of degree $3k$ has the form $B(z^3)$.

\subsection*{The largest root}
Let $\lambda_1,\ldots,\lambda_n$ be the positive roots of $L$, with largest root $\lambda_*$. If $L$ decomposes with right degree $k$, $1<k<n$, the roots break into $n/k$ fibres of size $k$. Their first $k-1$ power sums are the same on every fibre, by Newton's identities since only the constant coefficient changes. Set $j=k-1$, so $n\ge2(j+1)$. Positivity then gives
\[
                \lambda_*^j\le \frac{j+1}{n}\sum_i\lambda_i^j .
\]
We bound the two sides separately.

Put $\theta=\pi/N$ and take the nonnegative matrix $A$ on $1,\ldots,N$ with steps $l\to l+1$ of weight $2\sin(l\theta)$ and $l\to l-2$ of weight one, omitting steps off the interval and using source columns. Every simple directed cycle is a consecutive triple. Thus $\det(zI-A)=L(z^3)$ by the recurrence, and
\[
                \frac1n\sum_i\lambda_i^j
         =\frac1N\tr A^{3j}\le \frac{(3j)!}{(j!)^3}.
\]
For the inequality return to the cyclic Weyl matrix above, using the sign convention $\det(zI-A)$ and adjusting the downward phase so the products on the consecutive triples are positive. Since $6j<N$ a closed walk of length $3j$ cannot wind. The missing upward edge then prevents a downward wrap as well. Each such walk splits into simple cycles, and their products agree with those for $A$. Hence the two traces agree. Expanding the cyclic trace into the three Weyl letters leaves only words with $j$ of each letter, by conjugation and the displacement bound. Each product is unitary, giving the inequality.

For the lower bound choose $x_1=1$, $x_{l+1}/x_l=r_l$ for $1\le l<N$, where
\[
         r_l=2\sin((\pi-l\theta)/3),\qquad 0\le l\le N+1.
\]
The triple-angle identity gives $3r_l-r_l^3=2\sin(l\theta)$. Thus including the end rows,
\[
 \frac{(Ax)_l}{x_l}=3-r_{l-1}^2+r_lr_{l+1}
             \ \ge\ 3-2\theta-2\theta^2/9 .
\]
Indeed as functions of $l\theta$ the derivatives of $r$ and $r^2$ have absolute values at most $2/3$ and $4/3$. Use twice the product equal to the sum of squares minus the squared difference. Iterating the componentwise inequality bounds the spectral radius below, so
\[
 \frac{\lambda_*^j}{27^j}\ge
 \left(1-\frac{\pi}{9(j+1)}-\frac{\pi^2}{486(j+1)^2}\right)^{3j}
            > (j+1)\frac{(3j)!}{27^j(j!)^3}.
\]
For the strict inequality, put $a=\pi/9$, $b=\pi^2/486$. Since $b<a(1-a)$ the parenthesis is at least $1/(1+a/j)$. Thus the power exceeds $\exp(-\pi/3)>0.35$. The right side decreases by the consecutive ratio
$(j+2)(j+1/3)(j+2/3)/(j+1)^3$
and at $j=3$ is $6720/19683<0.35$. For $j=1,2$ the original parenthesis raised to $3j$ exceeds $0.54,0.46$ respectively, by $\pi<22/7$. This contradicts the fibre inequality. For $n=1$ the cubic right degree gives the base itself. The calculation for $u=1$ suffices by homogeneity and the right degree three when proper is realized by the phase action.

\subsection*{An opposite pair of collisions}
It remains to deal with $p=1$, $M=2m\ge4$, and with $(7,2)$. In both cases take $a=(0,1)$. For the former take $i=(1,m-1)$ and $i+A=(2,2m)$, $i+B=(0,0)$. For the latter take $i=(1,1)$ and $i+A=(2,4)$, $i+B=(0,0)$. Then
\[
               A=a+b,\qquad B=a-b,\qquad |\det(a,b)|=1.
\]
The midpoint graph is strongly connected, along the line in the first case and along a directed three-cycle in the second. Thus all axis sizes are equal.

Use the square of the $a$ coordinate in this basis as weight on displacements. This semidefinite choice is a limit of positive weights. At squared length zero the only nontrivial equation in other interior rows occurs for $(7,2)$ at $i+a$. There the three terms on that line have coefficients $u,U,V$ at $i+a,i+A,i+B$. The row is the normalized determinant of $uI+US+VS^{-1}$, with the pure outside powers omitted when taking its central term. At $UV=0$ it is $u^N$. At small $UV$ it has simple roots for general target. The chart identification follows by decreasing the weight of the $b$ coordinate to zero with $UV$ small. More explicitly interpolate $t^{\epsilon}$ from $t$ to $1$ in the weight $l^2+\epsilon j^2$ at displacement $la+jb$. Every other correction on the entering circle is uniformly small, and the correction in this row is bounded by a constant times $|UV|$ plus a term tending to zero. The other initial coefficients can be fixed nonzero before taking $t$ small. On replacing $X_i$ by $tz$ all remaining interior rows still have the indicated limits. For $(7,2)$ the last vertex is $i+2A$ and has $a$ coordinate two. For $p=1$ the points off the line are just $i+A,i+B$ and $i+a$ is on the boundary.

In the central row the limiting polynomial is the Laurent constant coefficient of
\[
       \det\big(zI-uT-vT^{-1}-U T S-V T S^{-1}\big),
\]
where $v$ is the coefficient at $i-a$, with phases absorbed as above. We may give $T,S$ independent Laurent parameters. At $U=V=0$ this is the Dickson polynomial for $uv$. Vary the product $UV$ from zero. At order $UV$ the only possible noncentral Laurent term has horizontal exponent $N$ and is independent of $z$. It is the contribution from the row $i+a$ multiplied by a fixed monomial and scalar. At a Dickson critical point specialize $T$ to make two diagonal entries zero as in the preceding collision calculation. For the determinant before removing the horizontal terms the derivative at fixed $u,v$ is zero except at the two end critical points. There the only contributing interchange of the two vanishing positions has nonzero coefficient. Varying $u$ contributes zero to this determinant at a double zero. For $(7,2)$ we hold the row at $i+a$ fixed, so the omitted horizontal term is constant as well. For $p=1$ hold $u$ fixed. The omitted derivative is then the same at every critical point of a given critical level, since the chosen Laurent parameter to the power $N$ is the same on that level. These computations apply to the critical values since the first derivative in $z$ vanishes.

For odd $N$ one end collision is therefore isolated on its level. For even $N$ only the two opposite end collisions remain together, since the limiting polynomial is even. The permutation on a chart is an adjacent transposition, or the product of two opposite adjacent transpositions in the even case. A proper congruence block moved by it must be moved in its entirety, since adjacent labels are in different blocks. Consequently a proper axis size greater than one is possible only for even $N$ and is then two.

In $(7,2)$ the label change by $N/2$ at $i+A$ now relates charts with opposite $U$ and the same other initial labels. On quotienting the central row by the two-element blocks the right polynomial is $z^2$ up to a constant. The end critical points are nonzero and give a critical value of the quotient. Its first displacement changes sign, while every other critical point on that level has displacement zero. This contradicts equality of the outer polynomials. For $p=1$, $m=2$, the two-element block is precisely the phase group when $N$ is even.

For $p=1$, $m\ge3$, the point $i-2a$ is available. We give the additional computation since retaining only the limiting polynomial here would leave a spurious block. Return to a positive weight $l^2+\beta j^2$ with integer $\beta>6$ and keep $X_i=z$ unscaled after the original weight substitution. A two-element block on this chart gives a holomorphic involution over the target disc. Indeed each loop preserves the unique other member in its chart. Its initial value is $-z$ and all coefficients of the matched series are holomorphic at zero.

Use the matrix convention $zI+\sum X_hL_h$ after removing the centre, writing $T^{\pm1},T^{-2},TS,TS^{-1}$ for the five relevant matrices and $v,w,U,V$ for the initial values at $i-a,i-2a,i+A,i+B$. The two outside variables are boundary values. Let $f(z)$ be the central row after solving the others. Up to order $2\beta+6$ only the central row has terms containing $UV$, since at $i-a$ or lower the two squared displacements already sum to at least $2\beta+8$. In the adjacent row the midpoint correction gives
\[
                   X_{i-a}=v+t^2zw/v+O(t^4).
\]
The terms of $f$ linear in $UV$ through the required order are
\[
 \begin{split}
 &-N(1+q+q^{-1})t^{2\beta+4}UV X_{i-a}^2 z^{N-4}\\
 &\hspace{9mm}+N(q+q^{-1})t^{2\beta+6}UV w z^{N-3}.
 \end{split}
\]
Indeed to cancel $A+B=2a$ at these weights one must use either two copies of $-a$ or one of $-2a$. In the trace expansion of the determinant no proper subword is balanced even modulo $N\ge4$. For the four letters the three cyclic orders give $1,q,q^{-1}$, and for the three letters the two orders give $q,q^{-1}$. The signs are those of cycles of lengths four and three.

Thus the first displayed term is initially even, and the next coefficient after substitution is
\[
                -N(2+q+q^{-1})UV w z^{N-3}.
\]
It is odd and nonzero. Without the outside parameters the matched series is $-z+O(t^4)$, since the order-two term in $f$ is even. At order $2\beta+4$ the matched series has no term in $UV$. At order $2\beta+6$ equality of the rows therefore requires division of twice the last nonzero odd coefficient by $\pm Nz^{N-1}$. The resulting pole contradicts holomorphy. This completes the proof.

In particular for $N\ge3$ the splitting group is primitive exactly when the computed phase group is trivial or the degree is prime. In the last alternative the action is transitive of prime degree. In all other cases a nontrivial proper phase subgroup supplies a nontrivial block, using a proper divisor also when the full phase group has size $N^g$.

\subsection*{Specializations with the full generic obstruction}
Suppose the phases lie in a number field $k$ and $n\ge5$. The same least maximum equation degree holds simultaneously for the non-base elements of the specialized sheet field on a Zariski dense set of positive integral amplitude tuples in any prescribed congruence classes modulo a fixed integer. Indeed the geometric group equals the arithmetic one. Apply Hilbert irreducibility \cite{Serre} to a primitive element of the splitting extension, excluding vanishing denominators and discriminants. One may work over $\mathbb Q$ by taking the full extension including $k$ and imposing its full degree. First replace each amplitude by the desired residue plus the modulus times an independent variable. To impose positivity one can instead use the sum of two independent squares in place of that variable. The generic fibres of this last substitution are geometrically integral, so the degrees are unchanged. Integral Hilbert irreducibility with avoidance of any further nonzero polynomial gives density. Conjugate sheet and orbit fields are recovered by the same stabilizers on this open, and the composition-factor argument applies without change.

\section{Descent at every specialization}\label{special}
Here the field $K$ may be any characteristic-zero field of definition of the matrices. We describe a finite classification by linear algebra and splitting fields, including parameters where the physical module ceases to be cyclic. It applies to every amplitude stratum and root order. With arbitrary field data, factorization and division-algebra indices are field operations required by the criterion. We impose no uniform computability assumption on fields.

Let $V$ be the physical space and $A\subset\End_K(V)$ the image of the charge algebra, or the algebra generated by the Hamiltonian alone. It is important to take the image. Form it by closing the span of the identity under the given generators until the dimension stops increasing. The radical of the trace pairing of the regular algebra is its nilradical, since over an algebraic closure it is the sum of the residue pairings weighted by the positive lengths. In the reduced algebra choose a separating linear combination by avoiding the finitely many coincidence hyperplanes. Its squarefree polynomial gives the full character splitting group and fields by ordinary separable factorization. More explicitly take the splitting algebra of ordered distinct roots, choose a primitive idempotent, and take its stabilizer under coordinate permutations. Over a splitting field the idempotents of the original local factors lift uniquely through the nilradical. On each factor the matrices of the generators minus their residue values give the complete simultaneous nilpotent representation. Equality of such modules over the stated field is decided by solving the intertwining linear equations and testing that the determinant polynomial on the solution space is nonzero. This works because the field is infinite. In particular local lengths alone need not specify the module.

Let $D$ now denote the algebra of permitted commuting endomorphisms. One may take $\End_A(V)$ or its intersection with the given term algebra. Compute its radical by the regular trace as above, using matrix trace on the split simple factors with positive multiplicities from a composition series. Over $\overline K$ write
\[
              (D/\mathrm{rad}\,D)_{\overline K}
                       =\prod_{\rho}\mathrm{Mat}_{m_\rho}(\overline K).
\]
For the unrestricted commutant these indices are the isomorphism classes of indecomposable summands, with their multiplicities, by Krull--Schmidt and the local endomorphism ring criterion. In general record the $A$-module on the image of a lift of a primitive diagonal idempotent of each type $\rho$. Its isomorphism class is independent of the lift by conjugacy modulo the radical and conjugacy of matrix units.

\begin{thm}
An unordered decomposition by commuting semisimple labels over $K$ is specified, up to conjugacy by $D^\times$, by a finite Galois set of distinct labels $P$ and a Galois-equivariant array of nonnegative integers
\[
             m_{\rho P},\qquad \sum_P m_{\rho P}=m_\rho ,
\]
with nonempty columns, subject to the following test. For each orbit representative $\rho$ let $K_\rho$ be its field of definition and $D_\rho$ the corresponding central simple factor over $K_\rho$. For every label $P$ require
\[
             \mathrm{ind}(D_\rho\otimes_{K_\rho}K_{\rho,P})
                   \ \mid\ m_{\rho P},
\]
where $K_{\rho,P}$ fixes the marked pair. The block at $P$ has the direct sum of the recorded modules with the indicated counts.
\end{thm}
\begin{proof}
The labels amount to embedding the finite \'etale algebra of the label set in $D$. A separating scalar exists by the primitive element theorem and distinct constant shifts on the orbits. Pass first to the semisimple quotient. For a factor $\mathrm{Mat}_a(\mathcal D)$ over $F=K_\rho$, with $\mathcal D$ division of degree $s$, an action of the label algebra on $\mathcal D^a$ is the same as a right module over its tensor product with $\mathcal D$. The field factors of the label algebra over $F$ are the $K_{\rho,P}$ for the stabilizer orbits. Over such a field the simple right module has dimension $s$ times the new index. Thus after scalar splitting and removal of the common matrix factor of size $s$ its multiplicity is that index. Arbitrary multiples occur and the row sum is exactly the dimension condition. Semisimplicity gives uniqueness up to conjugacy. A Wedderburn--Malcev section lifts the embedding since the field is perfect. Two lifts are conjugate by a unit congruent to one modulo the radical, by separability of the label algebra (average the two embeddings with its separability idempotent). This proves the criterion.
\end{proof}

For example, for a single Hamiltonian in a split term algebra one allocates entire Jordan blocks, indexed by eigenvalue and length. The division indices are then one over residue fields by the rational canonical form. Requiring diagonal action on a free block excludes every longer Jordan block. Requiring just the spectrum permits them, but they cannot be cut between two invariant direct summands. For simultaneous charges use the indecomposables instead. One obtains the geometric indecomposables by lifting primitive matrix units of the commutant quotient, so the prescription does not require a catalogue of singular representations.

For the arithmetic condition of \cite{S} and Section~1, use the sign rows on the full cube or a prescribed parity half, with the prescribed number of modes. Enumerate assignments of rows to the block eigenvalue multiset, each row used at least once, and solve the linear equations. Record the signed multiset of modes. Require it to be fixed by the stabilizer of the corresponding column. This is necessary by the definition of arithmetic descent and sufficient by the preceding theorem. The same argument works for rows of $N$th roots, either all rows or a fixed product, when one prescribes descent of the multiset of root multiples. Indeed column characters on the product kernel are distinct for at least three modes and also for two when $N>2$. They are orthogonal after separating a fixed row. For one fixed-product mode the value determines the mode. For two signs of fixed product use the single opposite pair of values and one zero mode. Thus the lists can be taken in the splitting field enlarged by the row constants. With one sign and one pattern, descent concerns its signed pair.

For split indices the least degree is the least orbit size of an admissible unordered array with its mode lists, taking identical columns with their multiplicities. Indeed indistinguishable copies can be numbered consistently under transport. The stabilizer field realizes the data. Conversely restriction to any finite extension can lower the finite Galois image by at most its degree. This includes repeated characters and the arithmetic qubit tables of Theorem~\ref{alldegree}. For a nonsplit algebra one must apply the index condition over the proposed extension. In that case a field acting trivially on all labels can still change descent. The statement classifies invariant direct sums; it does not assert that arbitrary invariant filtrations split.

\clearpage
\subsection*{A question}
For which irreducible divisors of the labelled amplitude space does the energy group drop while the joint fibre remains separable? The row comparison uses independent coefficients and leaves this specialization problem open.
\section*{Acknowledgment}
AI assistance contributed to the mathematical analysis, drafting and revision of this paper.

\end{document}